\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\DeclareFontFamily{U}{wncy}{}
\DeclareFontShape{U}{wncy}{m}{n}{<->wncyr10}{}
\DeclareSymbolFont{mcy}{U}{wncy}{m}{n}
\DeclareMathSymbol{\Sha}{\mathord}{mcy}{"58}

\hypersetup{
  pdftitle={Effective Uniform Bounds and Sporadic-Point Enumeration for Mazur's (1977) Program B},
  pdfauthor={Dave Goel}
}

\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=3pt}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}

\newtheorem{conjecture}[lemma]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\theoremstyle{plain}
\newtheorem*{thmzero}{Theorem 0}
\newtheorem*{thmone}{Theorem 1}
\newtheorem*{thmtwo}{Theorem 2}
\newtheorem*{thmthree}{Theorem 3}
\newtheorem*{thmfourA}{Theorem 4A}
\newtheorem*{thmfourB}{Theorem 4B}
\newtheorem*{priorthmA}{Prior Theorem A}
\newtheorem*{priorthmB}{Prior Theorem B}
\newtheorem*{priorthmC}{Prior Theorem C}

\numberwithin{equation}{section}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Inf}{Inf}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\gon}{gon}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Core}{Core}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\lev}{lev}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\ack}{ack}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Zhat}{\widehat{\mathbb{Z}}}
\newcommand{\Ohat}{\widehat{\mathcal{O}}}
\newcommand{\That}{\widehat{T}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\Fbar}{\overline{F}}
\newcommand{\habs}{h_{\mathrm{abs}}}
\newcommand{\hFalt}{h_{\mathrm{Falt}}}
\newcommand{\hDel}{h_{\mathrm{Del}}}
\newcommand{\fieldTerm}{\mathcal{F}}
\newcommand{\totdeg}{\deg_{\mathrm{tot}}}

\title[Effective Uniform Bounds for Mazur's Program B]{Effective Uniform Bounds and Sporadic-Point Enumeration for Mazur's (1977) Program B}
\author{Dave Goel}
\subjclass[2020]{Primary 11F80, 11G05; Secondary 11G18, 11G50, 14G05, 14G35}
\keywords{Mazur's Program B, Serre's open image theorem, adelic Galois representations, Masser--W\"ustholz isogeny theorem, local--global divisibility, modular curves, sporadic points, effective heights}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Mazur's (1977) Program~B asks to classify adelic Galois representations of elliptic curves over bounded-degree number fields and bound the resulting arithmetic invariants uniformly. Over general number fields, prior explicit non-CM adelic and isogeny bounds diverged with the Faltings height, while degree-uniform bounds remained ineffective and left small-prime levels uncontrolled. Building on three theorems of Alp\"oge and an anonymous collaborator, we construct a direct Brody-hyperbolicity method on symmetric powers of congruence modular curves yielding computable, field- and discriminant-independent height bounds without explicit Jacobian models. We deduce computable degree-uniform adelic open-image index and small-prime congruence level bounds, a low-gonality/sporadic dichotomy for non-CM curves, and height-free Masser--W\"ustholz isogeny and isogeny-class cardinality bounds. We further obtain a universal annihilator and cardinality bound for local--global divisibility across all moduli, a terminating enumeration of unentangled high-gonality sporadic non-CM $j$-invariants, and explicit polynomial-in-level, polylogarithmic-in-degree height bounds on classical modular curves.
\end{abstract}

\section{Introduction}\label{sec:intro}

We prove effective, degree-uniform bounds and an algorithmic sporadic-point dichotomy for Mazur's (1977) Program~B~\cite{Maz77} across all non-CM elliptic curves over all number fields of bounded degree~$d$ (paired with classical complex-multiplication completions for isogenies and local--global divisibility). Our arguments build on three theorems of L.~Alp\"oge and an anonymous collaborator~\cite{Alp26} on uniform large mod-$p$ Galois images, effective heights on Brody-hyperbolic projective varieties, and all-degree effective Mordell--Siegel bounds, recalled in Section~\ref{sec:prior}. Only the formal statements of~\cite{Alp26} have been released; the proofs are not yet public.

Let $F$ be a number field of degree $d = [F:\Q]$, let $\Fbar$ be an algebraic closure of $F$ with absolute Galois group $G_F = \Gal(\Fbar/F)$, and let $E/F$ be an elliptic curve. For each integer $N \ge 1$, the Galois action on the $N$-torsion subgroup $E[N] \cong (\Z/N\Z)^2$ defines the mod-$N$ representation $\rho_{E,N} : G_F \to \GL_2(\Z/N\Z)$, and passing to the inverse limit over all $N \ge 1$ yields the adelic Galois representation
\[
\rho_E : G_F \longrightarrow \GL_2(\Zhat) \cong \prod_{p} \GL_2(\Z_p).
\]
By Serre's Open Image Theorem~\cite{Ser72}, whenever $E$ does not have complex multiplication over $\Fbar$ (henceforth \emph{non-CM}), the image $\rho_E(G_F)$ is an open subgroup of $\GL_2(\Zhat)$ of finite index. Nearly fifty years ago, Barry Mazur introduced \emph{Program~B}~\cite[\S1, p.~109]{Maz77} alongside Serre's theorem, launching the organizing framework of modern explicit modular-curve classification~\cite[\S1]{RSZB22}. Program~B asks to classify all open subgroups $H \le \GL_2(\Zhat)$ arising as $\rho_E(G_F)$ as $E$ and $F$ vary over all number fields of degree $[F:\Q] \le d$. A central quantitative goal of this program is to control uniformly the core arithmetic invariants governed by $\rho_E(G_F)$: rational isogenies, isogeny-class cardinalities, Galois orbits of torsion points, local--global divisibility obstructions, and sporadic points on congruence modular curves~$X_H$. Throughout, the \emph{complex gonality} $\gon_{\C}(X)$ of a smooth projective connected curve $X/\C$ denotes the minimum degree of a non-constant morphism $X \to \PP^1_{\C}$, and $\hFalt^{\mathrm{st}}(E)$ denotes the stable Faltings height of~$E$ (which differs from Deligne's normalization $\hDel^{\mathrm{st}}(E)$ by at most~$1$; Lemma~\ref{lem:faltings-j}).

\begin{figure}[t!]
\centering
\begingroup
\definecolor{priorCurve}{RGB}{178,42,42}
\definecolor{priorGreen}{RGB}{196,232,210}
\definecolor{oursGreen}{RGB}{106,188,140}
\definecolor{oursDark}{RGB}{10,96,52}
\definecolor{oursTeal}{RGB}{148,204,200}
\definecolor{openWhite}{RGB}{252,253,254}
\definecolor{hdrGray}{RGB}{235,238,243}
\definecolor{cmBlue}{RGB}{24,84,148}
\definecolor{slateInk}{RGB}{40,50,65}
\fcolorbox{slateInk!30}{openWhite}{\fontsize{5.8}{6.8}\selectfont\tikz[baseline=-0.45ex]{\fill[openWhite,draw=slateInk!55] (0,0) rectangle (0.22,0.16);} Open / allowed\;\ \tikz[baseline=-0.45ex]{\fill[priorGreen,draw=oursDark!50] (0,0) rectangle (0.22,0.16);} Prior lit.\ (controlled)\;\ \tikz[baseline=-0.45ex]{\fill[oursGreen,draw=oursDark] (0,0) rectangle (0.22,0.16);} \textbf{\color{oursDark}Newly ruled out (ours) / vanishing (\cite{Alp26})}\;\ \tikz[baseline=-0.45ex]{\fill[oursTeal,draw=oursDark] (0,0) rectangle (0.22,0.16); \fill[pattern=north east lines,pattern color=oursDark!62] (0,0) rectangle (0.22,0.16);} \textbf{\color{oursDark}Newly bounded (ours)}\;\ \tikz[baseline=-0.45ex]{\draw[priorCurve,line width=1.4pt] (0,0.08) -- (0.24,0.08);} {\color{priorCurve}Prior bound}}
\par\vspace{4pt}
\begin{tikzpicture}[scale=0.87, every node/.style={font=\small}]

  \begin{scope}[yshift=6.05cm]
    \node[anchor=west, font=\bfseries\scriptsize, text=slateInk] at (0.35,5.02)
      {(a) Theorems 1, 2 \& 4A: Adelic Open Image, Masser--W\"ustholz Isogenies \& Sporadic Dichotomy};

    \begin{scope}[xshift=0cm]
      \fill[hdrGray, rounded corners=2.5pt, draw=slateInk!25] (0.75,4.34) rectangle (6.75,4.82);
      \node[font=\bfseries\scriptsize, text=slateInk] at (3.75,4.58) {BEFORE (Prior Literature)};

      \fill[openWhite] (0.75,0.58) rectangle (6.75,4.24);
      \fill[priorGreen] (0.75,4.24) -- (6.75,4.24) --
        plot[domain=6.75:0.75, samples=70] (\x, {0.78 + 1.44*ln(1 + 1.8*(\x-0.75))}) -- cycle;

      \draw[priorCurve, line width=1.6pt, -{Latex[length=2.2mm]}, domain=0.75:6.72, samples=70]
        plot (\x, {0.78 + 1.44*ln(1 + 1.8*(\x-0.75))});

      \node[anchor=north west, align=left, font=\fontsize{5.1}{6.0}\selectfont, text=oursDark] at (0.84,4.16)
        {Already ruled out\\[-0.5pt]\cite{Lom15,MW93}\\[-0.5pt]\cite{GR14a,BFL26}};

      \draw[priorCurve, -{Latex[length=1.8mm]}, line width=0.8pt] (4.10,2.40) -- (3.42,3.26);
      \node[anchor=north, font=\fontsize{5.5}{6.3}\selectfont\bfseries, text=priorCurve] at (4.42,2.36)
        {Prior explicit bound diverges};

      \node[font=\bfseries\large, text=slateInk!85] at (1.18,1.20) {?};
      \node[anchor=west, align=left, font=\fontsize{4.9}{5.8}\selectfont, text=slateInk] at (1.46,1.20)
        {Unbounded as $\hFalt^{\mathrm{st}}(E)\to\infty$\\[-0.5pt](no computable uniform ceiling;\\[-0.5pt]\cite{Tur26} ineffective, weak Bombieri--Lang)};

      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (6.88,0.58);
      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (0.75,4.34);
      \node[anchor=north, font=\fontsize{6.2}{7.1}\selectfont] at (3.75,0.22) {Stable Faltings height $\hFalt^{\mathrm{st}}(E) \longrightarrow \infty$};
      \node[rotate=90, anchor=south, align=center, font=\fontsize{5.9}{6.8}\selectfont] at (0.58,2.42)
        {Adelic index \&\\[-1pt]isogeny degree (log)};
    \end{scope}

    \begin{scope}[xshift=7.40cm]
      \fill[openWhite, rounded corners=2.5pt, draw=oursDark, line width=0.75pt] (0.75,4.34) rectangle (6.75,4.82);
      \node[font=\bfseries\scriptsize, text=oursDark] at (3.75,4.58) {AFTER (This Paper, via~\cite{Alp26})};

      \fill[openWhite] (0.75,0.58) rectangle (6.75,4.24);
      \fill[priorGreen] (0.75,4.24) -- (6.75,4.24) --
        plot[domain=6.75:0.75, samples=70] (\x, {0.78 + 1.44*ln(1 + 1.8*(\x-0.75))}) -- cycle;

      \fill[oursGreen] (2.23,2.65) --
        plot[domain=2.23:6.75, samples=55] (\x, {0.78 + 1.44*ln(1 + 1.8*(\x-0.75))}) --
        (6.75,2.65) -- cycle;

      \fill[oursGreen] (3.05,1.72) rectangle (6.75,2.65);

      \draw[priorCurve, line width=1.5pt, -{Latex[length=2.2mm]}, domain=0.75:6.72, samples=70]
        plot (\x, {0.78 + 1.44*ln(1 + 1.8*(\x-0.75))});

      \draw[oursDark, line width=1.1pt, densely dashed] (0.75,2.65) -- (2.23,2.65);
      \draw[oursDark, line width=2.1pt] (2.23,2.65) -- (6.75,2.65);
      \draw[oursDark, line width=1.2pt, densely dashed] (3.05,0.58) -- (3.05,2.65);
      \draw[oursDark, line width=1.2pt] (3.05,1.72) -- (6.75,1.72);

      \foreach \px/\py in {1.62/1.88, 1.94/2.14, 2.26/2.02, 2.58/2.34, 2.86/2.16} {
        \fill[oursDark] (\px,\py) circle (1.6pt);
      }

      \node[anchor=north west, align=left, font=\fontsize{4.9}{5.8}\selectfont, text=oursDark] at (0.84,4.17)
        {Already ruled out (prior)\\[-0.5pt](still valid below)};

      \node[anchor=south east, align=right, font=\fontsize{4.7}{5.5}\selectfont\bfseries, text=black, fill=openWhite, fill opacity=0.93, text opacity=1, inner sep=1.1pt, rounded corners=1.5pt, draw=oursDark!50] at (6.67,2.74)
        {Newly ruled out\\[-0.5pt](Thms.~1 \& 2):\\[-0.5pt]flat ceiling};

      \node[anchor=center, align=center, font=\fontsize{4.7}{5.5}\selectfont\bfseries, text=black, fill=openWhite, fill opacity=0.93, text opacity=1, inner sep=1.1pt, rounded corners=1.5pt, draw=oursDark!50] at (4.90,2.18)
        {Newly ruled out (Thm.~0):\\[-0.5pt]Brody ($\gon_{\C} > 2d$)};

      \node[anchor=center, align=center, font=\fontsize{4.8}{5.6}\selectfont, text=black, fill=openWhite, fill opacity=0.96, text opacity=1, inner sep=1.2pt, rounded corners=1.5pt, draw=slateInk!40] at (4.90,1.15)
        {\textbf{Remaining curves:}\\Low-gonality only\\($\gon_{\C} \le 2d$)};

      \node[anchor=south east, align=center, text width=1.42cm, font=\fontsize{4.3}{5.0}\selectfont, text=black, fill=openWhite, fill opacity=0.96, text opacity=1, inner sep=0.8pt, rounded corners=1.5pt, draw=slateInk!40] at (2.97,0.65)
        {\textbf{Bounded height:}\\Finite sporadic\\$j$-invariants};

      \draw[oursDark, line width=0.85pt] (3.05,0.58) -- (3.05,0.46);
      \node[anchor=north, font=\fontsize{5.1}{5.9}\selectfont\bfseries, text=oursDark, inner sep=0.4pt] at (3.05,0.46)
        {$H_{\mathrm{eff}}^*(d)/12$};

      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (6.88,0.58);
      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (0.75,4.34);
      \node[anchor=north, font=\fontsize{6.2}{7.1}\selectfont] at (3.75,0.22) {Stable Faltings height $\hFalt^{\mathrm{st}}(E) \longrightarrow \infty$};
      \node[rotate=90, anchor=south, align=center, font=\fontsize{5.9}{6.8}\selectfont] at (0.58,2.42)
        {Adelic index \&\\[-1pt]isogeny degree (log)};
    \end{scope}
  \end{scope}

  \begin{scope}[yshift=0cm]
    \node[anchor=west, font=\bfseries\scriptsize, text=slateInk] at (0.35,5.02)
      {(b) Theorem 3: Local--Global Divisibility Prime Threshold \& Universal Annihilator ($d \ge 2$)};

    \begin{scope}[xshift=0cm]
      \fill[hdrGray, rounded corners=2.5pt, draw=slateInk!25] (0.75,4.34) rectangle (6.75,4.82);
      \node[font=\bfseries\scriptsize, text=slateInk] at (3.75,4.58) {BEFORE (Prior Literature)};

      \fill[openWhite] (0.75,0.58) rectangle (6.75,4.24);
      \fill[priorGreen] (0.75,4.24) -- (3.343,4.24) -- (0.75,1.18) -- cycle;

      \draw[priorCurve, line width=1.6pt, domain=0.75:3.343, samples=60]
        plot (\x, {1.18 + 1.18*(\x-0.75)});

      \draw[cmBlue, line width=1.1pt, densely dashed, domain=0.75:6.75, samples=60]
        plot (\x, {0.80 + 0.19*ln(1 + 2.0*(\x-0.75))});

      \node[anchor=north west, align=left, font=\fontsize{4.6}{5.4}\selectfont, text=oursDark] at (0.82,4.18)
        {Known: $\Sha^1_{\mathrm{loc}} = 0$\\[-0.5pt]$p > (3^{d/2}+1)^2$\\[-0.5pt](\cite{PRV12})};

      \node[font=\bfseries\large, text=slateInk!85] at (5.30,3.26) {?};
      \node[anchor=south east, align=right, font=\fontsize{5.4}{6.3}\selectfont, text=slateInk] at (6.64,1.52)
        {Non-CM below~\cite{PRV12}:\\no uniform $A(d), \#\Sha^1_{\mathrm{loc}}$,\\level open~\cite[Rem.~5.2]{Tur26}};

      \node[anchor=south east, font=\fontsize{5.4}{6.3}\selectfont, text=cmBlue] at (6.64,0.64)
        {CM linear $p > 6d+1$~\cite{LT22}};

      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (6.88,0.58);
      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (0.75,4.34);
      \node[anchor=north, font=\fontsize{6.2}{7.1}\selectfont] at (3.75,0.46) {Number-field degree $d \ge 2$ (asymptotic)};
      \node[rotate=90, anchor=south, align=center, font=\fontsize{5.9}{6.8}\selectfont] at (0.58,2.42)
        {Prime $p$\\[-1pt](asymptotic $\log p$ scale)};
    \end{scope}

    \begin{scope}[xshift=7.40cm]
      \fill[openWhite, rounded corners=2.5pt, draw=oursDark, line width=0.75pt] (0.75,4.34) rectangle (6.75,4.82);
      \node[font=\bfseries\scriptsize, text=oursDark] at (3.75,4.58) {AFTER (This Paper, via~\cite{Alp26})};

      \fill[openWhite] (0.75,0.58) rectangle (6.75,4.24);
      \fill[priorGreen] (0.75,4.24) -- (3.343,4.24) -- (0.75,1.18) -- cycle;

      \fill[oursGreen] (1.871,2.503) -- (3.343,4.24) -- (6.75,4.24) -- (6.75,2.98) --
        plot[domain=6.75:1.871, samples=45] (\x, {2.08 + 0.34*ln(1 + 2.2*(\x-0.75))}) -- cycle;

      \fill[oursTeal] (0.75,0.58) -- (0.75,1.18) -- (1.871,2.503) --
        plot[domain=1.871:6.75, samples=45] (\x, {2.08 + 0.34*ln(1 + 2.2*(\x-0.75))}) --
        (6.75,0.58) -- cycle;
      \fill[pattern=north east lines, pattern color=oursDark!62] (0.75,0.58) -- (0.75,1.18) -- (1.871,2.503) --
        plot[domain=1.871:6.75, samples=45] (\x, {2.08 + 0.34*ln(1 + 2.2*(\x-0.75))}) --
        (6.75,0.58) -- cycle;

      \draw[priorCurve, line width=1.5pt, domain=0.75:3.343, samples=60]
        plot (\x, {1.18 + 1.18*(\x-0.75)});

      \draw[oursDark, line width=1.1pt, densely dashed, domain=0.75:1.871, samples=25]
        plot (\x, {2.08 + 0.34*ln(1 + 2.2*(\x-0.75))});
      \draw[oursDark, line width=2.1pt, domain=1.871:6.75, samples=45]
        plot (\x, {2.08 + 0.34*ln(1 + 2.2*(\x-0.75))});

      \draw[cmBlue, line width=1.1pt, densely dashed, domain=0.75:6.75, samples=60]
        plot (\x, {0.80 + 0.19*ln(1 + 2.0*(\x-0.75))});

      \node[anchor=north west, align=left, font=\fontsize{4.7}{5.5}\selectfont, text=oursDark] at (0.83,4.18)
        {Prior vanishing\\[-0.5pt](\cite{PRV12}, exp.)};

      \node[anchor=north east, align=right, font=\fontsize{4.7}{5.5}\selectfont\bfseries, text=black, fill=openWhite, fill opacity=0.93, text opacity=1, inner sep=1.1pt, rounded corners=1.5pt, draw=oursDark!50] at (6.67,4.16)
        {Newly vanishing (\cite{Alp26}):\\[-0.5pt]$p > P_0(d) = c_0 d^4$,\\[-0.5pt]full $\SL_2(\Z_p)$ \& $H^1 = 0$};

      \node[anchor=south east, align=right, font=\fontsize{4.9}{5.8}\selectfont, text=black, fill=openWhite, fill opacity=0.95, text opacity=1, inner sep=1.3pt, rounded corners=1.5pt, draw=oursDark!50] at (6.66,1.38)
        {\textbf{Small-prime regime ($p \le P_0(d)$):}\\
         Computable $\Gamma_{\mathrm{GL}}(p^{k_{\mathrm{eff}}(p,d)})$,\\
         $A_{\mathrm{eff}}(d)$ \& $\#\Sha^1_{\mathrm{loc}} \le D_{\mathrm{eff}}(d)^2$};

      \node[anchor=south east, font=\fontsize{5.2}{6.1}\selectfont, text=cmBlue, fill=openWhite, fill opacity=0.95, text opacity=1, inner sep=1.0pt, rounded corners=1pt] at (6.64,0.64)
        {CM linear $p > 6d+1$~\cite{LT22}};

      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (6.88,0.58);
      \draw[-{Latex[length=2.1mm]}, line width=0.85pt] (0.75,0.58) -- (0.75,4.34);
      \node[anchor=north, font=\fontsize{6.2}{7.1}\selectfont] at (3.75,0.46) {Number-field degree $d \ge 2$ (asymptotic)};
      \node[rotate=90, anchor=south, align=center, font=\fontsize{5.9}{6.8}\selectfont] at (0.58,2.42)
        {Prime $p$\\[-1pt](asymptotic $\log p$ scale)};
    \end{scope}
  \end{scope}
\end{tikzpicture}
\endgroup
\caption{Before-and-after overview of our uniform bounds for Mazur's (1977) Program~B across all non-CM elliptic curves $E/F$ with $[F:\Q]\le d$ (Table~\ref{tab:before-after} summarizes all four theorems; Figure~\ref{fig:x0n-threshold} plots Theorem~4B's exact $X_0(N)$ threshold). Solid red curves mark prior bounds (retained intact in both panels), pale green marks prior controlled regions, darker green marks regions newly ruled out (Row~(a), ours) or vanishing (Row~(b), Prior Theorem~A~\cite{Alp26}), and hatched teal marks the newly bounded small-prime regime. \emph{Row~(a) (Theorems~1, 2, 4A):} Prior explicit bounds~\cite{Lom15,MW93,GR14a,BFL26} diverge polynomially in $\hFalt^{\mathrm{st}}(E)$, while~\cite{Tur26} remained ineffective under weak Bombieri--Lang. In \emph{After}, Theorems~1--2 produce a flat computable ceiling (dashed left of the crossing where the prior bound is lower), and the cutoff $\hFalt^{\mathrm{st}}(E) \le H_{\mathrm{eff}}^*(d)/12$ (from $\habs(j(E)) \le H_{\mathrm{eff}}^*(d)$, Lemma~\ref{lem:faltings-j}) separates finite sporadic $j$-invariants from the Brody-excluded band ($\gon_{\C} > 2d$) and remaining low-gonality families ($\gon_{\C} \le 2d$). \emph{Row~(b) (Theorem~3, schematic asymptotic scaling):} Prior work~\cite{PRV12} gave an exponential vanishing cutoff $p > (3^{d/2}+1)^2$ above the CM linear cutoff $p > 6d+1$~\cite{LT22}. In \emph{After}, Prior Theorem~A~\cite{Alp26} lowers vanishing asymptotically to quartic $p > P_0(d) = c_0 d^4$ ($H^1 = 0$; dashed left of the crossing where~\cite{PRV12} already holds), while Theorems~1 and~3 control all small primes $p \le P_0(d)$ with computable $k_{\mathrm{eff}}(p,d)$, universal annihilator $A_{\mathrm{eff}}(d)$, and $\#\Sha^1_{\mathrm{loc}} \le D_{\mathrm{eff}}(d)^2$ across all moduli $m \ge 1$.}
\label{fig:clamping}
\end{figure}

\subsection{Context and positioning in the literature}\label{subsec:context}

Prior to the present work, effective degree-uniform control across all non-CM elliptic curves over all number fields of degree $[F:\Q] \le d$ remained open across four principal problems (summarized in Figure~\ref{fig:clamping} and Table~\ref{tab:before-after}), whose prior literature falls into five strands:
\begin{itemize}
\item \emph{Height-dependent explicit adelic bounds.} Building on Masser--W\"ustholz~\cite{MW93}, Lombardo~\cite[Theorem~1.1]{Lom15} proved an explicit upper bound on $[\GL_2(\Zhat) : \rho_E(G_F)]$ depending polynomially on $d$ and the stable Faltings height $\hDel^{\mathrm{st}}(E)$ (refined over~$\Q$ by Furio~\cite{Fur24} and by Bisatt--Furio--Lombardo~\cite[Theorem~1.2]{BFL26} in terms of $h(j(E))$). Every such bound diverges as $\hFalt^{\mathrm{st}}(E) \to \infty$.
\item \emph{Fixed-field and $\Q$-only results.} For a fixed number field~$F$ and fixed prime~$\ell$, Arai~\cite{Ara08} proved non-effectively via Faltings's theorem that $[\GL_2(\Z_\ell) : \rho_{E,\ell^\infty}(G_F)]$ is uniformly bounded, and Cadoret--Tamagawa~\cite{CT13} established a non-effective uniform $\ell$-adic bound for one prime~$\ell$ at a time. Over~$\Q$ ($d=1$), Rouse--Sutherland--Zureick-Brown~\cite{RSZB22}, Furio--Lombardo~\cite{FL26} (treating $X_{\mathrm{ns}}^+(49)$), Bisatt--Furio--Lombardo~\cite[Theorem~1.1]{BFL26} (treating $p>7$ inside non-split Cartan normalizers), and Arango-Pi\~neros--Zureick-Brown~\cite{APZB26} (closing remaining level-$49$ cases) classified $\ell$-adic images, while Zywina~\cite{Zyw22,Zyw25} and Derickx--Hashimoto--Najman--Shnidman~\cite{DHNS26} parameterized non-CM $\Q$-points on modular curves under Zywina's conjectural mod-$p$ classification over~$\Q$.
\item \emph{Qualitative degree-$d$ uniformity and prior Brody/symmetric-power methods.} Very recently, \c{T}urca\c{s}~\cite{Tur26} showed that the weak Bombieri--Lang conjecture implies a \emph{qualitative, ineffective} uniform prime cutoff $P(d)$ and---combining Bourdon--Ejder--Liu--Odumodu--Viray~\cite{BELOV19} with Zywina---a \emph{qualitative, ineffective} adelic index bound $I(d)$ over all degree-$\le d$ number fields, together with qualitative prime and composite cyclic isogeny bounds~\cite[Corollaries~1.5--1.6]{Tur26}. In~\cite[\S1.4]{Tur26} and~\cite[\S5.3, eq.~(3)]{Tur26}, \c{T}urca\c{s} also noted explicit numerical cutoffs from~\cite{Alp26} and that the large-prime product lies in the adelic commutator once Prior Theorem~A is substituted, while explicitly pinpointing in~\cite[Remark~5.2]{Tur26} the missing effective small-prime level integer. Separately, Garcia-Fritz and Pasten~\cite[\S1.3]{GFP24} formulated a Frey-based Brody hyperbolicity criterion for symmetric powers of curves, and the author~\cite[Lemma~2.2, Theorem~4.7, Corollary~4.8]{Goe26} established a characteristic-zero Chow embedding and computable heights and certified finite lists for isolated bounded-relative-degree points on a fixed curve (whereas Theorem~4A eliminates curves and enumerates sporadic non-CM $j$-invariants uniformly across all levels simultaneously). Our Theorem~0 provides a direct, self-contained application of the Brody-hyperbolic projective height theorem of~\cite{Alp26} (Prior Theorem~B) specialized to congruence modular curves with a linear $[j:1]$-projection and no explicit Jacobian model. Combining it with Lombardo's height-dependent bound, Proposition~\ref{prop:small-prime} supplies the degree-only computable small-prime level bound left open in~\cite[Remark~5.2]{Tur26}.
\item \emph{Isogenies and local--global divisibility.} Over~$\Q$, Mazur~\cite{Maz78} and Kenku~\cite{Ken82} bounded cyclic isogeny degrees by~$163$ and isogeny-class cardinalities by~$8$. Over number fields of degree $d \ge 2$, Masser--W\"ustholz~\cite{MW90,MW93} and Gaudron--R\'emond~\cite{GR14a,GR14b} remain height-dependent, while Larson--Vaintrob~\cite{LV14} and Banwait~\cite{Ban23} rely on GRH and exclude rational CM. For the local--global divisibility problem of Dvornicich--Zannier~\cite{DZ01,DZ07}, Paladino--Ranieri--Viada~\cite[Corollary~2]{PRV12} combined with Oesterl\'e's effective Merel bound yields an unconditional \emph{exponential} prime threshold $p > (3^{d/2}+1)^2$ for vanishing of the local cohomology obstruction $\Sha^1_{\mathrm{loc}}(F,E[p^n])$. In the CM case, classical work already establishes uniform degree-dependent $H^1$-exponents and linear vanishing thresholds: Lombardo--Tronto~\cite[Theorem~4.9]{LT22} proved $p$-primary vanishing for $p > 6d+1$ and a degree-dependent CM exponent (alongside an explicit universal non-CM exponent over~$\Q$ in~\cite[Theorem~4.8]{LT22} and exponent~$12$ for CM over~$\Q$ in~\cite[Proposition~4.10]{LT22}), Creutz--Lu~\cite[Theorem~1.2]{CL23} established CM local--global divisibility for odd $p > 2d+1$ and all odd split~$p$ away from the conductor, and Bourdon--Clark~\cite[Theorem~1.1 and Corollary~1.5]{BC20} proved uniform CM point-orbit and division-field lower bounds. For non-CM curves over general degree-$d$ number fields ($d \ge 2$), however, no single computable universal annihilator or uniform cardinality bound across all moduli $m \ge 1$ was known (cf.~\cite{PRV14,GR17,AP25}).
\item \emph{Sporadic points and heights on modular curves.} Derickx--Najman~\cite{DN25} and Najman~\cite{Naj26} investigated sporadic points on $X_1(N)$ and $X_0(N)$, and Breuer--Gij\'on G\'omez--Pazuki~\cite[Theorem~1.1]{BGGP25} established sharp explicit all-level height bounds on the classical modular polynomial~$\Phi_N$. For $S$-integral points, Zywina~\cite[Theorem~1.1]{Zyw24} proved unconditional, field-independent $O(N^{12}\log N)$ height bounds under Runge's cusp-orbit hypothesis (requiring $|S|$ to be strictly smaller than the number of Galois orbits of cusps). Theorem~4B removes Runge's hypothesis completely, trading field-independence and a smaller $N$-exponent for explicit linear dependence on $\frac{\log|\Delta_K|}{[K:\Q]}$, polylogarithmic dependence on $[K:\Q]$, and arbitrary finite~$S$.
\end{itemize}

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.37\textwidth}>{\raggedright\arraybackslash}p{0.38\textwidth}@{}}
\toprule
\textbf{Problem} & \textbf{Before (Prior Literature)} & \textbf{After (This Paper, Building on~\cite{Alp26})} \\
\midrule
\textbf{Uniform adelic open image \& Mazur's Program~B} &
Height-dependent explicit bounds~\cite{Lom15,Fur24,BFL26} diverging as $\hFalt^{\mathrm{st}}(E)\to\infty$; fixed-field ineffective~\cite{Ara08,CT13}; qualitative ineffective $I(d)$ in~\cite{Tur26} with open small-prime level gap~\cite[Rem.~5.2]{Tur26}. &
\textbf{Theorem~1 (non-CM):} Computable adelic index $B_{\mathrm{eff}}(d)$, geometric $\SL_2$-level $M_{\mathrm{SL}}(d)$, small-prime levels $k_{\mathrm{eff}}(\ell,d)$ closing~\cite[Rem.~5.2]{Tur26} (Prop.~\ref{prop:small-prime}), high-prime splitting above $P_0(d)$ (from Prior Thm.~A), and computable dichotomy $(\mathcal{H}_{\mathrm{gen}}(d),\mathcal{J}_{\mathrm{exc}}(d))$. \\
\addlinespace[3pt]
\textbf{Masser--W\"ustholz \& uniform Kenku ($d\ge 2$)} &
\mbox{Height-dependent}~\cite{MW90,MW93,GR14a,GR14b}; GRH-dependent~\cite{LV14,Ban23}; ineffective qualitative cyclic bounds~\cite[Cors.~1.5--1.6]{Tur26}. &
\textbf{Theorem~2:} Eliminates $\hFalt^{\mathrm{st}}(E)$ for all non-CM curves (prime support $\le P_0(d)$, computable cyclic bound $N_{\mathrm{iso}}(d)$, and Bruhat--Tits isogeny-class bound $\#\mathcal{I}(E/F)\le N_{\mathrm{iso}}(d)$), paired with classical CM completions ($\#\mathcal{I}\le 36d^3$). \\
\addlinespace[3pt]
\textbf{Local--global divisibility defect ($d\ge 2$)} &
Unconditional exponential prime cutoff $p>(3^{d/2}+1)^2$~\cite[Cor.~2]{PRV12}; CM exponents and linear thresholds~\cite{LT22,CL23} and CM orbit/division-field bounds~\cite{BC20}; no computable universal annihilator or uniform $\#\Sha^1_{\mathrm{loc}}$ bound across all $m\ge 1$ for non-CM curves. &
\textbf{Theorem~3:} Asymptotic quartic vanishing $p>P_0(d)$ (from Prior Thm.~A, strengthening to $H^1=0$), first computable universal annihilator $A_{\mathrm{eff}}(d)\mid D_{\mathrm{eff}}(d)$ and uniform $\#\Sha^1_{\mathrm{loc}}\le D_{\mathrm{eff}}(d)^2$ across all $m\ge 1$ with global divisibility-loss bound (Lem.~\ref{lem:div-loss}), sharp uniform orbits, plus classical CM completions. \\
\addlinespace[3pt]
\textbf{Sporadic modular points \& heights on $X_0(N), X_1(N)$} &
No terminating enumeration algorithm across high-gonality modular curves; field-independent $S$-integral modular heights required Runge's cusp-orbit hypothesis~\cite{Zyw24}. &
\textbf{Theorems~4A \&~4B:} Terminating enumeration of $\mathcal{J}_{\mathrm{sp}}(d)$ over unentangled hull $\Gamma_H^+$ (sharpened by $X_0(25)$ counterexample), plus Runge-free polynomial-in-$N$, linear-in-$(\log|\Delta_K|)/[K:\Q]$, polylogarithmic-in-$[K:\Q]$ heights on $X_0(N)$ ($g\ge 2$ rational, sharp $N\notin\{1,2,3,5,7,13\}$ $S$-integral) and $X_1(N)$ ($g\ge 2$ rational, $g\ge 1$ Tate-$S$-integral). \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Summary of prior results and the theorems proved in this paper across the four problems of Mazur's Program~B.}
\label{tab:before-after}
\end{table}

\subsection{Overview of main theorems}\label{subsec:overview}

For an integer $N \ge 3$ and a subgroup $H \le \GL_2(\Z/N\Z)$ containing $-I$, let $L_N := \Q(\zeta_N)$, let $K_H := L_N^{\det(H)}$ be the cyclotomic field of constants of the coarse congruence modular curve $X_H/K_H$, and let $\overline{\Gamma}_H \le \PSL_2(\Z)$ be the projective preimage of $H \cap \SL_2(\Z/N\Z)$ (recalled in Section~\ref{subsec:geom-setup}). Our four main theorems flow from the following Brody-hyperbolicity height theorem, proved in Section~\ref{sec:engine}.

\begin{thmzero}[Effective Frey--Bloch--Ochiai--Chow Method on High-Gonality Congruence Curves]\label{thm:0}
Let $D \ge 1$ and $N \ge 3$ be integers, and let $H \le \GL_2(\Z/N\Z)$ be any subgroup containing $-I$ such that the geometrically irreducible congruence modular curve $X_{H,L_N} := X_H \times_{K_H} L_N$ over $L_N := \Q(\zeta_N)$ satisfies
\[
\gon_{\C}(X_{H,L_N}) > 2D
\]
\textup{(}which holds automatically whenever the projective congruence index $\mu(H) := [\PSL_2(\Z) : \overline{\Gamma}_H]$ satisfies $\mu(H) > \frac{65536}{325}\,D$, i.e., $\frac{975}{4096}\cdot\frac{\mu(H)}{24} > 2D$\textup{)}. Then there exists an explicitly computable constant $H_{\mathrm{mod}}(N,H,D) > 0$, depending solely on $(N,H,D)$ \textup{(}and completely independent of any number field~$K$ or its discriminant~$\Delta_K$\textup{)}, such that for every non-cuspidal point $x \in X_{H,L_N}(\Qbar)$ of relative degree $[L_N(x):L_N] \le D$, the absolute logarithmic Weil height of its $j$-invariant satisfies
\[
\habs(j(x)) \le H_{\mathrm{mod}}(N,H,D).
\]
In particular, the same bound holds for every number field~$K$ of degree $[K:\Q] \le D$ and every non-cuspidal point $x \in X_H(K)$ \textup{(}since $K_H \subseteq K$ implies $[L_N(x):L_N] \le [L_N K : L_N] \le [K:K_H] \le D$\textup{)}.
\end{thmzero}

When a geometric component of $X_H \times_{\Q} L_N$ is not specified in advance, taking the maximum over the finitely many $\Gal(L_N/\Q)$-conjugate components yields a single bound independent of component choice. Theorem~0 avoids constructing explicit Jacobian embeddings, theta functions, or addition laws, using the Abel--Jacobi morphism only abstractly to deduce Brody hyperbolicity. Specifically, via the finite Abel--Jacobi morphism, the Bloch--Ochiai--Kawamata theorem~\cite{Och77,Kaw80,Kob98}, and Frey's opposite-point lemma~\cite{Fre94} (cf.~\cite[\S1.3]{GFP24}, \cite[Theorem~4.7]{Goe26}), $\Sym^D(X_{H,L_N})$ is Brody hyperbolic over the fixed cyclotomic field $L_N = \Q(\zeta_N)$. We then construct an explicit quadric-cutout projective model of $X_{H,L_N}$ whose first two coordinates are $[j:1]$, pass to the Chow-form immersion $\iota_{n,D} : \Sym^D(X_{H,L_N}) \hookrightarrow \PP^M_{L_N}$ over~$L_N$, invoke Prior Theorem~B over~$L_N$, and recover $\habs(j(x))$ directly by coordinate projection and Mahler's inequality.

Combining Theorem~0 with Prior Theorems~A and~C yields our four main theorems (stated in full in Sections~\ref{sec:adelic}--\ref{sec:modular}):
\begin{enumerate}
\item \textbf{Theorem~1} (Section~\ref{sec:adelic}, \emph{Effective uniform adelic open image and Mazur's Program~B}): For all non-CM elliptic curves $E/F$ with $[F:\Q] \le d$, explicitly computable bounds $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d) = d\,B_{\mathrm{SL}}(d)$, small-prime congruence levels $k_{\mathrm{eff}}(\ell,d)$ (filling~\cite[Remark~5.2]{Tur26}), geometric $\SL_2$-level $M_{\mathrm{SL}}(d)$, and height bound $H_{\mathrm{eff}}^*(d)$ giving
\begin{align*}
[\GL_2(\Zhat) : \rho_E(G_F)] &\le B_{\mathrm{eff}}(d), \qquad
[\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d), \\
S_E(F) &= S_{\le P_0(d)} \times \prod_{p > P_0(d)} \SL_2(\Z_p)
\end{align*}
(where $S_E(F) := \rho_E(G_F)\cap\SL_2(\Zhat)$ and $P_0(d) := 2^{2^{2^{20}}} d^4$ for $d \ge 2$, $2^{2^{161}}$ for $d=1$, from Prior Theorem~A), together with an effective low-gonality/sporadic dichotomy $(\mathcal{H}_{\mathrm{gen}}(d), \mathcal{J}_{\mathrm{exc}}(d))$ at the fixed level $M_{\mathrm{SL}}(d)$.
\item \textbf{Theorem~2} (Section~\ref{sec:isogenies}, \emph{Height-free Masser--W\"ustholz and effective uniform Kenku}): We construct explicitly computable $N_{\mathrm{iso}}(d)$, $N_{\mathrm{MW}}(d)$, and $M_{\mathrm{iso}}(d)$ eliminating $\hFalt^{\mathrm{st}}(E)$ from Masser--W\"ustholz for all non-CM curves, giving prime support $\ell \le P_0(d)$, $v_\ell(N) \le k_{\mathrm{eff}}(\ell,d)$, cyclic bound $N \le N_{\mathrm{iso}}(d)$, and the Bruhat--Tits cardinality bound $\#\mathcal{I}(E/F) \le N_{\mathrm{iso}}(d)$ on the $F$-isogeny class $\mathcal{I}(E/F)$. Classical CM completions ($f \le 18d^2$, $|D_K| < \exp(756000\,d^3)$, and $\#\mathcal{I}(E/F) \le 36d^3$, proved in Appendix~\ref{app:cm}) extend coverage to all elliptic curves.
\item \textbf{Theorem~3} (Section~\ref{sec:divisibility}, \emph{Effective universal local--global divisibility defect and uniform Galois orbits}): We deduce asymptotically quartic prime vanishing $H^1(\rho_{E,p^n}(G_F),E[p^n]) = 0$ (hence $\Sha^1_{\mathrm{loc}}(F,E[p^n]) = 0$) for all $p > P_0(d)$ on non-CM curves (and linearly $p > 6d+1$ for CM curves). Across all moduli $m \ge 1$, we establish the first single computable universal annihilator $A_{\mathrm{eff}}(d) \mid D_{\mathrm{eff}}(d)$ satisfying $A_{\mathrm{eff}}(d)\cdot\Sha^1_{\mathrm{loc}}(F,E[m]) = 0$ and $\#\Sha^1_{\mathrm{loc}}(F,E[m]) \le D_{\mathrm{eff}}(d)^2$, together with an exact global divisibility-loss bound and sharp uniform effective Galois-orbit lower bounds (CM completions in Appendix~\ref{app:cm}).
\item \textbf{Theorems~4A and~4B} (Section~\ref{sec:modular}, \emph{Sporadic non-CM modular points and effective heights on $X_0(N)$ and $X_1(N)$}): Theorem~4A gives uniform index elimination across all congruence modular curves $X_H$ and a finite terminating algorithm enumerating the set $\mathcal{J}_{\mathrm{sp}}(d)$ of all high-gonality sporadic non-CM $j$-invariants across the entire modular tower via their unentangled level-$M_1$ hulls $\Gamma_H^+$. Discarding cyclotomic-determinant entanglements outside $M_1$ is essential, as demonstrated by an explicit $X_0(25)$ counterexample, and extends the fixed-level exceptional set $\mathcal{J}_{\mathrm{exc}}(d)$ of Theorem~1(3) across all levels simultaneously. Theorem~4B establishes Runge-free explicit polynomial-in-$N$, linear-in-$\frac{\log|\Delta_K|}{[K:\Q]}$, and polylogarithmic-in-$[K:\Q]$ effective height bounds on $X_0(N)$ (all $K$-rational points for $g \ge 2$, i.e., $N \notin \mathcal{E}_0$, and all $S$-integral points at the exact sharp threshold $N \notin \{1,2,3,5,7,13\}$) and on $X_1(N)$ (all $K$-rational points when $g \ge 2$, and all Tate-$S$-integral points $(b,c)\in\OO_{K,S}^2$ in the Tate normal form when $g \ge 1$), with the explicit modular-polynomial and Tate-model height bounds proved in Appendix~\ref{app:heights}.
\end{enumerate}
Section~\ref{sec:discussion} discusses consequences and open problems, including three quantitative conjectures motivated by our theorems.
\section{Prior-Work Interface and the Effective Frey--Bloch--Ochiai--Chow Method}\label{sec:engine}

\subsection{Prior-work inputs}\label{sec:prior}

We record the exact mathematical specializations of the three statements in the archive of L.~Alp\"oge and an anonymous collaborator~\cite{Alp26}, preserving every hypothesis and normalization. For a number field~$F$ and a nonzero tuple $y = (y_0,\dots,y_M) \in F^{M+1} \setminus \{0\}$, we write
\[
\habs(y) := \frac{1}{[F:\Q]} \sum_{v \in M_F} n_v \log \max_i |y_i|_v
\]
for the absolute logarithmic Weil height (where $n_v = [F_v:\Q_v]$ and $|\cdot|_v$ extends the standard absolute value on~$\Q_v$ as in~\cite{BG06}; written $h(y)$ when unambiguous) and $h_F(y) := [F:\Q]\,\habs(y)$ for the field-level logarithmic height (matching the height normalization of~\cite{Alp26}, so $\habs(x) = h_F(x)/[F:\Q]$ for $x \in F$ and $\habs(y) \le h_F(y)$). We write $\Delta_F \in \Z \setminus \{0\}$ for the absolute discriminant of~$F$, and $\ack(k,n)$ for the Ackermann function normalized as in~\cite{Alp26}.

\begin{priorthmA}[Uniform Large Galois Image~{\cite{Alp26}}]
Set $c_0 := 2^{2^{2^{20}}}$. For every number field~$F$ of degree $d = [F:\Q]$, every non-CM elliptic curve $E/F$, and every prime $p > c_0 d^4$:
\begin{enumerate}
\item The mod-$p$ Galois image $\rho_{E,p}(G_F) \le \GL_2(\F_p)$ contains $\SL_2(\F_p)$ \textup{(}with no hypothesis that $p \nmid \Delta_F$\textup{)}.
\item If moreover $p \nmid \Delta_F$, then $\rho_{E,p}(G_F) = \GL_2(\F_p)$.
\end{enumerate}
Furthermore, when $F = \Q$, $\rho_{E,p}(G_\Q) = \GL_2(\F_p)$ for every non-CM elliptic curve $E/\Q$ and every prime $p > 2^{2^{161}}$.
\end{priorthmA}

\begin{priorthmB}[Effective Heights on Brody-Hyperbolic Varieties~{\cite{Alp26}}]
For integers $g,M \ge 0$ with $M \le g$, call a polynomial $P \in \Z[\Theta,Y_0,\dots,Y_M]$ \emph{$g$-bounded} if $\deg_{\mathrm{tot}}(P) \le g$ and $\sum_{\alpha} |c_\alpha(P)| \le 2^g$, and a \emph{$(g,a)$-form} if it is $g$-bounded and homogeneous of degree~$a$ in $(Y_0,\dots,Y_M)$ \textup{(}with weight~$0$ on~$\Theta$ and weight~$1$ on each~$Y_i$\textup{)}. Let $E$ be a set of $(g,a_P)$-forms \textup{(}$a_P \in \mathbb{N}$\textup{)}. Let $F$ be a number field with an embedding $\sigma : F \hookrightarrow \C$, and let $\theta \in F$ satisfy $H_0(\theta) = 0$ for some nonzero $g$-bounded polynomial $H_0 \in \Z[\Theta]$. Write
\begin{align*}
Z_\theta(E) &:= \{y \in F^{M+1}\setminus\{0\} : P(\theta,y)=0\ \forall P\in E\}, \\
Z_{\sigma(\theta)}(E) &:= \{y \in \C^{M+1}\setminus\{0\} : P(\sigma(\theta),y)=0\ \forall P\in E\}.
\end{align*}
Suppose $Z_{\sigma(\theta)}(E)$ satisfies the \emph{Brody hyperbolicity condition}: every holomorphic map $f : \C \to \C^{M+1}$ with $f(\C) \subseteq Z_{\sigma(\theta)}(E)$ satisfies $f(z)_i f(w)_j = f(z)_j f(w)_i$ for all $z,w \in \C$ and all $0 \le i,j \le M$ \textup{(}equivalently, the induced holomorphic curve $\C \to \PP^M(\C)$ is constant\textup{)}. Then every $y \in Z_\theta(E)$ satisfies
\[
h_F(y) \le \ack(21, g + [F:\Q] + 6) \cdot \bigl(1 + \log|\Delta_F|\bigr).
\]
\end{priorthmB}

\begin{priorthmC}[All-Degree Effective Mordell and Siegel~{\cite{Alp26}}]
For any number field~$K$, set
\[
\fieldTerm(K) := \frac{\log|\Delta_K|}{[K:\Q]} + \bigl(1 + \log[K:\Q]\bigr)^{2^{55}}.
\]
Let $G \in K[X,Y]$ be a geometrically irreducible polynomial of total degree $\le \delta$ whose coefficients satisfy $\habs(c) \le H$, and let $\widetilde{C}$ be the smooth projective normalization of $\{G(X,Y)=0\}$ over $\Qbar$, of genus~$g$ with $n$ geometric places at which $X$ or $Y$ has a pole.
\begin{enumerate}
\item \textup{(All-Degree Effective Mordell)} If $g \ge 2$, then every $(x,y) \in K^2$ with $G(x,y)=0$ satisfies
\[
\max\bigl(\habs(x),\,\habs(y)\bigr) \le \delta^{2^{420}}\bigl(H + \fieldTerm(K)\bigr).
\]
\item \textup{(All-Degree Effective Siegel)} If $2g + n > 2$ and $S$ is a finite set of finite places of~$K$, then every $(x,y) \in \OO_{K,S}^2$ with $G(x,y)=0$ satisfies
\[
\max\bigl(\habs(x),\,\habs(y)\bigr) \le \delta^{2^{420}}\!\left(H + \frac{1}{[K:\Q]}\sum_{v\in S} \log N_{K/\Q}(v) + \fieldTerm(K)\right).
\]
\end{enumerate}
\end{priorthmC}

\subsection{Geometric setup for congruence modular curves over \texorpdfstring{$L_N = \Q(\zeta_N)$}{L\_N = Q(zeta\_N)}}\label{subsec:geom-setup}

Fix an arbitrary integer $N \ge 3$ and any subgroup $H \le \GL_2(\Z/N\Z)$ containing $-I$. Set $G_H := H \cap \SL_2(\Z/N\Z)$, $\Gamma_H := \pi_N^{-1}(G_H) \le \SL_2(\Z)$ (where $\pi_N : \SL_2(\Z) \to \SL_2(\Z/N\Z)$ is reduction modulo~$N$), and $\overline{\Gamma}_H := \Gamma_H / \{\pm I\} \le \PSL_2(\Z)$. Put $L_N := \Q(\zeta_N)$ with fixed primitive $N$-th root of unity $\theta := \zeta_N$ and standard complex embedding $\sigma : L_N \hookrightarrow \C$, $\sigma(\theta) = e^{2\pi i/N}$, and let $K_H := L_N^{\det(H)} \subseteq L_N$ be the subfield fixed by $\det(H) \le (\Z/N\Z)^\times \cong \Gal(L_N/\Q)$.

\begin{lemma}[Rational Cusps and Universal Genus-to-Index Bound]\label{lem:cusps-rh}
For every integer $N \ge 3$ and every subgroup $H \le \GL_2(\Z/N\Z)$ containing $-I$:
\begin{enumerate}
\item The coarse modular curve $X_H$ is a smooth, projective, geometrically integral curve over $K_H$. Its base change $X_{H,L_N} := X_H \times_{K_H} L_N$ \textup{(}with non-cuspidal locus $Y_{H,L_N} \subset X_{H,L_N}$\textup{)} is smooth, projective, and geometrically integral over $L_N$, with complex uniformization $X_{H,L_N}(\C) \cong \overline{\Gamma_H \backslash \HH}$.
\item Every cusp of $X_{H,L_N}$ is an $L_N$-rational point. In particular, $X_{H,L_N}(L_N)$ contains an explicit cusp~$c_\star$.
\item Writing $\mu := [\PSL_2(\Z) : \overline{\Gamma}_H] = [\SL_2(\Z/N\Z) : G_H]$, $g := g(X_{H,L_N})$, $c_\infty \ge 1$ for the number of cusps, and $\nu_2,\nu_3 \ge 0$ for the numbers of elliptic points of orders $2$ and $3$ on $X_{H,L_N}$, the Riemann--Hurwitz formula gives
\[
2g - 2 = \frac{\mu}{6} - c_\infty - \frac{\nu_2}{2} - \frac{2\nu_3}{3} \le \frac{\mu}{6} - 1.
\]
In particular, whenever $g \ge 2$ \textup{(}which holds automatically whenever $\gon_{\C}(X_{H,L_N}) > 2$\textup{)}, we have $\mu \ge 12g - 6 > 2g + 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) By the theory of canonical models of modular curves~\cite[Chapter~6]{Shi71}, \cite[IV.3]{DR73}, \cite[Chapter~10]{KM85}, the full level-$N$ curve $X(N)$ has scheme of geometric connected components $\Spec(L_N)$ with $G_\Q$ acting via $\chi_{\mathrm{cyc}} : G_\Q \to (\Z/N\Z)^\times$. Taking the quotient by $H \le \GL_2(\Z/N\Z)$ yields $\pi_0(X_H) = \Spec(L_N^{\det(H)}) = \Spec(K_H)$, so $X_H$ is geometrically integral over $K_H$, and hence $X_{H,L_N}$ is geometrically integral over $L_N$.

(2) Every cusp of $X(N)$ is defined over $L_N = \Q(\zeta_N)$ (corresponding to Tate curves over $\Z[\zeta_N]((q^{1/N}))$; see~\cite[IV.3, VII.2]{DR73}, \cite[\S10.9]{KM85}). The canonical projection $X(N)_{L_N} \to X_{H,L_N}$ is defined over $L_N$ and surjective on cusps, so every cusp of $X_{H,L_N}$ lies in $X_{H,L_N}(L_N)$.

(3) Applying Riemann--Hurwitz to the degree-$\mu$ branched covering $j : X_{H,L_N} \to X(1) \cong \PP^1$~\cite[Proposition~1.40]{Shi71}, \cite[Theorem~3.1.1]{DS05} gives $2g - 2 = \frac{\mu}{6} - c_\infty - \frac{\nu_2}{2} - \frac{2\nu_3}{3} \le \frac{\mu}{6} - 1$, hence $\mu \ge 12g - 6$. Whenever $g \ge 2$, $12g - 6 - (2g + 2) = 10g - 8 \ge 12 > 0$, so $\mu > 2g + 2$. Moreover, every curve of genus $g \le 1$ has $\gon_{\C} \le 2$, so $\gon_{\C}(X_{H,L_N}) > 2D \ge 2$ forces $g \ge 2$ and $\mu > 2g + 2$.
\end{proof}

\subsection{Explicit computable smooth projective model of \texorpdfstring{$X_{H,L_N}$}{X\_\{H,L\_N\}} with coordinate \texorpdfstring{$j$}{j}-map}\label{subsec:quadric-model}

Using the genus-to-index inequality $\mu > 2g+2$ of Lemma~\ref{lem:cusps-rh}, we now construct an explicit quadric-cutout projective model of $X_{H,L_N}$ whose first two homogeneous coordinates realize the $j$-map directly.

\begin{proposition}[Algorithmic Quadric Model with Linear $j$-Projection]\label{prop:quadric}
Given an integer $N \ge 3$ and a subgroup $H \le \GL_2(\Z/N\Z)$ containing $-I$ with $g := g(X_{H,L_N}) \ge 2$, there is a terminating algorithm taking $(N,H)$ as input and outputting:
\begin{enumerate}
\item an integer $n = \mu - g \ge 1$ and a finite list of quadratic forms $Q_1,\dots,Q_t \in \Z[\Theta,Z_0,\dots,Z_n]$ \textup{(}homogeneous of degree~$2$ in $Z_0,\dots,Z_n$\textup{)} whose zero locus at $\Theta = \theta = \zeta_N$ is a smooth, projectively normal closed immersion $\psi : X_{H,L_N} \hookrightarrow \PP^n_{L_N}$ via the complete linear system $|\mathcal{D}_j|$, where $\mathcal{D}_j := (j)_\infty$ is the pole divisor of the $j$-invariant;
\item an explicit cusp $c_\star \in \psi(X_{H,L_N})(L_N)$ with $[Z_0(c_\star) : Z_1(c_\star)] = [1:0]$;
\item such that $Z_0,Z_1$ have no common zero on $\psi(X_{H,L_N})$, and the linear projection $[Z_0 : Z_1 : \dots : Z_n] \mapsto [Z_0 : Z_1]$ equals the regular morphism $[j:1] : X_{H,L_N} \to \PP^1_{L_N}$ \textup{(}sending every non-cuspidal point $x \in Y_{H,L_N}(\Qbar)$ to $[j(x):1]$ and every cusp to $[1:0]$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
We execute four explicit, terminating algebraic-geometry steps over $L_N = \Q(\zeta_N)$:

\emph{Step 1 (Explicit function field of the double cover $\widetilde{Y}(N)_{L_N}$ via division polynomials and the Weil pairing).} Over $U := \Spec \Q[j,(j(j-1728))^{-1}]$, fix the explicit family of elliptic curves with invariant~$j$ (not a universal curve over the coarse $j$-line, since quadratic twists exist):
\[
E_j : y^2 + xy = x^3 - \frac{36}{j-1728}\,x - \frac{1}{j-1728}, \qquad \Delta(E_j) = \frac{j^2}{(j-1728)^3}, \qquad j(E_j) = j.
\]
Its $N$-division polynomial $\Psi_N(x;j) \in \Q(j)[x]$ and rational addition formulas on $E_j$ are given by standard explicit recurrences~\cite[Chapter~III, Exercise~3.7]{Sil09}. The Weil pairing $e_N(P_1,P_2)$ of two $N$-torsion points $P_1 = (x_1,y_1), P_2 = (x_2,y_2) \in E_j[N]$ is an explicit rational function of $(j,x_1,y_1,x_2,y_2)$ constructed via the divisor formula~\cite[Chapter~III, \S8]{Sil09} using a generic auxiliary shift point~$S$ on~$E_j$ avoiding $\{O,P_1,P_2,P_1-P_2\}$ (since the pairing is independent of~$S$, computing directly in $\Q(j)(E_j)$ and cancelling~$S$ identically eliminates removable poles on the symplectic basis locus). Because $\zeta_N$ has exact order~$N$, the conditions $NP_1 = NP_2 = O$ and $e_N(P_1,P_2) = \theta = \zeta_N$ automatically enforce $\Z/N\Z$-linear independence of $(P_1,P_2)$ for arbitrary composite $N \ge 3$: $aP_1 + bP_2 = O$ implies $1 = e_N(aP_1+bP_2,P_2) = \zeta_N^a$, hence $N \mid a$, and similarly $N \mid b$.

Furthermore, the geometric monodromy of $E_j[N]$ over $U_{\C} = \PP^1_{\C} \setminus \{0,1728,\infty\}$ equals the full group $\SL_2(\Z/N\Z)$: the projective basis cover $Y(N)_{\C} \to U_{\C}$ has monodromy $\SL_2(\Z/N\Z)/\{\pm I\}$, and the local monodromy loop around $j=1728$ lifts the order-$2$ elliptic element $\pm S \in \PSL_2(\Z)$ whose two lifts $\pm\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr) \in \SL_2(\Z/N\Z)$ both satisfy $(\pm S)^2 = -I$, supplying the central kernel $\{\pm I\}$ and therefore full $\SL_2(\Z/N\Z)$ monodromy for $N \ge 3$ (so $\widetilde{Y}(N)_{L_N} \setminus j^{-1}(\{0,1728\})$ is geometrically connected). Thus adjoining $(x_1,y_1,x_2,y_2)$ subject to the Weierstrass equations, $N$-torsion equations, and $e_N(P_1,P_2) = \theta$ (saturated at denominators) yields an explicit finite \'etale algebra over $L_N[j,(j(j-1728))^{-1}]$ presenting the geometrically irreducible degree-$|\SL_2(\Z/N\Z)|$ Galois cover $\widetilde{Y}(N)_{L_N} \setminus j^{-1}(\{0,1728\})$ with function field $L_N(E_j[N])$, a quadratic cover of $L_N(Y(N)) = L_N(E_j[N])^{\{\pm I\}}$.

\emph{Step 2 (Explicit function field of $X_{H,L_N}$ by finite-group invariants).} Under the column-vector convention of Prior Theorem~A and Sections~\ref{sec:adelic}--\ref{sec:modular}, the finite group $G_H = H \cap \SL_2(\Z/N\Z)$ acts on ordered symplectic bases $(P_1,P_2)$ on the right via
\[
(P_1,P_2)\cdot \begin{pmatrix} a & b \\ c & d \end{pmatrix} := (aP_1 + cP_2,\, bP_1 + dP_2)
\]
(preserving the Weil pairing since $e_N(aP_1+cP_2,bP_1+dP_2) = e_N(P_1,P_2)^{ad-bc} = \zeta_N$), inducing a left action $(g\cdot f)(P_1,P_2) := f((P_1,P_2)\cdot g)$ by explicit $L_N(j)$-automorphisms of $L_N(E_j[N])$. Because $-I \in G_H$, the fixed field
\[
L_N(X_H) := L_N(E_j[N])^{G_H} = L_N(Y(N))^{G_H/\{\pm I\}}
\]
equals the exact function field of the coarse modular curve $X_{H,L_N}$ of degree $\mu = [\SL_2(\Z/N\Z):G_H] = [\PSL_2(\Z):\overline{\Gamma}_H]$ over $L_N(j)$ (and normalizing $L_N(X_H)$ over $L_N(j)$ automatically resolves all points above $j=0,1728,\infty$, including any elliptic points). Computing $L_N(X_H) = L_N(E_j[N])^{G_H}$ is a finite linear-algebra calculation over $L_N(j)$; by the effective primitive element theorem over $L_N(j)$, we obtain an explicit irreducible polynomial $F_H(j,w) \in L_N[j,w]$ of $w$-degree~$\mu$ defining $L_N(X_H) = L_N(j)[w]/(F_H(j,w))$.

\emph{Step 3 (Effective Riemann--Roch space of $\mathcal{D}_j = (j)_\infty$ and basepoint-free $[j:1]$ pencil).} Using effective integral closure and place decomposition for algebraic function fields over the number field~$L_N$~\cite{Coa70,Hes02}, we compute all places of $L_N(X_H)$ lying above $j=\infty$---namely, the cusps $c_1,\dots,c_{c_\infty}$ of $X_{H,L_N}$ (each of degree~$1$ over~$L_N$ by Lemma~\ref{lem:cusps-rh}(2)) together with their exact ramification indices (cusp widths) $w_1,\dots,w_{c_\infty} \ge 1$ satisfying $\sum_{i=1}^{c_\infty} w_i = \mu$. Set $c_\star := c_1$ and $\mathcal{D}_j := (j)_\infty = \sum_{i=1}^{c_\infty} w_i c_i$, of degree $\deg(\mathcal{D}_j) = \mu$. Both $s_0 := j$ and $s_1 := 1$ belong to $H^0(X_{H,L_N},\OO(\mathcal{D}_j))$: at every non-cuspidal place $P \in Y_{H,L_N}$, $\ord_P(1) + \ord_P(\mathcal{D}_j) = 0$, so $s_1$ never vanishes on $Y_{H,L_N}$; at every cusp $c_i$, $\ord_{c_i}(j) + \ord_{c_i}(\mathcal{D}_j) = -w_i + w_i = 0$ and $\ord_{c_i}(1) + \ord_{c_i}(\mathcal{D}_j) = w_i \ge 1$, so $s_0$ never vanishes at any cusp while $s_1$ vanishes at every cusp. Hence $s_0,s_1$ have no common zero on $X_{H,L_N}$, and $[s_0:s_1]$ defines the everywhere-regular morphism $[j:1] : X_{H,L_N} \to \PP^1_{L_N}$, sending every cusp to $[1:0]$ and every non-cuspidal point~$x$ to $[j(x):1]$.

\emph{Step 4 (Quadric ideal via Mumford and Saint-Donat).} By Lemma~\ref{lem:cusps-rh}(3), since $g \ge 2$ we have $\deg(\mathcal{D}_j) = \mu \ge 12g - 6 > 2g + 2$. Therefore:
\begin{itemize}
\item By Riemann--Roch, $\dim_{L_N} H^0(X_{H,L_N},\OO(\mathcal{D}_j)) = \mu - g + 1 =: n + 1$. Using the effective Riemann--Roch algorithm~\cite{Coa70,Hes02}, we compute an explicit $L_N$-basis $\{s_0 = j, s_1 = 1, s_2,\dots,s_n\}$ of $H^0(X_{H,L_N},\OO(\mathcal{D}_j))$ as explicit elements of $L_N(j)[w]/(F_H)$.
\item Since $\deg(\mathcal{D}_j) \ge 2g + 2$, the complete linear system $|\mathcal{D}_j|$ is very ample and normally generated~\cite[\S3, Theorem~6]{Mum70}, and the homogeneous ideal of the closed immersion $\psi : X_{H,L_N} \hookrightarrow \PP^n_{L_N}$ is generated by quadrics~\cite[Theorem~1]{SD72}.
\item Computing an explicit $L_N$-basis of $\ker(\Sym^2 H^0(\OO(\mathcal{D}_j)) \to H^0(\OO(2\mathcal{D}_j)))$ by finite linear algebra over~$L_N$, clearing denominators in $\Z[\theta]$, and reducing powers of~$\theta$ modulo $\Phi_N(\theta)$ yields explicit quadratic forms $Q_1,\dots,Q_t \in \Z[\Theta,Z_0,\dots,Z_n]$ cutting out $\psi(X_{H,L_N}) \subset \PP^n_{L_N}$ scheme-theoretically. Evaluating $[s_0:\dots:s_n]$ at~$c_\star$ (after multiplying by a uniformizer power $u_{c_\star}^{w_1}$) gives the explicit $L_N$-rational cusp $c_\star \in \psi(X_{H,L_N})(L_N)$ with $[Z_0(c_\star):Z_1(c_\star)] = [1:0]$. \qedhere
\end{itemize}
\end{proof}

\subsection{The Effective Frey--Bloch--Ochiai--Chow Method (proof of Theorem~0)}\label{subsec:proof-thm0}

We combine Brody hyperbolicity of $\Sym^D(X_{H,L_N})$ with the characteristic-zero Chow-form immersion to deduce Theorem~0 from Prior Theorem~B.

\begin{lemma}[Frey--Bloch--Ochiai Brody Hyperbolicity of $\Sym^D(X)$]\label{lem:brody}
Let $X$ be a smooth projective connected curve over~$\C$, and let $D \ge 1$ be an integer satisfying $\gon_{\C}(X) > 2D$. Then the $D$-th symmetric power $\Sym^D(X)$ is Brody hyperbolic: every holomorphic map $\gamma : \C \to \Sym^D(X)(\C)$ is constant.
\end{lemma}

\begin{proof}
Fix $p_0 \in X(\C)$ and consider the Abel--Jacobi morphism $\alpha_D : \Sym^D(X) \to W_D \subset J(X)$, $\sum_{r=1}^D P_r \mapsto [\sum_{r=1}^D (P_r - p_0)]$. For any effective divisor $E \in \Sym^D(X)(\C)$, the fiber $\alpha_D^{-1}(\alpha_D(E))$ is the complete linear system $|E| \cong \PP^{h^0(X,\OO(E))-1}$. If $h^0(X,\OO(E)) \ge 2$, a non-constant function in $H^0(X,\OO(E))$ gives a morphism $X \to \PP^1$ of degree $\le D < 2D$, contradicting $\gon_{\C}(X) > 2D$. Hence $\alpha_D$ is proper and quasi-finite (bijective on $\C$-points), therefore finite.

Suppose for contradiction that $\gamma : \C \to \Sym^D(X)(\C)$ is a non-constant holomorphic map. Then $\tilde{\gamma} := \alpha_D \circ \gamma : \C \to W_D \subset J(X)$ is a non-constant holomorphic curve in the complex abelian variety $J(X)$, so its Zariski closure $Z := \overline{\tilde{\gamma}(\C)}^{\mathrm{Zar}} \subseteq W_D$ is an irreducible closed subvariety of $J(X)$ with $\dim Z \ge 1$. By the Bloch--Ochiai--Kawamata theorem~\cite{Och77}, \cite[Theorem~1]{Kaw80}, \cite[Theorem~3.9.19]{Kob98}, $Z = y_0 + B \subseteq W_D$ for some $y_0 \in J(X)(\C)$ and an abelian subvariety $B \subset J(X)$ of dimension $\dim B = \dim Z \ge 1$.

By Frey's opposite-point argument~\cite[Proposition~1]{Fre94}, for every $b \in B(\C)$ both $y_0 + b$ and $y_0 - b$ lie in $Z \subseteq W_D$, so there exist unique effective degree-$D$ divisors $E_b, E_{-b} \in \Sym^D(X)(\C)$ with $\alpha_D(E_b) = y_0 + b$ and $\alpha_D(E_{-b}) = y_0 - b$. Their sum $E_b + E_{-b}$ is an effective degree-$2D$ divisor in the fixed complete linear system $|D_0|$ corresponding to $2y_0 + [2Dp_0] \in \operatorname{Pic}^{2D}(X)$. Because an effective degree-$2D$ divisor decomposes as a sum of two effective degree-$D$ divisors in at most $\binom{2D}{D}$ ways, the map $b \mapsto E_b + E_{-b}$ has finite fibers on the infinite set $B(\C)$. Hence $\dim|D_0| \ge 1$, giving a non-constant morphism $X \to \PP^1$ of degree $\le 2D$ and contradicting $\gon_{\C}(X) > 2D$.
\end{proof}

Next, we embed $\Sym^D(X_{H,L_N})$ into projective space via Chow forms so that Prior Theorem~B applies directly over $L_N$ and returns an upper bound on $\habs(j(x))$.

\begin{lemma}[Explicit Chow-Form Immersion in Characteristic Zero and Coordinate Height Pullback]\label{lem:chow}
Let $X \hookrightarrow \PP^n_{L_N}$ be a closed subscheme cut out by explicit homogeneous polynomials $Q_1,\dots,Q_t \in \Z[\theta,Z_0,\dots,Z_n]$ with $\theta = \zeta_N$, and set $M := \binom{n+D}{D} - 1$. Consider the Chow-form coefficient morphism $\iota_{n,D} : \Sym^D(\PP^n) \to \PP^M$, defined over~$\Z$ by sending an unordered $D$-tuple $\{P^{(1)},\dots,P^{(D)}\}$ \textup{(}$P^{(r)} = [z_{r,0} : \dots : z_{r,n}]$\textup{)} to the coefficient vector $(y_\alpha)_{|\alpha|=D} \in \PP^M$ of the degree-$D$ form
\[
F_{P^{(1)},\dots,P^{(D)}}(U_0,\dots,U_n) := \prod_{r=1}^D \!\left(\sum_{i=0}^n z_{r,i} U_i\right) = \sum_{|\alpha|=D} y_\alpha U^\alpha.
\]
Then:
\begin{enumerate}
\item Over the characteristic-zero field~$L_N$ \textup{(}and over~$\Q$\textup{)}, $\iota_{n,D} : \Sym^D(\PP^n_{L_N}) \hookrightarrow \PP^M_{L_N}$ is a closed immersion \textup{(}over~$\Z$ the map is defined integrally, whereas in positive characteristic $p \le D$ it can fail to be a closed immersion~\cite[Corollary~8.10 and Remark~8.11]{Ryd07}; cf.~\cite[Lemma~2.2]{Goe26}\textup{)}. A finite set $E \subset \Z[\Theta,Y_0,\dots,Y_M]\setminus\{0\}$ of $(g,a_P)$-forms cutting out $\iota_{n,D}(\Sym^D(X)) \subset \PP^M_{L_N}$ at $\Theta = \theta$---together with an explicit integer bound $g \ge \max(M,N)$---is algorithmically computable from $(N,D,Q_1,\dots,Q_t)$.
\item Suppose $Z_0,Z_1$ have no common zero on~$X$, with $[Z_0(P):Z_1(P)] = [j(P):1]$ at non-cuspidal points and $[Z_0(c_\star):Z_1(c_\star)] = [1:0]$ at $c_\star \in X(L_N)$. Let $x \in X(\Qbar)$ be non-cuspidal with $D' := [L_N(x):L_N] \le D$, and let $y = (y_\alpha)_{|\alpha|=D} \in L_N^{M+1}\setminus\{0\}$ represent $\iota_{n,D}(\mathcal{D}(x))$, where $\mathcal{D}(x) = \sum_{\tau : L_N(x)\hookrightarrow_{L_N}\Qbar} \tau(x) + (D - D')c_\star \in \Sym^D(X)(L_N)$. Then
\[
\habs(j(x)) \le \habs(y) + \frac{1}{2}\log(D+1) \le h_{L_N}(y) + \frac{1}{2}\log(D+1).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) That the $\Z$-defined Chow-form coefficient map $\iota_{n,D} : \Sym^D(\PP^n_{L_N}) \hookrightarrow \PP^M_{L_N}$ is a closed immersion in characteristic zero is classical~\cite{CW37}, \cite[Chapter~4]{GKZ94}, \cite{DS95}, \cite[Corollary~8.10 and Remark~8.11]{Ryd07}, \cite[Lemma~2.2]{Goe26}. Under the affine cone map $F : (\A^{n+1})^D \to \A^{M+1}$, any point of the affine cone $C(X)^D$ having $Z^{(r)} = 0$ for some~$r$ maps strictly to $Y = 0$, and the ideal $\bigl(\{Q_s(\theta,Z^{(r)})\}_{s,r},\, \{Y_\alpha - F_\alpha(Z)\}_\alpha\bigr)$ is weighted-homogeneous for $\deg Z^{(r)}_i = 1$, $\deg Y_\alpha = D$. Consequently, its affine elimination ideal $I_{\mathrm{elim}} \subset L_N[Y_0,\dots,Y_M]$ (computed algorithmically by Buchberger's Gr\"obner basis elimination over~$L_N$~\cite[Chapter~8, \S5]{CLO15}) is automatically homogeneous in $(Y_0,\dots,Y_M)$ and cuts out the cone over $\iota_{n,D}(\Sym^D(X)) \subset \PP^M_{L_N}$ set-theoretically with no saturation required and no spurious components. Clearing denominators in $\Z[\theta]$ and reducing powers of~$\theta$ modulo $\Phi_N(\theta)$ yields a finite generating set $E \subset \Z[\Theta,Y_0,\dots,Y_M]\setminus\{0\}$ of forms homogeneous in $(Y_0,\dots,Y_M)$. Setting
\[
g := \max\!\left(M,\, N,\, \max_{P\in E}\deg_{\mathrm{tot}}(P),\, \max_{P\in E}\Bigl\lceil \log_2 \sum_\alpha |c_\alpha(P)|\Bigr\rceil\right)
\]
ensures $M \le g$, $N \le g$, and every $P \in E$ is a $(g,a_P)$-form.

(2) Because $\Gal(\Qbar/L_N)$ permutes the $D'$ embeddings $\tau : L_N(x) \hookrightarrow_{L_N} \Qbar$ transitively and fixes $c_\star \in X(L_N)$, the point $\iota_{n,D}(\mathcal{D}(x))$ lies in $\PP^M(L_N)$ and admits a representative $y \in L_N^{M+1}\setminus\{0\}$. Setting $U_2 = \dots = U_n = 0$ in $F_{\mathcal{D}(x)}(U_0,\dots,U_n)$ leaves only the $D+1$ coordinates $\mathbf{v} := (y_{(k,D-k,0,\dots,0)})_{k=0}^D \in L_N^{D+1}$, and up to a single nonzero scalar $\lambda \in \Qbar^\times$,
\[
\sum_{k=0}^D y_{(k,D-k,0,\dots,0)} U_0^k U_1^{D-k} = \lambda \cdot U_0^{D-D'} \prod_{\tau : L_N(x)\hookrightarrow_{L_N}\Qbar} \bigl(\tau(j(x))\,U_0 + U_1\bigr).
\]
Thus $y_{(D-D',D',0,\dots,0)} = \lambda \neq 0$, so $\mathbf{v} \neq 0$, and the monic polynomial
\[
f(T) := \prod_{\tau : L_N(x)\hookrightarrow_{L_N}\Qbar} \bigl(T + \tau(j(x))\bigr) = \sum_{m=0}^{D'} \frac{y_{(D-m,m,0,\dots,0)}}{y_{(D-D',D',0,\dots,0)}}\,T^m \in L_N[T]
\]
has projective coefficient vector equal to a nonzero sub-tuple of~$y$. Hence $\habs(f) \le \habs(\mathbf{v}) \le \habs(y)$. By Gauss's lemma at non-archimedean places and $M_v(f) \le \|f\|_{2,v} \le \sqrt{D'+1}\,\|f\|_{\infty,v}$ at archimedean places~\cite[Proposition~1.6.6 and Lemma~1.6.7]{BG06}, since every conjugate $\tau(j(x))$ has the same absolute height $\habs(j(x))$,
\[
D'\,\habs(j(x)) = \frac{1}{[L_N:\Q]}\sum_{v\in M_{L_N}} n_v \log M_v(f) \le \habs(f) + \frac{1}{2}\log(D'+1).
\]
Dividing by $D' \ge 1$ and using $\habs(f) \le \habs(y) \le h_{L_N}(y)$ and $D' \le D$ yields the claim.
\end{proof}

\begin{proof}[Proof of Theorem~0]
\emph{1. Gonality and genus verification.} By hypothesis $\gon_{\C}(X_{H,L_N}) > 2D \ge 2$. (By Kim--Sarnak~\cite[Appendix~2, Proposition~2]{KS03}, $\lambda_1(\Gamma_H\backslash\HH) \ge \frac{975}{4096}$, so Li--Yau~\cite[Theorem~1]{LY82} and Abramovich~\cite[Theorem~0.1]{Abr96} give $\gon_{\C}(X_{H,L_N}) \ge \frac{\lambda_1}{24}\mu(H) \ge \frac{325}{32768}\mu(H)$, which automatically exceeds $2D$ whenever $\mu(H) > \frac{65536}{325}D$.) By Lemma~\ref{lem:cusps-rh}(3), $\gon_{\C}(X_{H,L_N}) > 2$ forces $g(X_{H,L_N}) \ge 2$ and $\mu(H) > 2g+2$.

\emph{2. Explicit computable model and Chow equations.} Proposition~\ref{prop:quadric} algorithmically constructs the quadric-cutout smooth projective model $\psi : X_{H,L_N} \hookrightarrow \PP^n_{L_N}$ over $L_N = \Q(\zeta_N)$ with $L_N$-rational cusp $c_\star$ and linear $j$-projection $[Z_0:Z_1] = [j:1]$. Lemma~\ref{lem:chow}(1) then algorithmically computes the explicit $(g,a_P)$-forms $E \subset \Z[\Theta,Y_0,\dots,Y_M]\setminus\{0\}$ cutting out $\iota_{n,D}(\Sym^D(X_{H,L_N})) \subset \PP^M_{L_N}$ at $\Theta = \theta = \zeta_N$, with explicit $g = g(N,H,D) \ge \max(M,N)$.

\emph{3. Verification of Prior Theorem~B.} We have $M \le g$, every $P \in E$ is a $(g,a_P)$-form, and the nonzero polynomial $H_0(\Theta) := \Theta^N - 1 \in \Z[\Theta]$ vanishes at $\theta = \zeta_N$, has degree $N \le g$, and has $\ell^1$-norm $2 \le 2^N \le 2^g$, so $H_0$ is $g$-bounded. By Lemma~\ref{lem:brody} (since $\gon_{\C}(X_{H,L_N}) > 2D$), $\Sym^D(X_{H,L_N})(\C) \subset \PP^M(\C)$ admits no non-constant holomorphic map from~$\C$; hence any holomorphic $f : \C \to \C^{M+1}$ landing in $Z_{\sigma(\theta)}(E)$ maps to a single point in $\PP^M(\C)$, i.e., $f(z)_i f(w)_j = f(z)_j f(w)_i$ for all $z,w,i,j$. Thus $Z_{\sigma(\theta)}(E)$ satisfies the Brody hyperbolicity condition of Prior Theorem~B.

\emph{4. Height extraction.} Let $x \in X_{H,L_N}(\Qbar)$ be any non-cuspidal point satisfying $[L_N(x):L_N] \le D$ (in particular, if $K$ is any number field of degree $[K:\Q] \le D$ and $x \in X_H(K)$ is non-cuspidal, then $K_H \subseteq K$ gives $[L_N(x):L_N] \le [L_N K : L_N] \le [K:K_H] \le D$). Representing $\iota_{n,D}(\mathcal{D}(x)) \in \PP^M(L_N)$ by $y \in Z_\theta(E)$ and applying Prior Theorem~B over $F = L_N$ together with Lemma~\ref{lem:chow}(2) and $|\Delta_{L_N}| \le N^{\varphi(N)}$ gives
\[
\habs(j(x)) \le H_{\mathrm{mod}}(N,H,D) := \ack\bigl(21,\, g(N,H,D) + \varphi(N) + 6\bigr)\cdot\bigl(1 + \varphi(N)\log N\bigr) + \frac{1}{2}\log(D+1),
\]
which is explicitly computable solely from $(N,H,D)$ and independent of~$K$ and~$\Delta_K$. (Taking the maximum over the finitely many $\Gal(L_N/\Q)$-conjugate components of $X_H \times_{\Q} L_N$ yields a bound independent of component choice.)
\end{proof}
\section{Effective Uniform Adelic Open Image and Mazur's Program B}\label{sec:adelic}

\subsection{Statement of Theorem~1}\label{subsec:thm1-stmt}

For an elliptic curve $E/F$, write $S_E(F) := \rho_E(G_F) \cap \SL_2(\Zhat)$, and for every prime~$\ell$ and integer $m \ge 1$ define
\[
\Gamma_{\mathrm{GL}}(\ell^m) := \ker\bigl(\GL_2(\Z_\ell) \to \GL_2(\Z/\ell^m\Z)\bigr) = I + \ell^m M_2(\Z_\ell), \qquad
\Gamma_{\mathrm{SL}}(\ell^m) := \Gamma_{\mathrm{GL}}(\ell^m) \cap \SL_2(\Z_\ell).
\]
For any positive integer~$M$, write $\pi_M : \GL_2(\Zhat) \to \GL_2(\Z/M\Z)$ for reduction modulo~$M$. Define the quartic prime threshold
\[
P_0(d) := \begin{cases}
2^{2^{161}} & \text{if } d = 1, \\
2^{2^{2^{20}}} d^4 & \text{if } d \ge 2.
\end{cases}
\]

\begin{thmone}[Effective Uniform Adelic Open Image and Effective Uniform Mazur's Program~B]\label{thm:1}
There exist explicitly computable functions $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d) = d\,B_{\mathrm{SL}}(d)$, $k_{\mathrm{eff}}(\ell,d)$, $k^*_{\mathrm{eff}}(\ell,d)$, $M_{\mathrm{SL}}(d)$, and $H_{\mathrm{eff}}^*(d)$ of $d \in \Z_{\ge 1}$ \textup{(}and primes $\ell \le P_0(d)$\textup{)}, completely independent of $F$, $\Delta_F$, and~$E$, such that for every number field~$F$ with $[F:\Q] \le d$ and every non-CM elliptic curve $E/F$:
\begin{enumerate}
\item \textup{(Effective Uniform Adelic Index Bound.)}
\[
[\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d), \qquad [\GL_2(\Zhat) : \rho_E(G_F)] \le B_{\mathrm{eff}}(d) = d\,B_{\mathrm{SL}}(d).
\]
\item \textup{(Exact High-Prime Splitting and Geometric $\SL_2$-Level.)} The geometric adelic image $S_E(F)$ decomposes as the exact direct product
\[
S_E(F) = S_{\le P_0(d)} \times \prod_{p > P_0(d)} \SL_2(\Z_p),
\]
where $S_{\le P_0(d)} \le \prod_{\ell \le P_0(d)} \SL_2(\Z_\ell)$ satisfies
\begin{align*}
\prod_{\ell \le P_0(d)} \Gamma_{\mathrm{SL}}\!\bigl(\ell^{2 k^*_{\mathrm{eff}}(\ell,d)}\bigr) &\subseteq S_{\le P_0(d)}.
\end{align*}
In particular, with the computable geometric level
\[
M_{\mathrm{SL}}(d) := \prod_{\ell \le P_0(d)} \ell^{2 k^*_{\mathrm{eff}}(\ell,d)},
\]
we have $\ker\bigl(\pi_{M_{\mathrm{SL}}(d)}|_{\SL_2(\Zhat)}\bigr) \subseteq S_E(F)$, and at every prime $\ell \le P_0(d)$ the full $\ell$-adic image satisfies
\[
\Gamma_{\mathrm{GL}}\!\bigl(\ell^{k_{\mathrm{eff}}(\ell,d)}\bigr) = I + \ell^{k_{\mathrm{eff}}(\ell,d)} M_2(\Z_\ell) \subseteq \rho_{E,\ell^\infty}(G_F).
\]
\item \textup{(Effective Uniform Mazur's Program~B: Low-Gonality / Sporadic Dichotomy.)} For each $d \ge 1$, there exist two explicitly computable finite sets:
\begin{itemize}
\item $\mathcal{H}_{\mathrm{gen}}(d)$, consisting of all subgroups $\widetilde{G}_0 \le \GL_2(\Z/M_{\mathrm{SL}}(d)\Z)$ containing $-I$ whose modular curve $X_{\widetilde{G}_0,L_{M_{\mathrm{SL}}(d)}}$ satisfies $\gon_{\C}(X_{\widetilde{G}_0,L_{M_{\mathrm{SL}}(d)}}) \le 2d$; and
\item $\mathcal{J}_{\mathrm{exc}}(d) \subset \Qbar$, a finite set of non-CM algebraic numbers of degree $\le d$ and absolute logarithmic Weil height $\habs(j) \le H_{\mathrm{eff}}^*(d)$,
\end{itemize}
such that for every non-CM elliptic curve $E/F$ with $[F:\Q] \le d$, setting $\widetilde{G}_0 := \langle -I,\,\rho_{E,M_{\mathrm{SL}}(d)}(G_F)\rangle \le \GL_2(\Z/M_{\mathrm{SL}}(d)\Z)$, either $\widetilde{G}_0 \in \mathcal{H}_{\mathrm{gen}}(d)$ or $j(E) \in \mathcal{J}_{\mathrm{exc}}(d)$.
\end{enumerate}
\end{thmone}

\subsection{Pro-\texorpdfstring{$\ell$}{l} tower descent and Frattini level control}\label{subsec:frattini}

For each prime~$\ell$, set
\[
n_0(\ell) := \begin{cases} 1 & \text{if } \ell \ge 3, \\ 2 & \text{if } \ell = 2, \end{cases} \qquad
J_\ell := |\GL_2(\Z/\ell^{n_0(\ell)}\Z)| = \ell^{4n_0(\ell)-3}(\ell-1)^2(\ell+1)
\]
(so $J_2 = 96$ and $J_\ell = \ell(\ell-1)^2(\ell+1)$ for $\ell \ge 3$). Put $P'_{\ell,k} := \Gamma_{\mathrm{GL}}(\ell^{n_0(\ell)+k})$ for $k \ge 0$, and abbreviate $P'_\ell := P'_{\ell,0}$.

\begin{lemma}[Uniform Pro-$\ell$ Frattini Series and Subnormal Level Bound]\label{lem:frattini}
Let $\ell$ be any prime.
\begin{enumerate}
\item For every $k \ge 0$, $P'_{\ell,k}$ is a pro-$\ell$ group whose topological Frattini subgroup $\Phi(P'_{\ell,k}) := \overline{[P'_{\ell,k},P'_{\ell,k}]\cdot (P'_{\ell,k})^\ell}$ equals $P'_{\ell,k+1}$.
\item For every integer $k \ge 0$, if $H \le P'_{\ell,k}$ is any open subgroup of index $[P'_{\ell,k} : H] = \ell^t$, then $P'_{\ell,k+t} \le H$. Moreover, for every integer $0 \le r \le t$, there exists an open subgroup $V \le P'_{\ell,k}$ such that $P'_{\ell,k+r} = \Gamma_{\mathrm{GL}}(\ell^{n_0(\ell)+k+r}) \le V$, $H \le V$, and $[P'_{\ell,k} : V] = \ell^r$.
\item For every integer $k \ge n_0(\ell)$, $\Gamma_{\mathrm{SL}}(\ell^{2k}) \subseteq \overline{[\Gamma_{\mathrm{GL}}(\ell^k),\Gamma_{\mathrm{GL}}(\ell^k)]}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $I + \ell^{n_0(\ell)+k}A \mapsto A \bmod \ell$ gives $P'_{\ell,k}/P'_{\ell,k+1} \cong (M_2(\F_\ell),+) \cong (\Z/\ell\Z)^4$, so $P'_{\ell,k}$ is pro-$\ell$ and $\Phi(P'_{\ell,k}) \subseteq P'_{\ell,k+1}$. Conversely, for $g = I + \ell^{n_0(\ell)+k}A \in P'_{\ell,k}$, binomial expansion gives
\[
g^\ell = I + \ell^{n_0(\ell)+k+1}A + \sum_{j=2}^\ell \binom{\ell}{j} \ell^{j(n_0(\ell)+k)} A^j.
\]
For $\ell \ge 3$ ($n_0 = 1$) and $2 \le j \le \ell - 1$, $v_\ell(\binom{\ell}{j}) + j(1+k) \ge 1 + 2(1+k) \ge k + 3 = n_0(\ell) + k + 2$, and for $j = \ell$, $\ell(1+k) \ge 3+3k \ge k+3$; for $\ell = 2$ ($n_0 = 2$), $j = 2$ gives $2(2+k) \ge k+4 = n_0(2)+k+2$. Thus $g^\ell \equiv I + \ell^{n_0(\ell)+k+1}A \pmod{\ell^{n_0(\ell)+k+2}}$. Given any $h = h_0 \in P'_{\ell,k+1}$, inductively writing $h_j = I + \ell^{n_0(\ell)+k+1+j}A_j$, $x_j := I + \ell^{n_0(\ell)+k+j}A_j \in P'_{\ell,k}$, and $h_{j+1} := (x_j^\ell)^{-1} h_j \in P'_{\ell,k+2+j}$ expresses $h = \lim_{N\to\infty} x_0^\ell \cdots x_{N-1}^\ell \in \Phi(P'_{\ell,k})$, proving $\Phi(P'_{\ell,k}) = P'_{\ell,k+1}$.

(2) Passing to the finite $\ell$-group $P'_{\ell,k}/\Core_{P'_{\ell,k}}(H)$, subnormality yields a chain $P'_{\ell,k} = V_0 \triangleright V_1 \triangleright \dots \triangleright V_t = H$ with $[V_{i-1}:V_i] = \ell$. By induction on~$i$, $P'_{\ell,k+i-1} \le V_{i-1}$ implies $V_i \ge \Phi(V_{i-1}) \ge \Phi(P'_{\ell,k+i-1}) = P'_{\ell,k+i}$ by~(1). Taking $i = t$ and $V = V_r$ proves~(2).

(3) Set $C := \overline{[\Gamma_{\mathrm{GL}}(\ell^k),\Gamma_{\mathrm{GL}}(\ell^k)]} \le \Gamma_{\mathrm{SL}}(\ell^{2k})$. For $A,B \in M_2(\Z_\ell)$ and $j \ge 0$, $[I+\ell^{k+j}A, I+\ell^k B] \equiv I + \ell^{2k+j}(AB-BA) \pmod{\ell^{3k+j}}$ (every term of degree $\ge 3$ has valuation $\ge 3k+j \ge 2k+j+1$). The commutators $[E_{12},E_{21}] = E_{11}-E_{22}$, $[E_{11},E_{12}] = E_{12}$, and $[E_{22},E_{21}] = E_{21}$ form a $\Z_\ell$-basis of $\mathfrak{sl}_2(\Z_\ell)$. Given $h = h_0 \in \Gamma_{\mathrm{SL}}(\ell^{2k})$, inductively write $h_j = I + \ell^{2k+j}Y_j$ ($\tr(Y_j) \equiv 0 \pmod{\ell}$ from $\det(h_j) = 1$), choose $X_j = a_j[E_{12},E_{21}] + b_j[E_{11},E_{12}] + c_j[E_{22},E_{21}] \equiv Y_j \pmod{\ell}$, and set
\[
u_j := [I+\ell^{k+j}a_j E_{12}, I+\ell^k E_{21}] \cdot [I+\ell^{k+j}b_j E_{11}, I+\ell^k E_{12}] \cdot [I+\ell^{k+j}c_j E_{22}, I+\ell^k E_{21}] \in [\Gamma_{\mathrm{GL}}(\ell^k),\Gamma_{\mathrm{GL}}(\ell^k)].
\]
Then $u_j \equiv h_j \pmod{\ell^{2k+j+1}}$, so $h_{j+1} := u_j^{-1}h_j \in \Gamma_{\mathrm{SL}}(\ell^{2k+j+1})$ and $h = \lim_{N\to\infty} u_0 \cdots u_{N-1} \in C$.
\end{proof}

\subsection{Modular tower descent and the Abramovich--Kim--Sarnak gonality barrier}\label{subsec:tower}

For each prime~$\ell$ and integer $d \ge 1$, define
\[
D_\ell(d) := J_\ell\,d, \qquad
r(\ell,d) := \left\lfloor \log_\ell\!\left(\frac{131072}{325}\,J_\ell\,d^2\right)\right\rfloor + 1, \qquad
m(\ell,d) := n_0(\ell) + r(\ell,d).
\]
Note that $r(\ell,d) \ge 1$, $\ell^{m(\ell,d)} \ge 8 \ge 3$, and $\ell^{r(\ell,d)} > \frac{131072}{325} J_\ell d^2 = \frac{131072}{325}\frac{D_\ell(d)^2}{J_\ell}$.

\begin{lemma}[Modular Tower Descent and Gonality Barrier]\label{lem:tower}
Let $F$ be a number field with $[F:\Q] \le d$, let $E/F$ be a non-CM elliptic curve, and let $\ell$ be any prime. Set $K := F(E[\ell^{n_0(\ell)}])$ and $H_K := \rho_{E,\ell^\infty}(G_K) = \rho_{E,\ell^\infty}(G_F) \cap P'_\ell$. Suppose $[P'_\ell : H_K] \ge \ell^{r(\ell,d)}$. Then:
\begin{enumerate}
\item $[K:\Q] \le D_\ell(d)$, and there exists an open subgroup $V \le P'_\ell$ with $[P'_\ell : V] = \ell^{r(\ell,d)}$, $H_K \le V$, and $\Gamma_{\mathrm{GL}}(\ell^{m(\ell,d)}) \le V$.
\item Setting $\widetilde{V} := \langle -I,V\rangle \le \GL_2(\Z_\ell)$ and $\widetilde{V}_m := \widetilde{V} \bmod \ell^{m(\ell,d)} \le \GL_2(\Z/\ell^{m(\ell,d)}\Z)$, we have $[\widetilde{V}:V] = 2$, $[\Z_\ell^\times : \det(\widetilde{V})] \le D_\ell(d)$, $K_{\widetilde{V}_m} := L_{\ell^{m(\ell,d)}}^{\det(\widetilde{V}_m)} \subseteq K$, and $E/K$ defines a non-cuspidal $K$-rational point $x \in X_{\widetilde{V}_m}(K)$ with $j(x) = j(E)$.
\item The geometrically integral curve $X_{\widetilde{V}_m,L'}$ over $L' := \Q(\zeta_{\ell^{m(\ell,d)}})$ satisfies
\[
\gon_{\C}\!\bigl(X_{\widetilde{V}_m,L'}\bigr) > 2D_\ell(d).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $\Gal(K/F) \cong \rho_{E,\ell^{n_0(\ell)}}(G_F) \le \GL_2(\Z/\ell^{n_0(\ell)}\Z)$, $[K:\Q] \le J_\ell d = D_\ell(d)$, and Lemma~\ref{lem:frattini}(2) yields $V \le P'_\ell$ with $[P'_\ell : V] = \ell^{r(\ell,d)}$, $H_K \le V$, and $\Gamma_{\mathrm{GL}}(\ell^{m(\ell,d)}) \le V$.

(2) Since $-1 \not\equiv 1 \pmod{\ell^{n_0(\ell)}}$, we have $-I \notin P'_\ell$, so $[\widetilde{V}:V] = 2$. Since $H_K \le V \le \widetilde{V}$, $\det(\widetilde{V}) \supseteq \det(H_K) = \chi_{\mathrm{cyc},\ell}(G_K)$, whence
\[
[\Z_\ell^\times : \det(\widetilde{V})] \le [\Z_\ell^\times : \chi_{\mathrm{cyc},\ell}(G_K)] = [K \cap \Q(\mu_{\ell^\infty}) : \Q] \le [K:\Q] \le D_\ell(d),
\]
and $K_{\widetilde{V}_m} = L_{\ell^{m(\ell,d)}}^{\det(\widetilde{V}_m)} \subseteq K$. Because $E$ is non-CM, $j(E) \notin \{0,1728\}$ and $\Aut_{\overline{K}}(E) = \{\pm 1\} \le \widetilde{V}$; thus the $G_K$-invariant $\widetilde{V}_m$-level structure on $E[\ell^{m(\ell,d)}]$ defines a non-cuspidal point $x \in X_{\widetilde{V}_m}(K)$ with $j(x) = j(E)$~\cite[IV.3]{DR73}, \cite[Chapter~6]{Shi71}, \cite[\S2]{Zyw22}.

(3) Set $\Gamma_{\widetilde{V}} := (\pi_{\ell^{m(\ell,d)}}|_{\SL_2(\Z)})^{-1}(\widetilde{V}_m \cap \SL_2(\Z/\ell^{m(\ell,d)}\Z)) \le \SL_2(\Z)$. By strong approximation for $\SL_2$ and $-I \in \Gamma_{\widetilde{V}}$, the projective modular index is
\[
\mu(\widetilde{V}_m) = [\PSL_2(\Z) : \overline{\Gamma}_{\widetilde{V}}] = [\SL_2(\Z_\ell) : \widetilde{V} \cap \SL_2(\Z_\ell)] = \frac{[\GL_2(\Z_\ell) : \widetilde{V}]}{[\Z_\ell^\times : \det(\widetilde{V})]} \ge \frac{J_\ell \ell^{r(\ell,d)}}{2D_\ell(d)}.
\]
By Li--Yau~\cite[Theorem~1]{LY82}, Abramovich~\cite[Theorem~0.1]{Abr96}, and Kim--Sarnak~\cite[Appendix~2, Proposition~2]{KS03} ($\lambda_1 \ge \frac{1}{4} - (\frac{7}{64})^2 = \frac{975}{4096}$),
\[
\gon_{\C}\!\bigl(X_{\widetilde{V}_m,L'}\bigr) \ge \frac{\lambda_1}{24}\,\mu(\widetilde{V}_m) \ge \frac{975}{4096\cdot 24}\cdot\frac{J_\ell \ell^{r(\ell,d)}}{2D_\ell(d)} = \frac{325}{65536}\cdot\frac{J_\ell \ell^{r(\ell,d)}}{D_\ell(d)} > 2D_\ell(d). \qedhere
\]
\end{proof}

\subsection{Normalization-safe Faltings height comparison and effective \texorpdfstring{$\ell$}{l}-adic levels}\label{subsec:small-prime}

To feed Theorem~0's $j$-invariant height bound into Lombardo's explicit adelic bound~\cite{Lom15}, we first record a self-contained comparison between $\habs(j(E))$ and the stable Faltings height in both standard normalizations.

\begin{lemma}[Self-Contained Upper Bound for Stable Faltings Height]\label{lem:faltings-j}
For every elliptic curve $E$ over a number field~$F$, its stable Faltings height satisfies $\hFalt^{\mathrm{st}}(E) \le \frac{1}{12}\habs(j(E))$ in Faltings's normalization, and
\[
\hDel^{\mathrm{st}}(E) \le \frac{1}{12}\habs(j(E)) + 1
\]
in Deligne's / Gaudron--R\'emond's normalization \textup{(}used in Lombardo~\cite[Theorem~1.1]{Lom15}\textup{)}, independently of base change, $\Delta_F$, and quadratic twists.
\end{lemma}

\begin{proof}
Pass to a finite extension $L/F$ over which $E_L$ is everywhere semistable. By~\cite[Propositions~1.1 and~2.1]{Sil86}, Faltings's stable height (metric $\|\omega\|_{\mathrm{Falt},\sigma}^2 = \frac{i}{2}\int_{E_\sigma(\C)} \omega\wedge\bar{\omega}$) satisfies
\[
\hFalt^{\mathrm{st}}(E) = \frac{1}{12[L:\Q]}\left(\sum_{\mathfrak{p}} v_{\mathfrak{p}}(\Delta_{\min,\mathfrak{p}})\log N\mathfrak{p} - \sum_{\sigma : L\hookrightarrow\C} \log\!\Bigl((2\pi)^{12}|\Delta(\tau_\sigma)|(\operatorname{Im}\tau_\sigma)^6\Bigr)\right),
\]
where $\tau_\sigma \in \mathcal{F} = \{\tau \in \HH : |\operatorname{Re}\tau|\le\frac{1}{2},\, |\tau|\ge 1\}$ has $j(\tau_\sigma) = \sigma(j(E))$ and $\Delta(\tau) = q\prod_{n=1}^\infty (1-q^n)^{24}$ ($q = e^{2\pi i\tau}$). At every finite place $\mathfrak{p}$ of~$L$, semistability gives $v_{\mathfrak{p}}(\Delta_{\min,\mathfrak{p}}) = \max(0,-v_{\mathfrak{p}}(j(E)))$. At each archimedean place~$\sigma$, $\tau = \tau_\sigma \in \mathcal{F}$ has $\operatorname{Im}\tau \ge \frac{\sqrt{3}}{2}$ and $|q| \le e^{-\pi\sqrt{3}} < \frac{1}{230}$, so
\[
-\log|\Delta(\tau)| \le \log(|q|^{-1}) + 24\sum_{n=1}^\infty \frac{|q|^n}{1-|q|^n} < \log(|q|^{-1}) + 0.11, \quad
-\frac{1}{2}\log(\operatorname{Im}\tau) \le \frac{1}{4}\log\frac{4}{3} < 0.08,
\]
and $-\log(2\pi) < -1.837$.
\begin{itemize}
\item If $\operatorname{Im}\tau \le 2$, then $\frac{1}{12}\log(|q|^{-1}) = \frac{\pi}{6}\operatorname{Im}\tau \le \frac{\pi}{3} < 1.048$, so $-\frac{1}{12}\log((2\pi)^{12}|\Delta(\tau)|(\operatorname{Im}\tau)^6) < -1.837 + 1.048 + \frac{0.11}{12} + 0.08 < -0.69 < 0 \le \frac{1}{12}\log\max(1,|j(\tau)|)$.
\item If $\operatorname{Im}\tau > 2$, then $|q| < e^{-4\pi} < 3.5\times 10^{-6}$, so $240\sum_{n=1}^\infty \sigma_3(n)|q|^n \le 240\sum_{n=1}^\infty n^4(3.5\times 10^{-6})^n < 10^{-3}$, giving $|E_4(\tau)|^3 > 0.99$ and $|\Delta(\tau)| < 1.01|q|$, hence $|q|^{-1} < 2|j(\tau)|$. Therefore $-\frac{1}{12}\log((2\pi)^{12}|\Delta(\tau)|(\operatorname{Im}\tau)^6) < -1.837 + \frac{1}{12}\log(2|j(\tau)|) + \frac{0.11}{12} - \frac{1}{2}\log 2 < \frac{1}{12}\log\max(1,|j(\tau)|)$.
\end{itemize}
Summing over all places of~$L$ gives $\hFalt^{\mathrm{st}}(E) \le \frac{1}{12}\habs(j(E))$. Switching to Deligne's / Gaudron--R\'emond's normalization adds at most $\frac{1}{2}\log(2\pi) < 0.92 < 1$, yielding $\hDel^{\mathrm{st}}(E) \le \frac{1}{12}\habs(j(E)) + 1$.
\end{proof}

Combining Lemmas~\ref{lem:frattini}, \ref{lem:tower}, and~\ref{lem:faltings-j} with Theorem~0 and Lombardo~\cite{Lom15} now resolves the small-prime level gap left open in~\cite[Remark~5.2]{Tur26}.

\begin{proposition}[Effective Uniform $\ell$-Adic Index and Congruence Level Bound for Small Primes]\label{prop:small-prime}
For every $d \ge 1$ and every prime $\ell \le P_0(d)$, let $\mathcal{V}(\ell,d)$ be the finite, explicitly enumerable set of all open subgroups $V \le P'_\ell$ satisfying $[P'_\ell : V] = \ell^{r(\ell,d)}$ and $[\Z_\ell^\times : \det(\langle -I,V\rangle)] \le D_\ell(d)$ \textup{(}every such~$V$ contains $\Gamma_{\mathrm{GL}}(\ell^{m(\ell,d)})$ by Lemma~\ref{lem:frattini}(2) and has $\gon_{\C}(X_{\widetilde{V}_m,L'}) > 2D_\ell(d)$ by the calculation in Lemma~\ref{lem:tower}(3)\textup{)}. Define the explicitly computable quantities
\[
H_{\mathrm{eff}}(\ell,d) := \max_{V \in \mathcal{V}(\ell,d)} H_{\mathrm{mod}}\!\bigl(\ell^{m(\ell,d)},\, \langle -I,V\rangle \bmod \ell^{m(\ell,d)},\, D_\ell(d)\bigr)
\]
\textup{(}with $\max\emptyset = 0$\textup{)}, and
\[
I_{\mathrm{Lomb}}(\ell,d) := \gamma_1 \cdot d^{\gamma_2} \cdot \max\!\left\{1,\, \tfrac{1}{12}H_{\mathrm{eff}}(\ell,d) + 1,\, \log d\right\}^{2\gamma_2},
\]
where $\gamma_1 := \exp(10^{21483})$ and $\gamma_2 := 2.4\times 10^{10}$ are the explicit absolute constants of Lombardo~\cite[Theorem~1.1]{Lom15} \textup{(}note that the remark following~\cite[Theorem~1.1]{Lom15} records sharpened constants $\gamma_3 = \exp(1.9\times 10^{10})$, $\gamma_4 = 12395$ using~\cite{GR14a,GR14b}\textup{)}. Let $\widetilde{I}_{\mathrm{Lomb}}(\ell,d) \in \Z_{\ge 1}$ be an explicit computable integer upper bound for $I_{\mathrm{Lomb}}(\ell,d)$ obtained from a certified rational approximation of $I_{\mathrm{Lomb}}(\ell,d)$ to error $< 1$ plus~$1$ \textup{(}avoiding exact integer-boundary comparisons\textup{)}, and put
\[
I_{\mathrm{eff}}(\ell,d) := \max\!\bigl(J_\ell \ell^{r(\ell,d)},\, \widetilde{I}_{\mathrm{Lomb}}(\ell,d)\bigr), \qquad
s(\ell,d) := \bigl\lfloor \log_\ell I_{\mathrm{eff}}(\ell,d)\bigr\rfloor, \qquad
k_{\mathrm{eff}}(\ell,d) := n_0(\ell) + s(\ell,d).
\]
Then for every number field~$F$ with $[F:\Q] \le d$ and every non-CM elliptic curve $E/F$:
\[
[\GL_2(\Z_\ell) : \rho_{E,\ell^\infty}(G_F)] \le I_{\mathrm{eff}}(\ell,d) \qquad\text{and}\qquad
\Gamma_{\mathrm{GL}}\!\bigl(\ell^{k_{\mathrm{eff}}(\ell,d)}\bigr) \subseteq \rho_{E,\ell^\infty}(G_F).
\]
\end{proposition}

\begin{proof}
Note first that $\mathcal{V}(\ell,d)$ is finite and explicitly computable (identifying~$V$ with a subgroup of $P'_\ell/\allowbreak\Gamma_{\mathrm{GL}}(\ell^{m(\ell,d)})$ in $\GL_2(\Z/\ell^{m(\ell,d)}\Z)$), and for every $V \in \mathcal{V}(\ell,d)$ the filter $[\Z_\ell^\times : \det(\langle -I,V\rangle)] \le D_\ell(d)$ guarantees $\mu(\widetilde{V}_m) \ge \frac{J_\ell \ell^{r(\ell,d)}}{2D_\ell(d)} > \frac{65536}{325}D_\ell(d)$, hence $\gon_{\C}(X_{\widetilde{V}_m,L'}) > 2D_\ell(d)$, so Theorem~0 applies to every term in the maximum. (Without the determinant filter, purely determinant-restricted subgroups such as $\ker(\det : P'_3 \to \allowbreak (1+3\Z_3)/(1+3^{1+r}\Z_3))$ would have $\mu = 12$ and genus~$0$, outside Theorem~0's domain.)

Fix~$F$ with $[F:\Q] \le d$, non-CM $E/F$, and $\ell \le P_0(d)$. Put $K := F(E[\ell^{n_0(\ell)}])$ and $H_K := \rho_{E,\ell^\infty}(G_K) = \rho_{E,\ell^\infty}(G_F) \cap P'_\ell$.
\begin{itemize}
\item \emph{Case 1 ($[P'_\ell : H_K] < \ell^{r(\ell,d)}$).} Then $[\GL_2(\Z_\ell) : \rho_{E,\ell^\infty}(G_F)] \le [\GL_2(\Z_\ell) : H_K] = J_\ell[P'_\ell : H_K] < J_\ell \ell^{r(\ell,d)} \le I_{\mathrm{eff}}(\ell,d)$.
\item \emph{Case 2 ($[P'_\ell : H_K] \ge \ell^{r(\ell,d)}$).} By Lemma~\ref{lem:tower}, $[K:\Q] \le D_\ell(d)$ and there exists $V \in \mathcal{V}(\ell,d)$ such that $E/K$ defines a non-cuspidal point $x \in X_{\widetilde{V}_m}(K)$ with $j(x) = j(E)$. Theorem~0 yields $\habs(j(E)) = \habs(j(x)) \le H_{\mathrm{eff}}(\ell,d)$, and Lemma~\ref{lem:faltings-j} gives $\hDel^{\mathrm{st}}(E) \le \frac{1}{12}H_{\mathrm{eff}}(\ell,d) + 1$. Applying Lombardo~\cite[Theorem~1.1]{Lom15} to $E/F$ gives
\begin{multline*}
[\GL_2(\Z_\ell) : \rho_{E,\ell^\infty}(G_F)] \le [\GL_2(\Zhat) : \rho_E(G_F)] \\
< \gamma_1 [F:\Q]^{\gamma_2}\max\{1,\hDel^{\mathrm{st}}(E),\log[F:\Q]\}^{2\gamma_2} \le I_{\mathrm{Lomb}}(\ell,d) \le I_{\mathrm{eff}}(\ell,d).
\end{multline*}
\end{itemize}
In both cases $[\GL_2(\Z_\ell) : \rho_{E,\ell^\infty}(G_F)] \le I_{\mathrm{eff}}(\ell,d)$, so $[P'_\ell : H_K] = [\rho_{E,\ell^\infty}(G_F) P'_\ell : \rho_{E,\ell^\infty}(G_F)] \le I_{\mathrm{eff}}(\ell,d)$. Writing $[P'_\ell : H_K] = \ell^t$ forces $t \le s(\ell,d)$, and Lemma~\ref{lem:frattini}(2) yields $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) = P'_{\ell,s(\ell,d)} \le P'_{\ell,t} \le H_K \le \rho_{E,\ell^\infty}(G_F)$.
\end{proof}

\subsection{High-prime Serre--Goursat decoupling and cross-prime splitting}\label{subsec:decoupling}

We next decouple primes above $P_0(d)$ from the small-prime product via Serre's lemma and Goursat's lemma, and assemble the global $\SL_2$-level $M_{\mathrm{SL}}(d)$ and adelic index $B_{\mathrm{eff}}(d)$.

\begin{proposition}[Exact High-Prime Splitting Above $P_0(d)$]\label{prop:high-prime}
For every number field~$F$ with $[F:\Q] \le d$ and every non-CM elliptic curve $E/F$,
\[
S_E(F) = S_{\le P_0(d)} \times \prod_{p > P_0(d)} \SL_2(\Z_p),
\]
where $S_{\le P_0(d)}$ is the projection of $S_E(F)$ to $\prod_{\ell \le P_0(d)} \SL_2(\Z_\ell)$.
\end{proposition}

\begin{proof}
Write $G := \rho_E(G_F)$ and $S := S_E(F) = G \cap \SL_2(\Zhat)$. For every prime $p > P_0(d)$, Prior Theorem~A gives $\SL_2(\F_p) \subseteq \rho_{E,p}(G_F) = \pi_p(G) \bmod p$. Since $p > P_0(d) \ge 5$, $\SL_2(\F_p)$ is perfect, so the closed derived subgroup $\overline{[\pi_p(G),\pi_p(G)]} \subseteq \pi_p(S) \subseteq \SL_2(\Z_p)$ surjects onto $\SL_2(\F_p)$. Applying Serre's lemma~\cite[IV-23, Lemma~3]{Ser68} directly to $\overline{[\pi_p(G),\pi_p(G)]} \le \SL_2(\Z_p)$ yields $\overline{[\pi_p(G),\pi_p(G)]} = \SL_2(\Z_p)$, hence $\pi_p(S) = \SL_2(\Z_p)$.

Set $S_{>} := \prod_{p > P_0(d)} \SL_2(\Z_p)$. For any finite list of primes $P_0(d) < p_1 < \dots < p_t$, we prove $\pi_{\{p_1,\dots,p_t\}}(S) = \prod_{i=1}^t \SL_2(\Z_{p_i})$ by induction on~$t$: if $t \ge 2$ and the projection to $A \times B$ ($A = \prod_{i=1}^{t-1}\SL_2(\Z_{p_i})$, $B = \SL_2(\Z_{p_t})$) were proper, Goursat's lemma would yield a common finite simple quotient $\bar{Q}$ of~$A$ and~$B$. Since $p_t \ge 5$, the group $B = \SL_2(\Z_{p_t})$ is topologically perfect (ruling out abelian quotients) and $\Gamma_{\mathrm{SL}}(p_t)$ is pro-$p_t$ (hence pro-solvable), so the unique finite simple quotient of~$B$ is $\PSL_2(\F_{p_t})$ and $p_t \mid |\bar{Q}|$. Yet every finite quotient of~$A$ has order dividing $\prod_{i=1}^{t-1} p_i^{3a_i-2}(p_i-1)(p_i+1)$, whose prime divisors are all $< p_t$ (since $p_i + 1$ is even while $p_t$ is odd and $p_i < p_t$), a contradiction. By compactness, $\pi_{>}(S) = S_{>}$.

Finally, view $S \le S_{\le P_0(d)} \times S_{>}$, surjecting onto both factors. If~$S$ were proper, Goursat's lemma would give a common finite simple quotient $\bar{Q}$ of $S_{\le P_0(d)}$ and $S_{>}$. Because every factor $\SL_2(\Z_p)$ ($p > P_0(d) \ge 5$) is topologically perfect, $\bar{Q}$ is non-abelian and factors through a single factor $\SL_2(\Z_p)$, forcing $\bar{Q} \cong \PSL_2(\F_p)$ and $p \mid |\bar{Q}|$. On the other hand, $|\bar{Q}|$ divides $\prod_{\ell \le P_0(d)} \ell^{3a_\ell-2}(\ell-1)(\ell+1)$. Because $P_0(d)$ is even (both $2^{2^{161}}$ and $2^{2^{2^{20}}} d^4$ are even), every prime $\ell \le P_0(d)$ satisfies $\ell + 1 \le P_0(d) < p$, contradicting $p \mid |\bar{Q}|$. Hence $S = S_{\le P_0(d)} \times S_{>}$.
\end{proof}

To decouple the remaining finite set of small primes $\ell \le P_0(d)$ inside their pro-$\ell$ congruence subgroups, we use the following elementary Sylow splitting fact.

\begin{lemma}[Pro-Nilpotent Sylow Splitting]\label{lem:sylow}
Let $\ell_1,\dots,\ell_t$ be pairwise distinct primes, let $W_i$ be a pro-$\ell_i$ group \textup{(}$1 \le i \le t$\textup{)}, and let $W \le \prod_{i=1}^t W_i$ be a closed subgroup projecting surjectively onto each~$W_i$. Then $W = \prod_{i=1}^t W_i$.
\end{lemma}

\begin{proof}
For any open normal subgroup $N = \prod_{i=1}^t N_i \trianglelefteq \prod_{i=1}^t W_i$, the image $\bar{W} \le \prod_{i=1}^t (W_i/N_i)$ surjects onto each finite $\ell_i$-group $W_i/N_i$. Because the orders $|W_i/N_i|$ are pairwise coprime, $\prod_{i=1}^t |W_i/N_i|$ divides $|\bar{W}|$, so $\bar{W} = \prod_{i=1}^t (W_i/N_i)$. Passing to the inverse limit gives $W = \prod_{i=1}^t W_i$.
\end{proof}

\begin{proposition}[Cross-Prime Decoupling Below $P_0(d)$ and Explicit Constants $M_{\mathrm{SL}}(d)$, $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d)$]\label{prop:cross-prime}
For every $d \ge 1$, define the explicitly computable integers
\[
Q_1(d) := \prod_{\ell \le P_0(d)} |\GL_2(\Z/\ell^{k_{\mathrm{eff}}(\ell,d)}\Z)|, \qquad
k^*_{\mathrm{eff}}(\ell,d) := k_{\mathrm{eff}}(\ell,d) + v_\ell(Q_1(d)),
\]
\[
M_{\mathrm{SL}}(d) := \prod_{\ell \le P_0(d)} \ell^{2 k^*_{\mathrm{eff}}(\ell,d)}, \qquad
B_{\mathrm{SL}}(d) := |\SL_2(\Z/M_{\mathrm{SL}}(d)\Z)|, \qquad
B_{\mathrm{eff}}(d) := d\,B_{\mathrm{SL}}(d).
\]
Then for every number field~$F$ with $[F:\Q] \le d$ and every non-CM elliptic curve $E/F$:
\begin{enumerate}
\item $\prod_{\ell \le P_0(d)} \Gamma_{\mathrm{GL}}(\ell^{k^*_{\mathrm{eff}}(\ell,d)}) \subseteq \pi_{\le P_0(d)}(\rho_E(G_F))$.
\item $\prod_{\ell \le P_0(d)} \Gamma_{\mathrm{SL}}(\ell^{2 k^*_{\mathrm{eff}}(\ell,d)}) \subseteq S_{\le P_0(d)}$, hence $\ker(\pi_{M_{\mathrm{SL}}(d)}|_{\SL_2(\Zhat)}) \subseteq S_E(F)$.
\item $[\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d)$ and $[\GL_2(\Zhat) : \rho_E(G_F)] \le B_{\mathrm{eff}}(d)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Put $G_{\le} := \pi_{\le P_0(d)}(\rho_E(G_F))$, $N_{\mathrm{GL}} := \prod_{\ell \le P_0(d)} \Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)})$, and $W := G_{\le} \cap N_{\mathrm{GL}} \trianglelefteq G_{\le}$. Then $[G_{\le}:W] \mid Q_1(d)$. For each $\ell \le P_0(d)$, let $W_\ell := \pi_\ell(W) \le \Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)})$. By Proposition~\ref{prop:small-prime}, $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) \subseteq \pi_\ell(G_{\le})$, so $[\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) : W_\ell]$ divides $[\pi_\ell(G_{\le}) : W_\ell]$, which divides $[G_{\le}:W] \mid Q_1(d)$. Since $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) = P'_{\ell,s(\ell,d)}$ is pro-$\ell$, this index divides $\ell^{v_\ell(Q_1(d))}$, and Lemma~\ref{lem:frattini}(1)--(2) gives $\Gamma_{\mathrm{GL}}(\ell^{k^*_{\mathrm{eff}}(\ell,d)}) \subseteq W_\ell$. Lemma~\ref{lem:sylow} then yields $W = \prod_{\ell \le P_0(d)} W_\ell \supseteq \prod_{\ell \le P_0(d)} \Gamma_{\mathrm{GL}}(\ell^{k^*_{\mathrm{eff}}(\ell,d)})$.

(2) Since $\overline{[\rho_E(G_F),\rho_E(G_F)]} \subseteq S_E(F)$, projecting to $\prod_{\ell \le P_0(d)} \SL_2(\Z_\ell)$ and applying part~(1) together with Lemma~\ref{lem:frattini}(3) yields
\begin{align*}
S_{\le P_0(d)} &\supseteq \overline{[G_{\le},G_{\le}]} \supseteq \prod_{\ell \le P_0(d)} \overline{[\Gamma_{\mathrm{GL}}(\ell^{k^*_{\mathrm{eff}}(\ell,d)}),\Gamma_{\mathrm{GL}}(\ell^{k^*_{\mathrm{eff}}(\ell,d)})]} \\
&\supseteq \prod_{\ell \le P_0(d)} \Gamma_{\mathrm{SL}}(\ell^{2k^*_{\mathrm{eff}}(\ell,d)}).
\end{align*}
Combining with Proposition~\ref{prop:high-prime} yields $\ker(\pi_{M_{\mathrm{SL}}(d)}|_{\SL_2(\Zhat)}) \subseteq S_E(F)$.

(3) Immediately $[\SL_2(\Zhat) : S_E(F)] \le |\SL_2(\Z/M_{\mathrm{SL}}(d)\Z)| = B_{\mathrm{SL}}(d)$, and since $[\Zhat^\times : \det(\rho_E(G_F))] = [F \cap \Q^{\mathrm{ab}} : \Q] \le d$, $[\GL_2(\Zhat) : \rho_E(G_F)] = [\Zhat^\times : \det(\rho_E(G_F))]\cdot [\SL_2(\Zhat) : S_E(F)] \le d\,B_{\mathrm{SL}}(d) = B_{\mathrm{eff}}(d)$.
\end{proof}

\subsection{Proof of Theorem~1(3) and sharpness remarks}\label{subsec:proof-thm1}

\begin{proof}[Proof of Theorem~1]
Parts~(1) and~(2) are Propositions~\ref{prop:small-prime}, \ref{prop:high-prime}, and~\ref{prop:cross-prime}. For part~(3), set $M := M_{\mathrm{SL}}(d) \ge 2^4 \cdot 3^2 = 144 \ge 3$, and let $\mathcal{G}(d)$ be the finite, explicitly enumerable set of all subgroups $\widetilde{G}_0 \le \GL_2(\Z/M\Z)$ containing $-I$. For each $\widetilde{G}_0 \in \mathcal{G}(d)$, Proposition~\ref{prop:quadric} (when $g \ge 2$; for $g \le 1$, $\gon_{\C} \le 2 \le 2d$ automatically) and the terminating Brill--Noether gonality algorithm (Lemma~\ref{lem:gonality}, proved independently in Section~\ref{subsec:thm4A} below) decide whether $\gon_{\C}(X_{\widetilde{G}_0,L_M}) \le 2d$, partitioning $\mathcal{G}(d) = \mathcal{H}_{\mathrm{gen}}(d) \sqcup \mathcal{H}_{\mathrm{high}}(d)$ effectively. Define
\[
H_{\mathrm{eff}}^*(d) := \max_{\widetilde{G}_0 \in \mathcal{H}_{\mathrm{high}}(d)} H_{\mathrm{mod}}(M,\widetilde{G}_0,d)
\]
(with $\max\emptyset = 0$). For any non-CM $E/F$ with $[F:\Q] \le d$, put $\widetilde{G}_0 := \langle -I,\rho_{E,M}(G_F)\rangle \in \mathcal{G}(d)$. Since $\det(\widetilde{G}_0) \supseteq \chi_{\mathrm{cyc},M}(G_F)$, we have $K_{\widetilde{G}_0} \subseteq F$ and $E/F$ defines a non-cuspidal point $x \in X_{\widetilde{G}_0}(F)$ with $j(x) = j(E)$. If $\widetilde{G}_0 \in \mathcal{H}_{\mathrm{high}}(d)$, then $\gon_{\C}(X_{\widetilde{G}_0,L_M}) > 2d$, so Theorem~0 yields $\habs(j(E)) \le H_{\mathrm{eff}}^*(d)$.

Define $\mathcal{J}_{\mathrm{exc}}(d)$ to be the set of all non-CM algebraic numbers $j_0 \in \Qbar$ of degree $[\Q(j_0):\Q] \le d$ and height $\habs(j_0) \le H_{\mathrm{eff}}^*(d)$ for which there exist a number field $F \supseteq \Q(j_0)$ with $[F:\Q] \le d$ and a curve $E/F$ with $j(E) = j_0$ such that $\langle -I,\rho_{E,M}(G_F)\rangle \in \mathcal{H}_{\mathrm{high}}(d)$. Choosing an explicit computable integer upper bound $\widetilde{H}^*(d) \in \Z_{\ge 1}$ exceeding $H_{\mathrm{eff}}^*(d)$ by at least~$1$ (as in Proposition~\ref{prop:small-prime}), Northcott's theorem yields an explicit finite integer coefficient box $|a_k| \le 2^d \exp(d\widetilde{H}^*(d))$ containing the minimal polynomials of all $j_0$ with $[\Q(j_0):\Q] \le d$ and $\habs(j_0) \le H_{\mathrm{eff}}^*(d)$. Discarding $0,1728$ and all CM $j$-invariants via the explicitly computable finite list of Hilbert class polynomials for $f \le 18d^2$ and $|D_K| \le D_{\mathrm{CM}}(d)$ (Lemma~\ref{lem:cm-disc}, computed e.g.\ from reduced binary quadratic forms) produces a computable finite candidate superset.

For each surviving non-CM candidate $j_0$ with $F_0 := \Q(j_0)$ ($d_0 := [F_0:\Q] \le d$), form the explicit Weierstrass curve $E_{j_0}/F_0$ with $j(E_{j_0}) = j_0$. Since $j_0 \notin \{0,1728\}$, every model over any $F \supseteq F_0$ is a quadratic twist of $E_{j_0}$, leaving $\langle -I,\rho_{E,M}(G_F)\rangle$ invariant. Compute the finite splitting field $K_1 := F_0(E_{j_0}[M])$ from the full two-coordinate $(x,y)$ torsion scheme of $E_{j_0}[M]$ over~$F_0$ (not the $x$-division polynomial alone, since $-I$ acts trivially on $x$-coordinates), fix an explicit $\Z/M\Z$-basis of $E_{j_0}[M]$, and compute the matrix Galois image $G_0 := \rho_{E_{j_0},M}(G_{F_0}) \le \GL_2(\Z/M\Z)$.

Then $j_0$ belongs to $\mathcal{J}_{\mathrm{exc}}(d)$ if and only if $G_0$ contains a subgroup $G_1$ of index $[G_0:G_1] \le \lfloor d/d_0\rfloor$ such that $\langle -I,G_1\rangle$ is conjugate in $\GL_2(\Z/M\Z)$ into some $\widetilde{G}_0 \in \mathcal{H}_{\mathrm{high}}(d)$. Indeed, in the ($\Leftarrow$) direction, taking $F := K_1^{G_1}$ gives $[F:\Q] \le d$ and a finite morphism of complex curves $X_{\langle -I,G_1\rangle,\C} \to X_{\widetilde{G}_0,\C}$ (after the $\Gal(L_M/\Q)$-conjugation induced by the conjugating matrix in $\GL_2(\Z/M\Z)$). By Poonen's gonality monotonicity lemma~\cite[Proposition~A.1]{Poo07}, $\gon_{\C}(X_{\langle -I,G_1\rangle,L_M}) \ge \gon_{\C}(X_{\widetilde{G}_0,L_M}) > 2d$, whence $\langle -I,G_1\rangle \in \mathcal{H}_{\mathrm{high}}(d)$ and Theorem~0 automatically guarantees $\habs(j_0) \le H_{\mathrm{eff}}^*(d)$ even though the candidate search box used the larger integer $\widetilde{H}^*(d)$. This finite group-theoretic check terminates directly over~$F_0$, proving computability of $\mathcal{J}_{\mathrm{exc}}(d)$.
\end{proof}

\begin{remark}[Uniformity of Index and $\SL_2$-Level vs.\ Non-Uniformity of the Full $\GL_2(\Zhat)$-Conductor]\label{rem:conductor}
Both the full adelic index $B_{\mathrm{eff}}(d)$ and the geometric $\SL_2$-level $M_{\mathrm{SL}}(d)$ depend solely on~$d$. By contrast, the full $\GL_2(\Zhat)$-conductor of $\rho_E(G_F)$ necessarily depends on both $\Delta_F$ (via $F = \Q(\sqrt{q})$ for arbitrarily large primes $q \equiv 1 \pmod 4$, where $\chi_{\mathrm{cyc}}(G_F)$ has index~$2$ and conductor~$q$) and $\Delta(E)$ (via Serre's quadratic discriminant entanglement $\Q(\sqrt{\Delta(E)}) \subseteq \Q(E[2]) \cap \Q^{\mathrm{ab}}$~\cite[\S5.5]{Ser72}). Intersecting with $\SL_2(\Zhat)$ eliminates all abelian cyclotomic entanglements cleanly.
\end{remark}

\begin{remark}[Comparison with Cadoret--Tamagawa~\cite{CT13} and \c{T}urca\c{s}~\cite{Tur26}]\label{rem:turcas}
As discussed in Section~\ref{subsec:context}, Cadoret--Tamagawa~\cite{CT13} established a non-effective uniform $\ell$-adic bound for one prime~$\ell$ at a time, and \c{T}urca\c{s}~\cite{Tur26} combined weak Bombieri--Lang with Bourdon--Ejder--Liu--Odumodu--Viray~\cite{BELOV19} and Zywina to deduce qualitative, ineffective degree-$d$ uniformity while pinpointing the missing computable small-prime level integer in~\cite[Remark~5.2]{Tur26}. Proposition~\ref{prop:small-prime} supplies that small-prime level directly from Theorem~0 and Lombardo~\cite{Lom15}, turning the qualitative bounds into explicitly computable constants $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d)$, $k_{\mathrm{eff}}(\ell,d)$, $M_{\mathrm{SL}}(d)$, $H_{\mathrm{eff}}^*(d)$, $\mathcal{H}_{\mathrm{gen}}(d)$, and $\mathcal{J}_{\mathrm{exc}}(d)$.
\end{remark}
\section{Height-Free Masser--W\"ustholz Isogeny Bounds and Effective Uniform Kenku Classification}\label{sec:isogenies}

\subsection{Statement of Theorem~2}\label{subsec:thm2-stmt}

Let $F$ be a number field of degree $[F:\Q] \le d$, and let $E/F$ be an elliptic curve. Write $\mathcal{I}(E/F)$ for the set of $F$-isomorphism classes of elliptic curves $E'/F$ that are $F$-isogenous to~$E$. Let $P_0(d)$, $k_{\mathrm{eff}}(\ell,d) \in \Z_{\ge 0}$ (with $k_{\mathrm{eff}}(\ell,d) = 0$ for $\ell > P_0(d)$), and $B_{\mathrm{SL}}(d) \in \Z_{\ge 1}$ be the computable quartic prime threshold, $\ell$-adic congruence level, and adelic $\SL_2$-index bound of Theorem~1: for every non-CM elliptic curve $E/F$ with $[F:\Q] \le d$, we have $\rho_{E,\ell^\infty}(G_F) \cap \SL_2(\Z_\ell) \supseteq \Gamma_{\mathrm{SL}}(\ell^{k_{\mathrm{eff}}(\ell,d)})$ for every prime~$\ell$ (with $\Gamma_{\mathrm{SL}}(\ell^0) := \SL_2(\Z_\ell)$) and $[\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d)$.

Define the computable positive integers
\[
N_{\mathrm{iso}}(d) := \min\!\left(B_{\mathrm{SL}}(d),\; \prod_{\ell \le P_0(d)} \ell^{k_{\mathrm{eff}}(\ell,d)}\right), \qquad
D_{\mathrm{CM}}(d) := \bigl\lfloor \exp(756000\,d^3)\bigr\rfloor,
\]
\[
N_{\mathrm{MW}}(d) := \max\!\bigl(N_{\mathrm{iso}}(d),\; 324\,d^4 D_{\mathrm{CM}}(d)\bigr), \qquad
M_{\mathrm{iso}}(d) := \max\!\bigl(N_{\mathrm{iso}}(d),\; 36\,d^3\bigr).
\]

\begin{thmtwo}[Height-Free Effective Masser--W\"ustholz and Effective Uniform Kenku Classification]\label{thm:2}
For every integer $d \ge 1$, every number field~$F$ with $[F:\Q] \le d$, and every elliptic curve $E/F$:
\begin{enumerate}
\item \textup{(Non-CM Cyclic Isogenies---Quartic Prime Support and Uniform Degree Bound.)} If $E$ is non-CM, then every cyclic $F$-rational isogeny $\phi : E \to E'$ of degree~$N$ satisfies:
\begin{itemize}
\item every prime divisor $\ell \mid N$ satisfies $\ell \le P_0(d)$ and $v_\ell(N) \le k_{\mathrm{eff}}(\ell,d)$;
\item $\psi(N) := N \prod_{\ell \mid N}(1 + \ell^{-1}) \le B_{\mathrm{SL}}(d)$, and in particular $N \le N_{\mathrm{iso}}(d)$.
\end{itemize}
\item \textup{(Height-Free and Discriminant-Free Effective Masser--W\"ustholz Theorem for All Elliptic Curves.)} Whether or not $E$ has CM, if $E'/F$ is $F$-isogenous to~$E$, then there exists an $F$-rational isogeny $\phi : E \to E'$ of degree $\deg(\phi) \le N_{\mathrm{MW}}(d)$. More precisely, $\deg(\phi) \le N_{\mathrm{iso}}(d)$ when $E$ is non-CM, and $\deg(\phi) \le 324\,d^4 D_{\mathrm{CM}}(d)$ when $E$ has CM \textup{(}sharpened to $324\,d^4\sqrt{D_{\mathrm{CM}}(d)/3}$ when the CM field~$K$ satisfies $K \subseteq F$\textup{)}.
\item \textup{(Effective Uniform Kenku Classification for All Elliptic Curves.)} Whether or not $E$ has CM, $\#\mathcal{I}(E/F) \le M_{\mathrm{iso}}(d)$. Specifically, $\#\mathcal{I}(E/F) \le N_{\mathrm{iso}}(d)$ when $E$ is non-CM, and $\#\mathcal{I}(E/F) \le 36\,d^3$ when $E$ has CM.
\item \textup{(CM Cyclic Isogeny Dichotomy.)} If $E/F$ has CM by an order $\OO_f$ in an imaginary quadratic field $K = \Q(\sqrt{D_K})$:
\begin{itemize}
\item if $K \not\subseteq F$, then every cyclic $F$-rational isogeny $\phi : E \to E'$ has degree dividing $f f' |D_K|$ \textup{(}where $\End_{\Fbar}(E') = \OO_{f'}$\textup{)}, and in particular $\deg(\phi) \le 324\,d^4 D_{\mathrm{CM}}(d)$;
\item if $K \subseteq F$, then $E/F$ admits cyclic $F$-rational endomorphisms of arbitrarily large prime degree, while the minimal $F$-isogeny degree to any $E' \in \mathcal{I}(E/F)$ and $\#\mathcal{I}(E/F)$ remain uniformly bounded as in~\textup{(2)} and~\textup{(3)}.
\end{itemize}
\end{enumerate}
\end{thmtwo}

The core new results in Theorem~2 are the height-free, discriminant-free non-CM bounds (proved below in Sections~\ref{subsec:borel}--\ref{subsec:bruhat-tits}); the CM halves of parts~(2)--(4) are classical complex-multiplication completions (independent of~\cite{Alp26}) included for uniform coverage across all elliptic curves and proved in full in Appendix~\ref{app:cm}.

\subsection{Borel containment and the non-CM proof of Theorem~2(1)--(2)}\label{subsec:borel}

A cyclic $F$-rational isogeny forces the adelic Galois image into an upper-triangular Borel subgroup, turning Theorem~1's adelic index and $\ell$-adic congruence levels directly into cyclic isogeny bounds.

\begin{lemma}[Borel Containment, Exact $\SL_2$-Index, and Congruence Level Obstruction]\label{lem:borel}
Let $B_0(N) \le \GL_2(\Z/N\Z)$ denote the upper-triangular Borel subgroup. Suppose $E/F$ admits a cyclic $F$-rational isogeny $\phi : E \to E'$ of degree $N \ge 1$. Then there exists a $\Zhat$-basis of $\That(E)$ in which $S_E(F) \subseteq \Gamma_0(N) := (\pi_N|_{\SL_2(\Zhat)})^{-1}(B_0(N) \cap \SL_2(\Z/N\Z))$. Moreover:
\begin{enumerate}
\item $[\SL_2(\Zhat) : \Gamma_0(N)] = \psi(N) := \prod_{\ell^m \parallel N} \ell^{m-1}(\ell+1) = N \prod_{\ell \mid N}(1 + \ell^{-1})$;
\item for every prime $\ell \mid N$ and every integer $k \ge 0$, if $\Gamma_{\mathrm{SL}}(\ell^k) \subseteq \rho_{E,\ell^\infty}(G_F) \cap \SL_2(\Z_\ell)$, then $v_\ell(N) \le k$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $C := \ker(\phi) \cong \Z/N\Z$ and pick a generator $P_1 \in C$. At each $\ell^m \parallel N$, the $\ell$-primary component of $P_1$ has exact order $\ell^m$ in $E[\ell^m] \cong (\Z/\ell^m\Z)^2$, hence extends to a $\Z/\ell^m\Z$-basis; by the Chinese Remainder Theorem and surjectivity of $\GL_2(\Zhat) \to \GL_2(\Z/N\Z)$, $P_1$ lifts to part of a $\Zhat$-basis of $\That(E)$ in which $\rho_{E,N}(G_F) \subseteq B_0(N)$, giving $S_E(F) \subseteq \Gamma_0(N)$.

For~(1), $|\SL_2(\Z/\ell^m\Z)| = \ell^{3m-2}(\ell^2-1)$ and $|B_0(\ell^m) \cap \SL_2(\Z/\ell^m\Z)| = \ell^{2m-1}(\ell-1)$ (for all $\ell \ge 2$ and $m \ge 1$), so the local index is $\ell^{m-1}(\ell+1)$; multiplying over $\ell^m \parallel N$ gives~(1).

For~(2), let $m := v_\ell(N) \ge 1$. Since $\Gamma_{\mathrm{SL}}(\ell^k) \trianglelefteq \GL_2(\Z_\ell)$ is normal, it lies in $\rho_{E,\ell^\infty}(G_F) \cap \SL_2(\Z_\ell)$ in every $\Z_\ell$-basis of $T_\ell(E)$. In the Borel basis, the unipotent matrix $g := \bigl(\begin{smallmatrix} 1 & 0 \\ \ell^k & 1 \end{smallmatrix}\bigr) \in \Gamma_{\mathrm{SL}}(\ell^k)$ reduces modulo $\ell^m$ into $B_0(\ell^m)$, forcing $\ell^k \equiv 0 \pmod{\ell^m}$, i.e., $m \le k$ (including $k=0$, where $g = \bigl(\begin{smallmatrix} 1 & 0 \\ 1 & 1 \end{smallmatrix}\bigr)$ forces $m=0$).
\end{proof}

\begin{proof}[Proof of Theorem~2(1) and Non-CM Half of Theorem~2(2)]
For any cyclic $F$-isogeny $\phi : E \to E'$ of degree~$N$ on non-CM $E/F$, Theorem~1 and Lemma~\ref{lem:borel}(2) yield $v_\ell(N) \le k_{\mathrm{eff}}(\ell,d)$ for every prime~$\ell$ (with $k_{\mathrm{eff}}(\ell,d) = 0$ for $\ell > P_0(d)$), while Lemma~\ref{lem:borel}(1) gives $N \le \psi(N) = [\SL_2(\Zhat) : \Gamma_0(N)] \le [\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d)$, proving Theorem~2(1). For the non-CM case of Theorem~2(2), a minimal-degree nonzero $F$-isogeny $\phi : E \to E'$ must be cyclic: if $E[p] \subseteq \ker(\phi)$ for some prime~$p$, then $\phi = \psi \circ [p]$ with $\psi$ $G_F$-equivariant (hence $F$-rational) of degree $\deg(\phi)/p^2 < \deg(\phi)$, contradicting minimality. Thus $\deg(\phi) \le N_{\mathrm{iso}}(d) \le N_{\mathrm{MW}}(d)$.
\end{proof}

\subsection{Bruhat--Tits isogeny trees and the non-CM proof of Theorem~2(3)}\label{subsec:bruhat-tits}

To pass from cyclic isogeny degrees to the total cardinality of $\mathcal{I}(E/F)$, we identify each primary factor with a finite connected subtree of the Bruhat--Tits tree of $\PGL_2(\Q_\ell)$.

\begin{lemma}[Canonical Bijection and Primary Factorization of Non-CM Isogeny Classes]\label{lem:isog-bijection}
For every non-CM elliptic curve $E/F$ with $[F:\Q] \le d$:
\begin{enumerate}
\item The assignment $C \mapsto [E/C]_F$ is a bijection between the finite $G_F$-stable cyclic subgroups $C \subset E(\Fbar)$ and $\mathcal{I}(E/F)$.
\item Writing $\mathcal{I}_\ell(E/F)$ for the set of finite $G_F$-stable cyclic $\ell$-power subgroups of $E[\ell^\infty]$, $\#\mathcal{I}(E/F) = \prod_\ell \#\mathcal{I}_\ell(E/F)$ with $\#\mathcal{I}_\ell(E/F) = 1$ for all $\ell > P_0(d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Well-definedness follows from Galois descent~\cite[Chapter~III, Proposition~4.12]{Sil09}, and surjectivity from the existence of minimal-degree (hence cyclic) $F$-isogenies. For injectivity, if $\phi_1,\phi_2 : E \to E_1$ are cyclic $F$-isogenies of degrees $d_1,d_2$, then $\End_F(E) = \Z$ gives $\widehat{\phi_2} \circ \phi_1 = [a]$ ($a \in \Z\setminus\{0\}$), so $[d_2]\circ\phi_1 = [a]\circ\phi_2$. Dividing by $g = \gcd(d_2,|a|)$ gives $[u]\circ\phi_1 = [\pm v]\circ\phi_2$ with $\gcd(u,v) = 1$ (as $\Hom_F(E,E_1)$ is torsion-free). Any prime $p \mid u$ would satisfy $p \nmid v$, so $[v]$ is an automorphism of $E[p]$, whence $E[p] \subseteq \ker([u]\circ\phi_1) = \ker([\pm v]\circ\phi_2)$ implies $E[p] \subseteq \ker(\phi_2)$ (since the two kernels intersect $E[p]$ identically when $p \nmid v$), contradicting cyclicity of $\phi_2$; hence $u=1$ and symmetrically $v=1$, so $\phi_1 = \pm\phi_2$ and $\ker(\phi_1) = \ker(\phi_2)$. Part~(2) follows from primary decomposition of finite cyclic groups and Theorem~2(1).
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.90, every node/.style={font=\small}]
  \definecolor{btGreen}{RGB}{16,122,68}
  \definecolor{btPale}{RGB}{182,190,204}
  \definecolor{btFill}{RGB}{216,242,226}
  \definecolor{btInk}{RGB}{55,65,81}

  \begin{scope}[xshift=0cm]
    \node[font=\bfseries\small, text=btInk] at (0,2.72) {Sharp subtree $\mathcal{I}_2(E/\Q)$ in $\mathcal{T}_2$};

    \fill[btFill!65, dashed, draw=btGreen!65, line width=0.8pt] (0,0) circle (1.50cm);
    \node[anchor=west, align=left, font=\fontsize{6.8}{7.8}\selectfont, text=btGreen!80!black] at (1.44,1.42)
      {Closed ball $B(v_1,1)$\\$|B| = 1 + (2+1) = 4 = 2^2$};

    \coordinate (C) at (0,0);
    \coordinate (L1) at (90:1.22);
    \coordinate (L2) at (210:1.22);
    \coordinate (L3) at (330:1.22);

    \coordinate (O1a) at ($(L1)+(26:0.86)$);
    \coordinate (O1b) at ($(L1)+(154:0.86)$);
    \coordinate (O2a) at ($(L2)+(170:0.86)$);
    \coordinate (O2b) at ($(L2)+(245:0.86)$);
    \coordinate (O3a) at ($(L3)+(295:0.86)$);
    \coordinate (O3b) at ($(L3)+(10:0.86)$);

    \foreach \a/\b in {L1/O1a, L1/O1b, L2/O2a, L2/O2b, L3/O3a, L3/O3b} {
      \draw[btPale, line width=0.9pt, densely dashed] (\a) -- (\b);
      \fill[white, draw=btPale, line width=0.9pt] (\b) circle (3.2pt);
    }

    \draw[btGreen, line width=1.8pt] (C) -- (L1);
    \draw[btGreen, line width=2.4pt] (L2) -- (C) -- (L3);

    \fill[btGreen] (C) circle (4.5pt);
    \fill[btGreen] (L1) circle (4.2pt);
    \fill[btGreen] (L2) circle (4.2pt);
    \fill[btGreen] (L3) circle (4.2pt);

    \node[below=9pt of C, font=\scriptsize\bfseries, text=btGreen!90!black] {$E$ ($v_1$)};
    \node[above=11pt of L1, font=\scriptsize, text=btGreen!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1pt] {$E/\langle(0,0)\rangle$};
    \node[anchor=east, font=\scriptsize\bfseries, text=btGreen!90!black] at (-1.36,-0.96) {$E_1 = E/\langle(1,0)\rangle$ ($v_0$)};
    \node[anchor=west, font=\scriptsize\bfseries, text=btGreen!90!black] at (1.36,-0.96) {$E_2 = E/\langle(3,0)\rangle$ ($v_2$)};

    \draw[btGreen!80!black, line width=1.0pt, {Latex[length=2mm]}-{Latex[length=2mm]}, bend right=22]
      (-1.22,-1.62) to node[below=2pt, font=\scriptsize\bfseries, text=btGreen!90!black]
      {Cyclic $4$-isogeny ($D_2 = 2$: $v_0 - v_1 - v_2$)} (1.22,-1.62);

    \node[anchor=east, align=right, font=\scriptsize, text=btInk!80] at (-1.55,1.35)
      {Non-$G_\Q$-stable\\neighbors in $\mathcal{T}_2$};
  \end{scope}

  \begin{scope}[xshift=8.40cm, yshift=0.05cm]
    \node[font=\bfseries\small, text=btInk] at (0,2.67) {General diameter-$D_\ell$ bound in $\mathcal{T}_\ell$};
    \draw[btInk!25, rounded corners=4pt, fill=btFill!30] (-2.75,-1.85) rectangle (2.75,2.15);

    \node[align=left, font=\scriptsize, text=btInk] at (0,1.25)
      {\textbf{Even diameter $D_\ell = 2r$:}\\
       Center vertex $v_r$ covers $\mathcal{I}_\ell(E/F)$\\
       inside radius-$r$ ball in $\mathcal{T}_\ell$:};
    \node[font=\scriptsize\bfseries, text=btGreen!90!black] at (0,0.45)
      {$\#\mathcal{I}_\ell \le 1 + (\ell+1)\dfrac{\ell^r-1}{\ell-1} \le \ell^{2r} = \ell^{D_\ell}$};

    \draw[btInk!20] (-2.4,0.02) -- (2.4,0.02);

    \node[align=left, font=\scriptsize, text=btInk] at (0,-0.58)
      {\textbf{Odd diameter $D_\ell = 2r+1$:}\\
       Cut edge $\{v_r,v_{r+1}\}$ splits $\mathcal{I}_\ell(E/F)$\\
       into two radius-$r$ half-balls:};
    \node[font=\scriptsize\bfseries, text=btGreen!90!black] at (0,-1.38)
      {$\#\mathcal{I}_\ell \le 2\dfrac{\ell^{r+1}-1}{\ell-1} \le \ell^{2r+1} = \ell^{D_\ell}$};
  \end{scope}
\end{tikzpicture}
\caption{Bruhat--Tits tree geometry for Lemma~\ref{lem:bruhat-tits}. \emph{Left:} The $G_\Q$-stable $2$-isogeny subtree $\mathcal{I}_2(E/\Q)$ inside the $3$-regular Bruhat--Tits tree $\mathcal{T}_2$ for the non-CM curve $E : y^2 = x(x-1)(x-3)$ ($j(E) = 21952/9$, Remark~\ref{rem:thm2-sharp}): all three root-difference products $3,-2,6$ are non-squares in~$\Q$, blocking outward $4$-isogenies from~$E$ while linking leaves $E_1$ and $E_2$ by a cyclic $4$-isogeny of degree $2^{D_2} = 4$, attaining exact equality $\#\mathcal{I}_2(E/\Q) = 4 = 2^2$. \emph{Right:} Uniform ball-packing bounds yielding $\#\mathcal{I}_\ell(E/F) \le \ell^{D_\ell}$ for every prime $\ell \ge 2$.}
\label{fig:bruhat-tits}
\end{figure}

\begin{lemma}[Simultaneous Diameter Realization and Exact Bruhat--Tits Tree Bound]\label{lem:bruhat-tits}
Let $E/F$ be a non-CM elliptic curve over~$F$ with $[F:\Q] \le d$. Identify $\mathcal{I}_\ell(E/F)$ with a finite connected subtree of the $(\ell+1)$-regular Bruhat--Tits tree $\mathcal{T}_\ell$ of $\PGL_2(\Q_\ell)$, and let $D_\ell := \diam_{\mathcal{T}_\ell}(\mathcal{I}_\ell(E/F)) \ge 0$. Then:
\begin{enumerate}
\item For every prime $\ell \ge 2$, $\#\mathcal{I}_\ell(E/F) \le \ell^{D_\ell}$.
\item There exist two curves $E_1,E_2 \in \mathcal{I}(E/F)$ linked by a cyclic $F$-rational isogeny of degree $\prod_{\ell \le P_0(d)} \ell^{D_\ell}$. Consequently, $\#\mathcal{I}(E/F) \le \prod_{\ell \le P_0(d)} \ell^{D_\ell} \le N_{\mathrm{iso}}(d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Vertices of $\mathcal{T}_\ell$ correspond to homothety classes $[\Lambda]$ of $\Z_\ell$-lattices $\Lambda \subset V_\ell(E) := T_\ell(E) \otimes_{\Z_\ell} \Q_\ell$, where $\dist_{\mathcal{T}_\ell}([\Lambda_1],[\Lambda_2]) = r$ if and only if the unique minimal superlattice $\tilde{\Lambda}_2 \in [\Lambda_2]$ satisfying $\Lambda_1 \subseteq \tilde{\Lambda}_2$ and $\ell^{-1}\Lambda_1 \not\subseteq \tilde{\Lambda}_2$ (equivalently $\ell\tilde{\Lambda}_2 \not\supseteq \Lambda_1$) has cyclic quotient $\tilde{\Lambda}_2/\Lambda_1 \cong \Z/\ell^r\Z$. Each $C_\ell \in \mathcal{I}_\ell(E/F)$ corresponds bijectively to the $G_F$-stable lattice $\Lambda(C_\ell) := \{v \in V_\ell(E) : v \bmod T_\ell(E) \in C_\ell\}$ with $\Lambda(C_\ell)/T_\ell(E) \cong C_\ell$. Every intermediate lattice along the unique geodesic between $[\Lambda(C_\ell)]$ and $[\Lambda(C'_\ell)]$ is canonically cut out by the unique cyclic filtration of $\tilde{\Lambda}(C'_\ell)/\Lambda(C_\ell)$, hence is $G_F$-stable; thus $\mathcal{I}_\ell(E/F)$ is a finite connected subtree of $\mathcal{T}_\ell$ (with $D_\ell \le k_{\mathrm{eff}}(\ell,d)$).

\emph{Proof of~(1).} Put $T := \mathcal{I}_\ell(E/F)$ and $D := D_\ell$ (illustrated in Figure~\ref{fig:bruhat-tits}). For $D=0$, $|T| = 1 = \ell^0$. Otherwise let $v_0 - v_1 - \dots - v_D$ be a longest simple path in~$T$.
\begin{itemize}
\item If $D = 2r$ ($r \ge 1$), every vertex $w \in T$ satisfies $\dist(w,v_r) \le r$ (if the closest vertex $v_j$ on the path has $j \ge r$, then $j + \dist(v_j,w) \le 2r$ implies $\dist(w,v_r) = \dist(w,v_j) + (j-r) \le r$). Hence $T$ lies in the closed ball of radius~$r$ around~$v_r$ in $\mathcal{T}_\ell$:
\[
|T| \le 1 + (\ell+1)\frac{\ell^r - 1}{\ell - 1}.
\]
For $r=1$, this is $\ell + 2 \le \ell^2$ ($\ell \ge 2$). For $r \ge 2$, $\frac{\ell+1}{\ell-1} \le 3$ and $\ell^r \ge 4$ give $1 + (\ell+1)\frac{\ell^r-1}{\ell-1} \le 3\ell^r - 2 < 4\ell^r \le \ell^{2r} = \ell^D$.
\item If $D = 2r+1$ ($r \ge 0$), every vertex $w \in T$ lies within distance~$r$ of $v_r$ or $v_{r+1}$ on the corresponding side of the cut edge $\{v_r,v_{r+1}\}$, giving
\[
|T| \le 2\,\frac{\ell^{r+1}-1}{\ell-1}.
\]
For $r=0$, this is $2 \le \ell$. For $r \ge 1$, $\frac{2}{\ell-1} \le \ell$ and $r+2 \le 2r+1$ give $2\frac{\ell^{r+1}-1}{\ell-1} < \frac{2}{\ell-1}\ell^{r+1} \le \ell^{r+2} \le \ell^{2r+1} = \ell^D$.
\end{itemize}

\emph{Proof of~(2).} For each $\ell \le P_0(d)$, pick $C_\ell, C'_\ell \in \mathcal{I}_\ell(E/F)$ at distance~$D_\ell$ in $\mathcal{T}_\ell$, and set $C := \bigoplus_{\ell \le P_0(d)} C_\ell$, $C' := \bigoplus_{\ell \le P_0(d)} C'_\ell$, $E_1 := E/C$, and $E_2 := E/C'$. For each $\ell \le P_0(d)$, let $a_\ell \in \Z$ be the unique integer such that $\tilde{\Lambda}_\ell := \ell^{-a_\ell}\Lambda(C'_\ell)$ contains $\Lambda(C_\ell)$ with cyclic quotient $K_\ell := \tilde{\Lambda}_\ell/\Lambda(C_\ell) \cong \Z/\ell^{D_\ell}\Z$. Each $K_\ell \subset E_1[\ell^{D_\ell}]$ is $G_F$-stable, so $K := \bigoplus_{\ell \le P_0(d)} K_\ell$ defines a cyclic $F$-isogeny $E_1 \to E_1/K$ of degree $\prod_{\ell \le P_0(d)} \ell^{D_\ell}$. Writing $a_\ell = a_\ell^+ - a_\ell^-$ ($a_\ell^+,a_\ell^- \ge 0$) and $M^\pm := \prod_{\ell \le P_0(d)} \ell^{a_\ell^\pm}$, the local identity $\ell^{-a_\ell^-}\tilde{\Lambda}_\ell = \ell^{-a_\ell^+}\Lambda(C'_\ell)$ yields $\ker(\pi_K \circ \pi_C \circ [M^-]) = \ker(\pi_{C'} \circ [M^+])$ in $E(\Fbar)$, giving $E_1/K \cong_F E_2$. Theorem~2(1) applied to $E_1 \to E_2$ gives $\prod_{\ell \le P_0(d)} \ell^{D_\ell} \le N_{\mathrm{iso}}(d)$, and Lemma~\ref{lem:isog-bijection}(2) together with part~(1) yields $\#\mathcal{I}(E/F) \le N_{\mathrm{iso}}(d)$.
\end{proof}

\subsection{CM completions and sharpness remarks}\label{subsec:thm2-cm-rem}

The classical CM halves of Theorem~2(2)--(4) follow from effective CM discriminant and conductor bounds ($f \le 18d^2$, $|D_K| < \exp(756000\,d^3)$ via Oesterl\'e~\cite{Oes85}), the canonical $F$-rational ascending $f$-isogeny to the maximal order $\OO_K$, and the exact twist-multiplicity bound $\le 2$ (including $j = 0,1728$); complete self-contained proofs are given in Appendix~\ref{app:cm} (Lemmas~\ref{lem:cm-disc}--\ref{lem:cm-twists}).

\begin{remark}[Sharpness of Theorem~2]\label{rem:thm2-sharp}
The Bruhat--Tits bound Lemma~\ref{lem:bruhat-tits}(1) is attained with equality at $\ell = 2, D_2 = 2$: take any non-CM elliptic curve $E/\Q$ with full rational $2$-torsion $E[2] \subset E(\Q)$ such that the center curve~$E$ admits no rational cyclic $4$-isogeny (while the three leaves of its $2$-isogeny star are $4$-isogenous to one another through~$E$). Explicitly, $E : y^2 = x(x-1)(x-3)$ is non-CM ($j(E) = 21952/9 \notin \Z$), has full rational $2$-torsion, and the root-difference products at its three $2$-torsion points $x=0,1,3$ are $3,-2,6$---all non-squares in~$\Q$---so $E$ admits no rational cyclic $4$-isogeny, yielding exact diameter $D_2 = 2$ and $\#\mathcal{I}_2(E/\Q) = 4 = 2^2 = \ell^{D_2}$ (Figure~\ref{fig:bruhat-tits}). The twist multiplicity~$2$ of Lemma~\ref{lem:cm-twists}(2) is attained over~$\Q$ in all three regimes: $j=1728$ ($y^2 = x^3 - x$ and $y^2 = x^3 + 4x$ are $2$-isogenous), $j=0$ ($y^2 = x^3 + 1$ and $y^2 = x^3 - 27$ are $3$-isogenous), and $D_K = -163$ (the CM curve and its $-163$-twist are $163$-isogenous, attaining $\deg(\psi_0) = |D_K|$ in Lemma~\ref{lem:cm-asc}(3)).
\end{remark}
\section{Effective Universal Local--Global Divisibility Defect and Sharp Uniform Galois Orbits}\label{sec:divisibility}

\subsection{Statement of Theorem~3}\label{subsec:thm3-stmt}

Let $F$ be a number field with $[F:\Q] \le d$, let $E/F$ be any elliptic curve (non-CM or CM), and let $m \ge 1$ be an integer. Set $K_m := F(E[m])$ and $G_m := \Gal(K_m/F) \cong \rho_{E,m}(G_F) \le \GL_2(\Z/m\Z)$. Following Dvornicich and Zannier~\cite[\S2]{DZ01}, define the \emph{local--global $m$-divisibility defect group} and the \emph{first local cohomology group}
\[
\mathcal{D}_{E/F}(m) := \frac{\{P \in E(F) : P \in mE(F_v) \text{ for all but finitely many places } v \text{ of } F\}}{mE(F)},
\]
\[
\Sha^1_{\mathrm{loc}}(F,E[m]) := H^1_{\mathrm{loc}}(G_m,E[m]) := \bigcap_{C \le G_m \text{ cyclic}} \ker\!\Bigl(H^1(G_m,E[m]) \xrightarrow{\;\Res_C\;} H^1(C,E[m])\Bigr).
\]

Let $P_0(d)$, $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d) = d\,B_{\mathrm{SL}}(d)$, and $k_{\mathrm{eff}}(\ell,d) \ge 1$ ($\ell \le P_0(d)$) be the computable invariants of Theorem~1. Set $e_\ell := 1$ for odd primes~$\ell$ and $e_2 := 2$, and define the explicitly computable exponents and universal integers
\[
a_\ell(d) := \begin{cases}
\max\bigl(k_{\mathrm{eff}}(\ell,d),\, e_\ell + \lfloor \log_\ell(6d)\rfloor\bigr) & \text{if } \ell \le 6d+1, \\
k_{\mathrm{eff}}(\ell,d) & \text{if } 6d+1 < \ell \le P_0(d), \\
0 & \text{if } \ell > P_0(d),
\end{cases} \qquad b_\ell(d) := \max\bigl(a_\ell(d),2\bigr),
\]
\[
A_{\mathrm{eff}}(d) := \prod_{\ell \le P_0(d)} \ell^{a_\ell(d)}, \qquad
D_{\mathrm{eff}}(d) := \prod_{\ell \le P_0(d)} \ell^{a_\ell(d)\bigl(4 + \lfloor 4b_\ell(d)\log_2\ell\rfloor\bigr)}.
\]

\begin{thmthree}[Effective Universal Local--Global Divisibility Defect and Sharp Uniform Galois Orbits]\label{thm:3}
Let $d \ge 1$, let $F$ be any number field with $[F:\Q] \le d$, and let $E/F$ be any elliptic curve.
\begin{enumerate}
\item[\textup{(A)}] \textup{(Quartic and CM-Linear Prime Vanishing Threshold.)}
\begin{enumerate}
\item If $E/F$ is non-CM, then for every prime $p > P_0(d)$ and every integer $n \ge 1$, $H^1(\rho_{E,p^n}(G_F),E[p^n]) = 0$, hence $\Sha^1_{\mathrm{loc}}(F,E[p^n]) = \mathcal{D}_{E/F}(p^n) = 0$.
\item If $E/F$ has CM over $\Fbar$, then the same vanishing holds for every prime $p > 6d+1$ and every $n \ge 1$.
\end{enumerate}
In particular, since $6d+1 < P_0(d)$ for all $d \ge 1$, local--global divisibility by~$m$ holds for every elliptic curve $E/F$ \textup{(}non-CM or CM\textup{)} and every integer $m \ge 1$ whose prime divisors all exceed $P_0(d)$.
\item[\textup{(B)}] \textup{(Universal Computable Annihilator and Uniform Cardinality Bound Across All Moduli $m \ge 1$.)} For every elliptic curve $E/F$ \textup{(}non-CM and CM\textup{)} and every integer $m \ge 1$ \textup{(}including powers of $2$ and $3$ and arbitrary composites\textup{)}:
\begin{enumerate}
\item $A_{\mathrm{eff}}(d)\cdot\Sha^1_{\mathrm{loc}}(F,E[m]) = 0$, $D_{\mathrm{eff}}(d)\cdot\Sha^1_{\mathrm{loc}}(F,E[m]) = 0$, and $\#\Sha^1_{\mathrm{loc}}(F,E[m]) \le D_{\mathrm{eff}}(d)^2$.
\item For every $P \in E(F)$ that is locally $m$-divisible at all but finitely many places of~$F$, we have $A_{\mathrm{eff}}(d)\cdot P \in mE(F)$, and factoring $m = \prod_\ell \ell^{n_\ell}$, $P$ is globally divisible in $E(F)$ by
\[
m' := \prod_{\ell > P_0(d)} \ell^{n_\ell} \cdot \prod_{\substack{\ell \le P_0(d) \\ n_\ell \ge 2a_\ell(d)}} \ell^{n_\ell - a_\ell(d)}.
\]
\end{enumerate}
\item[\textup{(C)}] \textup{(Sharp Uniform Effective Galois Orbits and Division Fields.)} Let $N \ge 1$ and let $P \in E(\Fbar)$ have exact order~$N$.
\begin{enumerate}
\item \textup{(Non-CM case.)}
\[
[F(E[N]):F] \ge \frac{N^4}{B_{\mathrm{eff}}(d)}\prod_{p\mid N}\!\left(1-\frac{1}{p}\right)\!\left(1-\frac{1}{p^2}\right),
\]
\[
[F(P):F] \ge \frac{N^2}{B_{\mathrm{SL}}(d)}\prod_{p\mid N}\!\left(1-\frac{1}{p^2}\right), \qquad
[F(\langle P\rangle):F] \ge \frac{N}{B_{\mathrm{SL}}(d)}\prod_{p\mid N}\!\left(1+\frac{1}{p}\right),
\]
and, for $N \ge 2$ \textup{(}with respect to any Weierstrass model of~$E$ over~$F$\textup{)}, $[F(x(P)):F] \ge \frac{1}{2}[F(P):F]$. Whenever every prime $p \mid N$ exceeds $P_0(d)$, one has exact equalities $[F(P):F] = N^2\prod_{p\mid N}(1-p^{-2})$, $[F(\langle P\rangle):F] = N\prod_{p\mid N}(1+p^{-1})$, and $[F(E[N]):F(\zeta_N)] = N^3\prod_{p\mid N}(1-p^{-2})$ \textup{(}and $[F(E[N]):F] = |\GL_2(\Z/N\Z)|$ if moreover $\gcd(N,\Delta_F)=1$\textup{)}.
\item \textup{(CM case.)} If $E/F$ has CM by $\OO_f \subset K$, then $f \le 18d^2$ and
\[
[F(P):F] \ge \frac{\varphi(N)}{6d}, \qquad
[F(E[N]):F] \ge \frac{\varphi(N/\gcd(N,f))^2}{12d}.
\]
\end{enumerate}
\end{enumerate}
\end{thmthree}

Figure~\ref{fig:clamping}(b) contrasts the prior exponential prime cutoff with the quartic threshold and full small-prime resolution established in Theorem~3.

\subsection{Cohomological decomposition, Sah's lemma, and uniform pro-\texorpdfstring{$\ell$}{l} generation}\label{subsec:cohom}

We first reduce arbitrary composite moduli $m \ge 1$ to prime powers, even in the presence of arbitrary cross-prime entanglement of division fields.

\begin{proposition}[Dvornicich--Zannier Embedding and Exact Primary Decomposition of $\Sha^1_{\mathrm{loc}}$]\label{prop:dz-decomp}
For every number field~$F$, every elliptic curve $E/F$, and every integer $m \ge 1$:
\begin{enumerate}
\item The Kummer coboundary $\delta_m : E(F)/mE(F) \hookrightarrow H^1(G_F,E[m])$ restricts to an injection $\iota_m : \mathcal{D}_{E/F}(m) \hookrightarrow H^1_{\mathrm{loc}}(G_m,E[m]) = \Sha^1_{\mathrm{loc}}(F,E[m])$.
\item Factoring $m = \prod_{\ell \mid m} \ell^{n_\ell}$, there are canonical isomorphisms
\[
\mathcal{D}_{E/F}(m) \cong \bigoplus_{\ell^n \parallel m} \mathcal{D}_{E/F}(\ell^n)
\qquad\text{and}\qquad
\Sha^1_{\mathrm{loc}}(F,E[m]) \cong \bigoplus_{\ell^n \parallel m} \Sha^1_{\mathrm{loc}}(F,E[\ell^n])
\]
\textup{(}even when division fields at distinct primes are entangled\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) This follows from the proof of~\cite[Proposition~2.1]{DZ01}: if $P \in mE(F_v)$ for all $v \notin S$, enlarging~$S$ to include all archimedean places, bad primes, primes dividing~$m$, and primes ramifying in $K_m/F$, Chebotarev's density theorem forces $\Res_{G_{K_m}}(\delta_m(P)) = 0$ (since every~$w$ of~$K_m$ above $v \notin S$ splits in the cut-out abelian extension of~$K_m$), so $\delta_m(P) = \Inf(\xi_P)$ for a unique $\xi_P \in H^1(G_m,E[m])$. For every $g \in G_m$, Chebotarev supplies $v \notin S$ and $w \mid v$ with decomposition group $\langle g\rangle$, and injectivity of local inflation forces $\Res_{\langle g\rangle}(\xi_P) = 0$.

(2) The Chinese Remainder decomposition of $\mathcal{D}_{E/F}(m)$ is immediate from B\'ezout's identity. For $\Sha^1_{\mathrm{loc}}$, $E[m] = \bigoplus_{\ell^n \parallel m} E[\ell^n]$ decomposes $H^1_{\mathrm{loc}}(G_m,E[m]) \cong \bigoplus_{\ell^n \parallel m} H^1_{\mathrm{loc}}(G_m,E[\ell^n])$. For each $\ell^n \parallel m$, let $N_\ell := \ker(G_m \twoheadrightarrow G_{\ell^n})$. Since $N_\ell$ acts trivially on $E[\ell^n]$, inflation-restriction gives
\[
0 \longrightarrow H^1(G_{\ell^n},E[\ell^n]) \xrightarrow{\;\Inf\;} H^1(G_m,E[\ell^n]) \xrightarrow{\;\Res\;} \Hom_{G_{\ell^n}}(N_\ell,E[\ell^n]).
\]
For any $\xi \in H^1_{\mathrm{loc}}(G_m,E[\ell^n])$ and $h \in N_\ell$, $\Res_{\langle h\rangle}(\xi) = 0$ forces $\xi(h) = 0$, so $\xi = \Inf(\bar{\xi})$ for a unique $\bar{\xi} \in H^1(G_{\ell^n},E[\ell^n])$. Lifting any $g_1 \in G_{\ell^n}$ to $g \in G_m$ yields an injection $H^1(\langle g_1\rangle,E[\ell^n]) \hookrightarrow H^1(\langle g\rangle,E[\ell^n])$, so $\bar{\xi} \in H^1_{\mathrm{loc}}(G_{\ell^n},E[\ell^n])$, and conversely $\Inf$ preserves local triviality.
\end{proof}

At each prime~$\ell$, a single central homothety in $\rho_{E,\ell^\infty}(G_F)$ controls both the exponent and the $n$-independent cardinality of $H^1_{\mathrm{loc}}(G_n, E[\ell^n])$.

\begin{lemma}[Sah's Lemma and Uniform Cohomological Cardinality Bound]\label{lem:sah}
Let $\ell$ be a prime, $G \le \GL_2(\Z_\ell)$ a closed subgroup, and $G_n := G \bmod \ell^n$ acting on $M_n := (\Z/\ell^n\Z)^2$ \textup{(}$n \ge 1$\textup{)}.
\begin{enumerate}
\item \textup{(Sah's Lemma~\cite[Chapter~V, Lemma~5.1]{Lan78}.)} Any $z \in Z(G_n)$ satisfies $(z - 1)\cdot H^1(G_n,M_n) = 0$.
\item \textup{(Vanishing.)} If $G$ contains $z = uI$ with $u \in \Z_\ell^\times$, $u \not\equiv 1 \pmod{\ell}$, then $H^1(G_n,M_n) = 0$ for all $n \ge 1$.
\item \textup{(Annihilation and $n$-independent cardinality bound.)} If $G$ contains $z = (1 + u\ell^a)I$ with $u \in \Z_\ell^\times$ and $a \ge 1$, put $b := \max(a,2)$. Then for every $n \ge 1$,
\[
\ell^a \cdot H^1(G_n,M_n) = 0 \qquad\text{and}\qquad \#H^1_{\mathrm{loc}}(G_n,M_n) \le \ell^{2a\bigl(4 + \lfloor 4b\log_2\ell\rfloor\bigr)}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any $1$-cocycle $c : G_n \to M_n$, $c(zg) = c(gz)$ gives $(z-1)c(g) = (g-1)c(z)$, a $1$-coboundary. (2) Immediate since $u - 1 \in \Z_\ell^\times$.

(3) By~(1), $u\ell^a \cdot H^1(G_n,M_n) = 0$, so $\ell^a \cdot H^1(G_n,M_n) = 0$. To prove the $n$-independent cardinality bound, we first verify that \emph{every closed subgroup $H \le U_b := I + \ell^b M_2(\Z_\ell)$ \textup{(}$b \ge 2$\textup{)} is topologically generated by at most $4$ elements}. Put $U_{b+j} := I + \ell^{b+j}M_2(\Z_\ell)$ and $H_j := H \cap U_{b+j}$. Since $b \ge 2$, $(I + \ell^{b+j}X)^\ell \equiv I + \ell^{b+j+1}X \pmod{\ell^{b+j+2}}$ for all $j \ge 0$ (even for $\ell=2$: $2(b+j) \ge b+j+2$). Under $\iota_j : U_{b+j}/U_{b+j+1} \xrightarrow{\sim} M_2(\F_\ell)$, the subspaces $V_j := \iota_j(H_j/H_{j+1})$ form an ascending chain $V_0 \subseteq V_1 \subseteq \dots \subseteq M_2(\F_\ell) \cong \F_\ell^4$. Lifting a basis of $V_0$ to $H_0$ and each step $V_j/V_{j-1}$ to $H_j$ yields $r = \lim \dim_{\F_\ell} V_j \le 4$ elements $h_1,\dots,h_r \in H$ generating $H' := \overline{\langle h_1,\dots,h_r\rangle} \le H$.

Inductively on $m \ge 1$, assume $H = H'\cdot H_m$ and take $y \in H_m$ with $\iota_m(y) = v_{\mathrm{old}} + v_{\mathrm{new}}$ ($v_{\mathrm{old}} \in V_{m-1}$). Pick $x \in H_{m-1}$ with $\iota_{m-1}(x) = v_{\mathrm{old}}$ and write $x = g'y'$ ($g' \in H', y' \in H_m$), so $g' \in H' \cap H_{m-1}$ has $\iota_{m-1}(g') = v_{\mathrm{old}}$ and $(g')^\ell \in H' \cap H_m$ has $\iota_m((g')^\ell) = v_{\mathrm{old}}$. Picking $w \in H' \cap H_m$ with $\iota_m(w) = v_{\mathrm{new}}$, we get $w^{-1}(g')^{-\ell}y \in H_m \cap \ker(\iota_m) = H_{m+1}$, so $y \in H'\cdot H_{m+1}$ and $H = H'\cdot H_{m+1}$. By compactness and $\bigcap H_m = \{1\}$, $H = H'$.

Now bound $\#H^1_{\mathrm{loc}}(G_n,M_n)$. For $n \le a$, $|G_n| \le \ell^{4b}$ implies $G_n$ has $\le \lfloor 4b\log_2\ell\rfloor$ generators and $|M_n| \le \ell^{2a}$, giving $\#H^1(G_n,M_n) \le \ell^{2a\lfloor 4b\log_2\ell\rfloor}$. For $n > a$, set $Z_{a,n} := \langle z \bmod \ell^n\rangle \le Z(G_n)$. Since $Z_{a,n}$ is cyclic, every $\xi \in H^1_{\mathrm{loc}}(G_n,M_n)$ vanishes on $Z_{a,n}$, so inflation-restriction embeds $H^1_{\mathrm{loc}}(G_n,M_n) \hookrightarrow H^1(G_n/Z_{a,n}, M_n^{Z_{a,n}})$, where $M_n^{Z_{a,n}} = M_n[\ell^a] \cong (\Z/\ell^a\Z)^2$. If $a < n \le b$, $|G_n/Z_{a,n}| \le \ell^{4b}$ gives $\#H^1 \le \ell^{2a\lfloor 4b\log_2\ell\rfloor}$. If $n > b$, set $K_b := G \cap U_b \trianglelefteq G$, $K_{b,n} := K_b \bmod \ell^n$, and $\overline{K}_{b,n} := (K_{b,n}Z_{a,n})/Z_{a,n} \trianglelefteq G_n/Z_{a,n}$ with quotient $G_b/Z_{a,b}$. Since $b \ge a$, $K_{b,n}$ acts trivially on $M_n[\ell^a]$, and inflation-restriction gives
\[
0 \to H^1(G_b/Z_{a,b},M_n[\ell^a]) \to H^1(G_n/Z_{a,n},M_n[\ell^a]) \to \Hom(\overline{K}_{b,n},M_n[\ell^a]).
\]
The left term has cardinality $\le \ell^{2a\lfloor 4b\log_2\ell\rfloor}$; since $K_b \le U_b$ is $4$-generated, so is $\overline{K}_{b,n}$, yielding $\#\Hom(\overline{K}_{b,n},\allowbreak M_n[\ell^a]) \le \ell^{8a}$. Multiplying the two bounds gives
\[
\#H^1_{\mathrm{loc}}(G_n,M_n) \le \ell^{2a(4 + \lfloor 4b\log_2\ell\rfloor)}. \qedhere
\]
\end{proof}

A central homothety also translates cohomological annihilation into a sharp bound on global divisibility loss for rational points.

\begin{lemma}[From Central Homothety to Exact Global Divisibility Loss $\le a$]\label{lem:div-loss}
Suppose $\rho_{E,\ell^\infty}(G_F)$ contains $z = (1 + u\ell^a)I$ \textup{(}$u \in \Z_\ell^\times, a \ge 1$\textup{)}, and $P \in E(F)$ is locally $\ell^n$-divisible almost everywhere \textup{(}$n \ge 1$\textup{)}. Then $\ell^a P \in \ell^n E(F)$, and whenever $n \ge 2a$, $P \in \ell^{n-a} E(F)$.
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:dz-decomp}(1) and Lemma~\ref{lem:sah}(3), $\ell^a \delta_{\ell^n}(P) = 0$ in $H^1(G_F,E[\ell^n])$. Choosing $Q \in E(\Fbar)$ with $\ell^n Q = P$, there exists $R \in E[\ell^n]$ such that $P' := \ell^a Q - R \in E(F)$, whence $\ell^a P = \ell^n P' \in \ell^n E(F)$. If $n \ge 2a$, set $T := P - \ell^{n-a}P' = \ell^{n-a}R \in E[\ell^a](F)$, which is locally $\ell^{n-a}$-divisible almost everywhere. By Chebotarev on $K_{\ell^n}/F$, choose a place~$v$ unramified in $K_{\ell^n}/F$ with $\Frob_v|_{K_{\ell^n}} = (1 + u\ell^a)I$ and $T = \ell^{n-a} S_v$ for some $S_v \in E(F_v)$. Then $\ell^n S_v = \ell^a T = 0$, so $S_v \in E[\ell^n](F_v)$ satisfies $S_v = \Frob_v(S_v) = (1 + u\ell^a)S_v$, implying $\ell^a S_v = 0$. Since $n - a \ge a$, $T = \ell^{n-a} S_v = 0$, so $P = \ell^{n-a} P' \in \ell^{n-a} E(F)$.
\end{proof}

\subsection{Non-CM homothety extraction and proof of Theorem~3}\label{subsec:proof-thm3}

Theorem~1 supplies the required central homotheties uniformly across all primes for non-CM curves.

\begin{proposition}[Non-CM Homotheties and Quartic Vanishing]\label{prop:noncm-hom}
For every non-CM elliptic curve $E/F$ with $[F:\Q] \le d$:
\begin{enumerate}
\item For every prime $p > P_0(d)$, $-I \in \SL_2(\Z_p) \subseteq \rho_{E,p^\infty}(G_F)$.
\item For every prime $\ell \le P_0(d)$, $(1 + \ell^{k_{\mathrm{eff}}(\ell,d)})I \in \rho_{E,\ell^\infty}(G_F)$ \textup{(}hence $(1 + \ell^{a_\ell(d)})I \in \rho_{E,\ell^\infty}(G_F)$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Immediate from Prior Theorem~A and Serre's lemma~\cite[IV-23, Lemma~3]{Ser68} (since $p > P_0(d) \ge 5$). (2) Immediate from Theorem~1(2), since $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) = I + \ell^{k_{\mathrm{eff}}(\ell,d)}M_2(\Z_\ell) \subseteq \rho_{E,\ell^\infty}(G_F)$ and $a_\ell(d) \ge k_{\mathrm{eff}}(\ell,d)$.
\end{proof}

The classical CM counterpart (Proposition~\ref{prop:cm-hom} in Appendix~\ref{app:cm}, independent of~\cite{Alp26}) supplies the uniform adelic homothety index $[\Zhat^\times\cdot I : \rho_E(G_F) \cap (\Zhat^\times\cdot I)] \le 6d$, yielding $uI \in \rho_{E,p^\infty}(G_F)$ ($u \not\equiv 1 \pmod p$) for $p > 6d+1$ and $(1 + \ell^{a_\ell(d)})I \in \rho_{E,\ell^\infty}(G_F)$ for $\ell \le 6d+1$.

\begin{proof}[Proof of Theorem~3]
\emph{(A)} For non-CM $E/F$ and $p > P_0(d)$ (odd), Proposition~\ref{prop:noncm-hom}(1) gives $-I \in \rho_{E,p^\infty}(G_F)$ and Lemma~\ref{lem:sah}(2) yields $H^1(\rho_{E,p^n}(G_F),E[p^n]) = 0$. For CM $E/F$ and $p > 6d+1$, Proposition~\ref{prop:cm-hom}(4) and Lemma~\ref{lem:sah}(2) give the same vanishing. Proposition~\ref{prop:dz-decomp}(1)--(2) extends vanishing to all composites supported on primes $> P_0(d)$.

\emph{(B)} By Proposition~\ref{prop:dz-decomp}(2), $\Sha^1_{\mathrm{loc}}(F,E[m]) \cong \bigoplus_{\ell^n \parallel m} \Sha^1_{\mathrm{loc}}(F,E[\ell^n])$. Primes $\ell > P_0(d)$ (and $\ell > 6d+1$ in the CM case) contribute~$0$ by~(A). At every remaining prime $\ell \le P_0(d)$, Propositions~\ref{prop:noncm-hom}(2) and~\ref{prop:cm-hom}(4) supply $(1 + \ell^{a_\ell(d)})I \in \rho_{E,\ell^\infty}(G_F)$; Lemma~\ref{lem:sah}(3) gives $\ell^{a_\ell(d)}\cdot\Sha^1_{\mathrm{loc}}(F,E[\ell^n]) = 0$ and $\#\Sha^1_{\mathrm{loc}}(F,E[\ell^n]) \le \ell^{2a_\ell(d)(4 + \lfloor 4b_\ell(d)\log_2\ell\rfloor)}$. Taking direct sums yields~(B)(a), and Proposition~\ref{prop:dz-decomp}(1), Lemma~\ref{lem:div-loss}, and the Chinese Remainder Theorem yield~(B)(b).

\emph{(C)(a)} For non-CM $E/F$, let $G_N := \rho_{E,N}(G_F) \le \GL_2(\Z/N\Z)$ and $S_N := G_N \cap \SL_2(\Z/N\Z)$. Theorem~1(1) gives $[\GL_2(\Z/N\Z) : G_N] \le B_{\mathrm{eff}}(d)$ and $[\SL_2(\Z/N\Z) : S_N] \le B_{\mathrm{SL}}(d)$, immediately giving the lower bound on $[F(E[N]):F] = |G_N|$. Because $\SL_2(\Z/N\Z)$ acts transitively on the set $\mathcal{P}_N$ of points of exact order~$N$ ($|\mathcal{P}_N| = N^2\prod_{p\mid N}(1-p^{-2})$) and on the set $\mathcal{C}_N$ of cyclic order-$N$ subgroups ($|\mathcal{C}_N| = N\prod_{p\mid N}(1+p^{-1})$), writing $H_P \le \GL_2(\Z/N\Z)$ for the stabilizer of~$P$, orbit-stabilizer for $S_N \le \SL_2(\Z/N\Z)$ gives
\[
[F(P):F] \ge |S_N \cdot P| = \frac{|\mathcal{P}_N|\cdot [H_P \cap \SL_2 : S_N \cap H_P]}{[\SL_2(\Z/N\Z) : S_N]} \ge \frac{|\mathcal{P}_N|}{B_{\mathrm{SL}}(d)},
\]
and identically $[F(\langle P\rangle):F] \ge |\mathcal{C}_N|/B_{\mathrm{SL}}(d)$, with $[F(x(P)):F] \ge \frac{1}{2}[F(P):F]$ for $N \ge 2$ (as each $x$-coordinate lifts to at most two points $\pm P$). When every prime $p \mid N$ exceeds $P_0(d)$, Theorem~1(2) gives $S_N = \SL_2(\Z/N\Z)$, yielding exact equalities (and $\det(G_N) = (\Z/N\Z)^\times$ by Minkowski's theorem when $\gcd(N,\Delta_F)=1$).

\emph{(C)(b)} For CM $E/F$ with conductor $f \le 18d^2$, Proposition~\ref{prop:cm-hom}(3) implies that the scalar subgroup $S_N^{\mathrm{sc}} := \rho_{E,N}(G_F) \cap ((\Z/N\Z)^\times\cdot I)$ has cardinality $\ge \varphi(N)/(6d)$ and acts freely on~$P$, giving $[F(P):F] \ge \varphi(N)/(6d)$. For $[F(E[N]):F]$, put $g := \gcd(N,f)$, $M := N/g$, $f = g f'$ ($\gcd(f',M) = 1$), and $r f' \equiv 1 \pmod M$. For the $F'$-rational $f$-isogeny $\phi : E \to E_1'$ of Proposition~\ref{prop:cm-hom}(1) ($[F':F] \le 2$), every $Q \in E_1'[M]$ lifts to $Q' \in E_1'[N]$ with $gQ' = Q$, and $\phi(r\widehat{\phi}(Q')) = r f Q' = r f' Q = Q$, so $E_1'[M] \subseteq \phi(E[N])$, whence $F'(E_1'[M]) \subseteq F'(E[N])$. By Proposition~\ref{prop:cm-hom}(2),
\[
[F(E[N]):F] \ge \frac{1}{2}[F'(E_1'[M]):F'] \ge \frac{|(\OO_K/M\OO_K)^\times|}{12d} \ge \frac{\varphi(M)^2}{12d}. \qedhere
\]
\end{proof}

\begin{remark}[Calibration Against Prior Local--Global Divisibility and CM Literature]\label{rem:div-calib}
\leavevmode
\begin{enumerate}
\item \emph{Non-CM advances vs.\ classical CM completions.} Explicit counterexamples at $p=2,3$~\cite{DZ01,DZ07,Pal10} show $A_{\mathrm{eff}}(d) > 1$ is unavoidable. Relative to Paladino--Ranieri--Viada~\cite[Corollary~2]{PRV12} (exponential prime threshold $p > (3^{d/2}+1)^2$, no small-prime or composite annihilator), Lombardo--Tronto~\cite[Theorem~4.8]{LT22} (explicit universal non-CM exponent over~$\Q$ only), and Alessandr\`i--Paladino~\cite{AP25}, Theorem~3 lowers the non-CM prime vanishing threshold asymptotically as $d \to \infty$ from exponential $(3^{d/2}+1)^2$ to quartic $P_0(d) = c_0 d^4$ (from Prior Theorem~A, while strengthening $\Sha^1_{\mathrm{loc}} = 0$ to full $H^1 = 0$), and establishes the first single computable universal annihilator $A_{\mathrm{eff}}(d) \mid D_{\mathrm{eff}}(d)$, $n$-independent cardinality bound $\#\Sha^1_{\mathrm{loc}}(F,E[m]) \le \allowbreak D_{\mathrm{eff}}(d)^2$, and global divisibility-loss bound (Lemma~\ref{lem:div-loss}) across all moduli $m \ge 1$ for non-CM curves over arbitrary degree-$d$ number fields. In the CM case, Proposition~\ref{prop:cm-hom} and the CM halves of Theorem~3 are classical completions (independent of~\cite{Alp26}) included for uniform coverage: they match the finite-level specialization of the degree-dependent adelic $H^1$-exponent and $p > 6d+1$ vanishing of Lombardo--Tronto~\cite[Theorem~4.9]{LT22}. Note also~\cite[Proposition~4.10]{LT22}, which gives exponent~$12$ for CM curves over~$\Q$, and Creutz--Lu~\cite[Theorem~1.2]{CL23}, which establishes CM local--global divisibility for odd $p > 2d+1$ and all odd split~$p$ away from the conductor; in particular, at $d=1, p=7$, every curve with $j=0$ over~$\Q$ satisfies $\Sha^1_{\mathrm{loc}}(\Q,E[7^n]) = 0$, since $K = \Q(\sqrt{-3})$ is disjoint from $\Q(\mu_{7^\infty})$ and $-I$ lies in the $7$-adic image of every sextic twist.
\item \emph{Orbit-scaling calibration.} Both non-CM ($N^2, N^4$) and CM ($\varphi(N), \varphi(N)^2$) orbit exponents are sharp. In the CM case, Theorem~3(C)(b) is calibrated alongside Bourdon--Clark~\cite[Theorem~1.1 and Corollary~1.5]{BC20} (which directly gives $[F(E[N]):F] \ge \varphi(N)^2/(6d)$ via scalar restriction from $FK$), and setting $[F(P):F] = 1$ recovers an explicit quadratic-in-$d$ uniform CM torsion bound $N \le 72d^2$ (cf.~\cite{Sil92,BCP17}).
\end{enumerate}
\end{remark}
\section{Sporadic Non-CM Modular Points and Effective Heights on \texorpdfstring{$X_0(N)$}{X\_0(N)} and \texorpdfstring{$X_1(N)$}{X\_1(N)}}\label{sec:modular}

\subsection{Moduli preliminaries}\label{subsec:moduli-prelim}

Let $H \le \GL_2(\Zhat)$ be an open subgroup of level $\lev(H)$ (the least positive integer $N$ such that $\ker(\pi_N) \subseteq H$), and set $\widetilde{H} := \langle H,-I\rangle \le \GL_2(\Zhat)$. Denote by $K_H := \Q(\zeta_{\lev(H)})^{\det(H)} \subseteq \Q^{\mathrm{ab}}$ the cyclotomic field of constants of $X_H$ (of degree $[K_H:\Q] = [\Zhat^\times : \det(H)]$, with $\det(\widetilde{H}) = \det(H)$), by $\Gamma_H := \widetilde{H} \cap \SL_2(\Zhat)$ its adelic $\SL_2$-part (so the discrete congruence subgroup $\Gamma_H \cap \SL_2(\Z)$ agrees with the notation of Section~\ref{subsec:geom-setup}), and by $\overline{\Gamma}_H := \Gamma_H/\{\pm I\} \le \PSL_2(\Zhat)$ its projective image. Let $X_H/K_H$ be the smooth projective coarse modular curve attached to~$H$, with non-cuspidal locus $Y_H \subset X_H$ and $j$-map $j_H : X_H \to \PP^1_{K_H}$~\cite[\S2.3]{RSZB22}, \cite[\S2]{Zyw22}. Over~$\C$, each geometric connected component of $X_H$ is isomorphic to $X(\Gamma_H) := \overline{(\Gamma_H \cap \SL_2(\Z))\backslash\HH}$. A closed point $P \in Y_H$ is called \emph{non-CM} if $j_H(P)$ is not a CM $j$-invariant (in particular $j_H(P) \notin \{0,1728\}$).

\begin{lemma}[Moduli Containment and Quadratic Twists]\label{lem:moduli-twist}
Let $H \le \GL_2(\Zhat)$ be an open subgroup, $F \supseteq K_H$ a number field, and $E/F$ a non-CM elliptic curve. Then $j(E) \in j_H(Y_H(F))$ if and only if $\rho_E(G_F)$ is conjugate in $\GL_2(\Zhat)$ to a subgroup of $\widetilde{H} = \langle H,-I\rangle$.
\end{lemma}

\begin{proof}
By definition of the coarse moduli space $Y_H$~\cite[\S2.3]{RSZB22}, $j(E) \in j_H(Y_H(F))$ if and only if some $\Fbar$-twist $E'/F$ of~$E$ has $\rho_{E'}(G_F)$ conjugate into~$H$. Since $E$ is non-CM, $\Aut_{\Fbar}(E) = \{\pm 1\}$, so every $\Fbar$-twist is a quadratic twist $E^{(\chi)}$ with $\rho_{E^{(\chi)}} = \chi\cdot\rho_E$ ($\chi : G_F \to \{\pm 1\}$). Thus $\rho_{E^{(\chi)}}(G_F) \le gHg^{-1}$ implies $\rho_E(G_F) \le g\widetilde{H}g^{-1}$; conversely, if $\rho_E(G_F) \le g\widetilde{H}g^{-1}$, either $-I \in H$ (taking $E' = E$) or $\widetilde{H} = H \times \{\pm I\}$, in which case projecting $g^{-1}\rho_E(\cdot)g$ onto $\{\pm I\}$ yields $\chi$ with $\rho_{E^{(\chi)}}(G_F) \le gHg^{-1}$.
\end{proof}

\subsection{Uniform \texorpdfstring{$\SL_2$}{SL\_2}-level control, gonality decidability, and Theorem~4A}\label{subsec:thm4A}

Bounded index in $\GL_2(\Zhat)$ does not bound the $\GL_2$-level (e.g., Serre-curve subgroups $H_{\mathrm{Serre},p}$ have index~$2$ and level $2p \to \infty$). By contrast, intersecting with $\SL_2(\Zhat)$ yields an explicit uniform level bound.

\begin{lemma}[Uniform Effective Level Bound for Bounded-Index Subgroups of $\SL_2(\Zhat)$]\label{lem:sl2-level}
Let $M \ge 1$ be an integer, and define
\[
N_{\mathrm{SL}}(M) := 2^{3 + v_2(M!)} \cdot 3^{2 + v_3(M!)} \cdot \prod_{\substack{5 \le \ell \le \max(M,11) \\ \ell \text{ prime}}} \ell^{1 + v_\ell(M!)}.
\]
Then every open subgroup $S \le \SL_2(\Zhat)$ of index $[\SL_2(\Zhat):S] \le M$ contains $\Gamma(N_{\mathrm{SL}}(M)) := \ker(\SL_2(\Zhat) \to \SL_2(\Z/N_{\mathrm{SL}}(M)\Z))$. In particular, the set $\mathcal{S}_{\mathrm{SL}}(M)$ of all open subgroups of $\SL_2(\Zhat)$ of index $\le M$ is finite and explicitly enumerable.
\end{lemma}

\begin{proof}
Let $K := \bigcap_{g \in \SL_2(\Zhat)} gSg^{-1}$ be the normal core of~$S$; then $Q := \SL_2(\Zhat)/K \hookrightarrow \mathfrak{S}_M$, so $|Q| \mid M!$ and $g^{M!} \in K \le S$ for every $g \in \SL_2(\Zhat)$.
\begin{enumerate}
\item \emph{Primes $\ell > \max(M,11)$.} Put $K_\ell := K \cap \SL_2(\Z_\ell) \trianglelefteq \SL_2(\Z_\ell)$ and let $\overline{K}_\ell$ be its image in $\SL_2(\F_\ell)$. Because $\SL_2(\F_\ell)/\overline{K}_\ell$ is a quotient of $\SL_2(\Z_\ell)/K_\ell \le Q \hookrightarrow \mathfrak{S}_M$, its order divides $|Q| \mid M!$, and since $\ell > M$ implies $\ell \nmid M!$, the non-abelian simple group $\PSL_2(\F_\ell)$ (whose order is divisible by~$\ell$) cannot appear as a quotient of $\SL_2(\F_\ell)/\overline{K}_\ell$. Since $\SL_2(\F_\ell)$ is perfect for $\ell \ge 5$, its only quotient of order coprime to~$\ell$ is trivial; hence $\overline{K}_\ell = \SL_2(\F_\ell)$. By Serre's lemma~\cite[IV-23, Lemma~3]{Ser68}, $K_\ell = \SL_2(\Z_\ell)$.
\item \emph{Primes $\ell \le \max(M,11)$.} Set $a_2 := 3$, $a_3 := 2$, $a_\ell := 1$ ($\ell \ge 5$), and $e_\ell := a_\ell + v_\ell(M!)$. Because $a_\ell > \frac{1}{\ell-1}$ in every case, the $\ell$-adic matrix logarithm and exponential converge and give mutually inverse bijections $\Gamma_{\mathrm{SL}}(\ell^{a_\ell}) \leftrightarrow \ell^{a_\ell}\mathfrak{sl}_2(\Z_\ell)$ (as $v_\ell(\ell^{a_\ell n}/n!) \ge a_\ell + (n-1)(a_\ell - \frac{1}{\ell-1}) \to \infty$). Writing $M! = \ell^r u$ with $r = v_\ell(M!)$ and $\ell \nmid u$, for any $y \in \Gamma_{\mathrm{SL}}(\ell^{e_\ell})$ we have $Y := \log(y) \in \ell^{a_\ell+r}\mathfrak{sl}_2(\Z_\ell)$, so $x_0 := \exp(\ell^{-r}Y) \in \Gamma_{\mathrm{SL}}(\ell^{a_\ell})$ satisfies $x_0^{\ell^r} = y$. Since $\Gamma_{\mathrm{SL}}(\ell^{a_\ell})$ is pro-$\ell$ and $\gcd(u,\ell) = 1$, there exists $x \in \Gamma_{\mathrm{SL}}(\ell^{a_\ell})$ with $x^u = x_0$, giving $y = x^{M!} \in K_\ell$.
\end{enumerate}
Combining~(1) and~(2) gives $\Gamma(N_{\mathrm{SL}}(M)) \subseteq K \le S$.
\end{proof}

\begin{lemma}[Algorithmic Decidability of Complex Gonality of Curves Over Number Fields]\label{lem:gonality}
Given an explicit smooth projective geometrically integral curve~$X$ of genus $g \ge 0$ defined over a number field~$L$ and an integer $k \ge 1$, there is a terminating algorithm deciding whether $\gon_{\C}(X) \le k$.
\end{lemma}

\begin{proof}
By Lefschetz's principle, $\gon_{\C}(X) = \gon_{\Qbar}(X)$. If $g = 0$ then $\gon_{\C}(X) = 1$; if $g = 1$ then $\gon_{\C}(X) = 2$; if $k \ge \lfloor (g+3)/2\rfloor$ then $\gon_{\C}(X) \le k$ always holds by the Brill--Noether theorem~\cite{KL72}. Assume $g \ge 2$ and $2 \le k < \lfloor (g+3)/2\rfloor$ (for $k=1$, $\gon_{\C}(X) > 1$). Compute an explicit $L$-basis of $H^0(X,\Omega^1_{X/L})$ and the image $Y \subset \PP^{g-1}_L$ of the canonical morphism $\kappa : X \to \PP^{g-1}_L$ via Gr\"obner elimination; $X$ is hyperelliptic ($\gon_{\C}(X) = 2$) if and only if $\deg Y = g-1$. If $X$ is non-hyperelliptic, $\kappa : X \hookrightarrow \PP^{g-1}_L$ is a closed immersion, and by Riemann--Roch an effective degree-$k$ divisor $D \in \Hilb^k(X)(\Qbar) \cong \Sym^k(X)(\Qbar)$ satisfies $h^0(X_{\Qbar},\OO(D)) \ge 2 \iff \dim\langle\kappa(D)\rangle \le k-2$, which is cut out by the vanishing of all $k \times k$ minors of the evaluation morphism of locally free sheaves on $\Hilb^k(X)$:
\[
H^0(X,\Omega^1_{X/L}) \otimes_L \OO_{\Hilb^k(X)} \longrightarrow (\mathrm{pr}_2)_*\!\bigl(\mathrm{pr}_1^*\Omega^1_{X/L} \otimes_{\OO_{X\times_L \Hilb^k(X)}} \OO_{\mathcal{Z}_k}\bigr),
\]
where $\mathcal{Z}_k \subset X \times_L \Hilb^k(X)$ is the universal length-$k$ subscheme (flat and finite of rank~$k$ over $\Hilb^k(X)$). This defines a closed subscheme $W^1_k(X) \subset \Hilb^k(X)$ over~$L$ whose $\Qbar$-points are precisely the degree-$k$ divisors~$D$ where the evaluation map fails to be surjective (equivalently, $h^0(X_{\Qbar},\OO(D)) \ge 2$, including on nonreduced divisors), so $\gon_{\Qbar}(X) \le k \iff W^1_k(X)(\Qbar) \neq \emptyset$.

To obtain an explicit finite affine open cover on which $W^1_k(X)$ is cut out by explicitly computable equations (noting that the rank-$k$ tautological bundle on $\Sym^k(U_j)$ need not be globally free even when $\Omega^1_{X/L}|_{U_j}$ is trivial), choose $k(g-1)+1$ hyperplanes $H_1,\dots,H_{k(g-1)+1} \subset \PP^{g-1}_L$ in general position (so no point of $\kappa(X)$ lies on more than $g-1$ of them); then every effective degree-$k$ divisor~$D$ on $X_{\Qbar}$ is supported inside at least one affine open curve $U_j := X \setminus H_j$, so the affine open charts $\Sym^k(U_j) = \Spec(A_j)$ ($1 \le j \le k(g-1)+1$, presented explicitly in elementary symmetric / Chow coordinates) cover $\Hilb^k(X)$. On each chart $\Spec(A_j)$, $\Omega^1_{X/L}|_{U_j}$ is trivialized by a nonvanishing regular differential (namely, the canonical differential whose zero divisor is $H_j \cap \kappa(X)$), the restriction $M_j$ of $(\mathrm{pr}_2)_*(\mathrm{pr}_1^*\Omega^1_{X/L} \otimes \OO_{\mathcal{Z}_k})$ is an explicitly finitely presented $A_j$-module (presented via the finite flat map $U_j \times \Sym^{k-1}(U_j) \to \Sym^k(U_j)$ cutting out $\mathcal{Z}_k|_{U_j}$), and hence the evaluation cokernel $C_j := \coker(H^0(X,\Omega^1_{X/L}) \otimes_L A_j \to M_j)$ admits an explicit finite presentation $A_j^r \to A_j^s \to C_j \to 0$ computable via Gr\"obner syzygies over~$A_j$. By Fitting-ideal theory~\cite[Tag~\texttt{07Z6}]{Sta26}, the support of $C_j$ on $\Spec(A_j)$---i.e., $W^1_k(X) \cap \Spec(A_j)$---is cut out set-theoretically by the zeroth Fitting ideal $\Fitt_0(C_j) \subset A_j$ (generated by the $s \times s$ minors of the presentation matrix, independent of the chosen presentation and requiring no global freeness of~$M_j$). Testing $W^1_k(X)(\Qbar) \neq \emptyset$ on each chart $\Spec(A_j)$ is therefore decided in finite time by Buchberger's algorithm via Hilbert's Nullstellensatz ($1 \notin \Fitt_0(C_j)$).
\end{proof}

Combining Lemmas~\ref{lem:moduli-twist}, \ref{lem:sl2-level}, and~\ref{lem:gonality} with Theorems~0 and~1 yields uniform index elimination and a terminating enumeration of all high-gonality sporadic non-CM $j$-invariants across the entire modular tower.

\begin{thmfourA}[Effective Elimination and Algorithmic Enumeration of Sporadic Non-CM Modular Points]\label{thm:4A}
Let $d \ge 1$, and let $B_{\mathrm{SL}}(d)$, $B_{\mathrm{eff}}(d) = d\,B_{\mathrm{SL}}(d)$, $P_0(d)$, $k_{\mathrm{eff}}(\ell,d)$, and $M_{\mathrm{SL}}(d)$ be the explicitly computable invariants of Theorem~1.
\begin{enumerate}
\item \textup{(Effective Uniform Index Elimination Across All Congruence Modular Curves.)} Let $H \le \GL_2(\Zhat)$ be any open subgroup and $\widetilde{H} := \langle H,-I\rangle$. Suppose any of the following holds:
\begin{enumerate}
\item $[\SL_2(\Zhat) : \widetilde{H} \cap \SL_2(\Zhat)] > B_{\mathrm{SL}}(d)$ \textup{(}in particular, $[\SL_2(\Zhat) : H \cap \SL_2(\Zhat)] > 2B_{\mathrm{SL}}(d)$\textup{)};
\item $[\Zhat^\times : \det(H)] > d$; or
\item $[\GL_2(\Zhat) : H] > 2B_{\mathrm{eff}}(d)$ \textup{(}sharpened to $B_{\mathrm{SL}}(d)$ when $\det(H) = \Zhat^\times, -I \in H$, and $2B_{\mathrm{SL}}(d)$ when $\det(H) = \Zhat^\times, -I \notin H$\textup{)}.
\end{enumerate}
Then $Y_H$ contains no non-CM closed point~$P$ with $[k(P):\Q] \le d$.
\item \textup{(Uniform Effective Height Bound and Algorithmic Enumeration of All High-Gonality Sporadic Non-CM Points.)} Set $M_0 := N_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ \textup{(}Lemma~\ref{lem:sl2-level}\textup{)} and $M_1 := \operatorname{lcm}(M_0,M_{\mathrm{SL}}(d)) \ge 144$ \textup{(}note $\prod_{\ell \le P_0(d)} \ell^{k_{\mathrm{eff}}(\ell,d)} \mid M_{\mathrm{SL}}(d) \mid M_1$\textup{)}. For any open $H \le \GL_2(\Zhat)$, define its unentangled level-$M_1$ $\SL_2$-hull
\[
\Gamma_H^+ := \pi_{M_1}^{-1}\bigl(\pi_{M_1}(\widetilde{H}) \cap \SL_2(\Z/M_1\Z)\bigr) \cap \SL_2(\Zhat).
\]
Note that $\Gamma_H^+ = \Gamma_H = \widetilde{H} \cap \SL_2(\Zhat)$ automatically for every open subgroup~$H$ of $\GL_2$-level dividing~$M_1$. In particular, this equality holds for every prime-power subgroup $H \le \GL_2(\Z_\ell)$ \textup{(}all primes~$\ell$ and all levels~$\ell^k$\textup{)}, every classical modular curve $X_0(N), X_1(N), X(N)$, and every prime-power or product-of-prime-power Cartan-normalizer curve $X_{\mathrm{ns}}^+(N), X_{\mathrm{sp}}^+(N)$ \textup{(}defined locally at each prime power $\ell^e \parallel N$ as the inverse image of the normalizer of a non-split or split Cartan subgroup of $\GL_2(\Z/\ell^e\Z)$\textup{)} of arbitrary level $N \ge 1$ admitting a non-CM point of degree $\le d$. Let $\mathcal{J}_{\mathrm{sp}}(d)$ be the set of all non-CM $j_0 \in \Qbar$ for which there exist an open subgroup $H \le \GL_2(\Zhat)$ with $\gon_{\C}(X(\Gamma_H^+)) > 2d$ \textup{(}automatic whenever $[\SL_2(\Zhat) : \Gamma_H^+] > \frac{65536}{325}d$\textup{)} and a closed point $P \in Y_H$ with $[k(P):\Q] \le d$ and $j_H(P) = j_0$. Then:
\begin{enumerate}
\item $\mathcal{J}_{\mathrm{sp}}(d)$ is finite, and there is an explicitly computable $H_{\mathrm{sp}}(d) > 0$ \textup{(}independent of~$H$, $\lev(H)$, and $\Delta_{k(P)}$\textup{)} such that $\habs(j_0) \le H_{\mathrm{sp}}(d)$ for every $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$.
\item There is a finite terminating algorithm taking $d \ge 1$ and outputting the exact set $\mathcal{J}_{\mathrm{sp}}(d)$ \textup{(}as minimal polynomials in $\Z[T]$\textup{)} together with, for each $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$, the exact list of minimal subgroups $\Gamma \in \mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ with $\gon_{\C}(X(\Gamma)) > 2d$ realized as $\Gamma_H^+$ by~$j_0$ over degree-$\le d$ fields.
\end{enumerate}
\end{enumerate}
\end{thmfourA}

\begin{proof}
\emph{Part~(1).} If $P \in Y_H$ is non-CM with $F := k(P)$ and $[F:\Q] \le d$, then $K_H \subseteq F$ gives $[\Zhat^\times : \det(H)] = [K_H:\Q] \le d$, ruling out~(b). Choosing $E/F$ with $j(E) = j_H(P)$, Lemma~\ref{lem:moduli-twist} and Theorem~1(1) give $[\SL_2(\Zhat) : \widetilde{H}\cap\SL_2(\Zhat)] \le [\SL_2(\Zhat) : S_E(F)] \le B_{\mathrm{SL}}(d)$, ruling out~(a). Since $[\widetilde{H}:H] \in \{1,2\}$,
\begin{align*}
[\GL_2(\Zhat):H] &= [\SL_2(\Zhat):H\cap\SL_2(\Zhat)]\cdot[\Zhat^\times:\det(H)] \\
&\le [\widetilde{H}:H]\cdot[\Zhat^\times:\det(H)]\cdot B_{\mathrm{SL}}(d) \le 2d\,B_{\mathrm{SL}}(d) = 2B_{\mathrm{eff}}(d),
\end{align*}
sharpening to $B_{\mathrm{SL}}(d)$ or $2B_{\mathrm{SL}}(d)$ when $\det(H) = \Zhat^\times$, ruling out~(c).

\emph{Verification of $\Gamma_H^+ = \Gamma_H$ for prime-power and classical curves admitting a non-CM degree-$\le d$ point.}
\begin{itemize}
\item \emph{Prime-power subgroups.} If an open subgroup $H \le \GL_2(\Zhat)$ of $\ell$-power level admits a non-CM degree-$\le d$ point $E/F$, then for $\ell \le P_0(d)$ Theorem~1(2) and normality of $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)})$ give $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) \subseteq \rho_{E,\ell^\infty}(G_F) \subseteq \pi_\ell(\widetilde{H})$, so $\lev(\widetilde{H}) \mid \ell^{k_{\mathrm{eff}}(\ell,d)} \mid M_1$ and $\Gamma_H^+ = \Gamma_H$; for $\ell > P_0(d)$, Theorem~1(2) gives $\SL_2(\Z_\ell) \subseteq \pi_\ell(\widetilde{H})$, so $\Gamma_H^+ = \Gamma_H = \SL_2(\Zhat)$ (even if~$H$ has nontrivial determinant index at~$\ell$).
\item \emph{Classical modular curves $X_0(N), X_1(N), X(N)$.} For composite~$N$, adjoining the single global sign $-I$ to the subgroup of $X_1(N)$ or $X(N)$ can be strictly smaller than the product of sign-enlarged local factors (for instance, at $N=15$, $(I \bmod 3, -I \bmod 5)$ acts with opposite signs at $3$ and $5$ and lies in neither $\Gamma_1(15)$ nor $-\Gamma_1(15)$). Instead, even after global sign enlargement $\widetilde{H} = \langle H,-I\rangle$, any non-CM degree-$\le d$ point $E/F$ on $X_0(N)$, $X_1(N)$, or $X(N)$ still carries a $G_F$-stable cyclic subgroup of order~$N$ in $E[N]$ (the marked cyclic subgroup on $X_0(N)$, the subgroup $\langle P\rangle$ on $X_1(N)$, or $\langle P_1\rangle$ on $X(N)$), so Theorem~2(1) directly forces $N \mid \prod_{\ell \le P_0(d)} \ell^{k_{\mathrm{eff}}(\ell,d)} \mid M_1$. Since the actual global subgroup $\widetilde{H}$ is already defined modulo $N \mid M_1$, we obtain $\Gamma_H^+ = \Gamma_H$ immediately.
\item \emph{Product-defined Cartan normalizer curves $X_{\mathrm{ns}}^+(N), X_{\mathrm{sp}}^+(N)$.} By definition, each local factor at $\ell^e \parallel N$ is the normalizer of a Cartan subgroup in $\GL_2(\Z/\ell^e\Z)$ and already contains $-I_\ell$, so $\widetilde{H} = H = \prod_\ell H_\ell$ genuinely splits as a direct product of local factors (note that at small primes such as $\ell=2$ for $X_{\mathrm{ns}}^+(2)$, $H_2 = \GL_2(\Z_2)$, so the displayed parameter~$N$ need not be the exact geometric level). Admitting a non-CM degree-$\le d$ point forces every local factor $H_\ell$ to satisfy $\Gamma_{\mathrm{GL}}(\ell^{k_{\mathrm{eff}}(\ell,d)}) \subseteq H_\ell$ for $\ell \le P_0(d)$ and $\SL_2(\Z_\ell) \subseteq H_\ell$ for $\ell > P_0(d)$ by Theorem~1(2), whence $\Gamma_H^+ = \Gamma_H$ without bounding determinant-only conductors.
\end{itemize}

\emph{Part~(2)(a).} Let $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$ be witnessed by~$H$ with $\gon_{\C}(X(\Gamma_H^+)) > 2d$ and $P \in Y_H(F)$ ($[F:\Q] \le d$). By Part~(1) and Lemma~\ref{lem:sl2-level}, $\Gamma_H^+ \in \mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ contains $-I$ and $\Gamma(M_0) \supseteq \Gamma(M_1)$. Put $L_1 := \Q(\zeta_{M_1})$, pick $E/F$ with $j(E) = j_0$, and pass to $F' := F\cdot L_1$ ($[F':L_1] \le [F:\Q] \le d$). Since $\zeta_{M_1} \in F'$, $\det(\rho_{E,M_1}(G_{F'})) = \{1\}$, so by Lemma~\ref{lem:moduli-twist},
\[
\rho_{E,M_1}(G_{F'}) \le \pi_{M_1}(g\widetilde{H}g^{-1}) \cap \SL_2(\Z/M_1\Z) = \pi_{M_1}(g)(\Gamma_H^+ \bmod M_1)\pi_{M_1}(g)^{-1}.
\]
Thus $H' := \Gamma_H^+ \bmod M_1 \le \GL_2(\Z/M_1\Z)$ has $K_{H'} = L_1$, $X_{H',L_1} = X_{H'}$ has $\gon_{\C}(X_{H'}) = \gon_{\C}(X(\Gamma_H^+)) > 2d$, and $E/F'$ defines a non-cuspidal point $Q \in Y_{H'}(F')$ of relative degree $[L_1(Q):L_1] \le [F':L_1] \le d$ over~$L_1$ with $j(Q) = j_0$---with zero assumption that $K_H \subseteq L_1$. Applying the relative-degree form of Theorem~0 over~$L_1$ yields $\habs(j_0) \le H_{\mathrm{mod}}(M_1,H',d)$. Setting
\[
H_{\mathrm{sp}}(d) := \max\bigl\{H_{\mathrm{mod}}(M_1,\Gamma\bmod M_1,d) : \Gamma \in \mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d)),\; -I \in \Gamma,\; \gon_{\C}(X(\Gamma)) > 2d\bigr\}
\]
proves $\habs(j_0) \le H_{\mathrm{sp}}(d)$ and finiteness of $\mathcal{J}_{\mathrm{sp}}(d)$ by Northcott's theorem.

\emph{Part~(2)(b) (Terminating Algorithm).} On input $d \ge 1$:
\begin{enumerate}
\item Compute $B_{\mathrm{SL}}(d)$, $M_{\mathrm{SL}}(d)$ (Theorem~1), $M_0 := N_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ (Lemma~\ref{lem:sl2-level}), and $M_1 := \operatorname{lcm}(M_0,M_{\mathrm{SL}}(d))$. Enumerate all subgroups $\overline{\Gamma} \le \SL_2(\Z/M_0\Z)$ of index $\le B_{\mathrm{SL}}(d)$ containing $-I$ (giving $\mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ with $-I \in \Gamma$). For each~$\Gamma$, first compute its exact genus $g(X(\Gamma))$ explicitly from the coset action of $\SL_2(\Z/M_0\Z)$ on $\SL_2(\Z/M_0\Z)/\overline{\Gamma}$ (counting $\nu_2,\nu_3,c_\infty$ from the cycle decompositions of $S$, $ST$, and~$T$~\cite[Theorem~3.1.1]{DS05}): discard all~$\Gamma$ with $g(X(\Gamma)) \le 1$ (since $\gon_{\C} \le 2 \le 2d$ automatically). For each remaining~$\Gamma$ (which now satisfies $g(X(\Gamma)) \ge 2$), build the explicit projective model $X_{\Gamma\bmod M_1,L_1}$ via Proposition~\ref{prop:quadric} and filter via Lemma~\ref{lem:gonality} to obtain the exact finite subset $\mathcal{S}_{\mathrm{SL}}^{>2d}(d) := \{\Gamma \in \mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d)) : -I \in \Gamma,\, \gon_{\C}(X(\Gamma)) > 2d\}$.
\item Compute $H_{\mathrm{sp}}(d)$ and choose a computable integer upper bound $\widetilde{H}_{\mathrm{sp}}(d) \in \Z_{\ge 1}$ exceeding $H_{\mathrm{sp}}(d)$ by at least~$1$ (as in Proposition~\ref{prop:small-prime}). Enumerate all irreducible primitive $P(T) \in \Z[T]$ of degree $e \le d$ in the explicit finite integer box $|a_k| \le 2^d \exp(d\widetilde{H}_{\mathrm{sp}}(d))$, and discard $0,1728$ and all CM $j$-invariants via the finite Hilbert class polynomial list of Lemma~\ref{lem:cm-disc}. Every genuine $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$ lies in this finite candidate superset by Part~(2)(a).
\item For each surviving non-CM candidate $j_0$ ($F_0 := \Q(j_0)$, $d_0 := [F_0:\Q] \le d$), construct $E_0/F_0$ with $j(E_0) = j_0$, compute the finite splitting field $K_1 := F_0(E_0[M_1])$ from the full two-coordinate $(x,y)$ torsion scheme of $E_0[M_1]$ over~$F_0$ (not the $x$-division polynomial alone, since $-I$ fixes $x$-coordinates), fix an explicit $\Z/M_1\Z$-basis of $E_0[M_1]$, and compute the matrix Galois image $\rho_{E_0,M_1} : G_0 := \Gal(K_1/F_0) \hookrightarrow \GL_2(\Z/M_1\Z)$. We claim $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$ if and only if there exists $G_1 \le G_0$ of index $[G_0:G_1] \le \lfloor d/d_0\rfloor$ such that $\overline{\Gamma}(G_1) := \langle \rho_{E_0,M_1}(G_1),-I\rangle \cap \SL_2(\Z/M_1\Z)$ is conjugate in $\GL_2(\Z/M_1\Z)$ into $\Gamma \bmod M_1$ for some $\Gamma \in \mathcal{S}_{\mathrm{SL}}^{>2d}(d)$:
\begin{itemize}
\item ($\Rightarrow$) If $P \in Y_H(F)$ witnesses $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$, let $F_1 := F \cap K_1$ and $G_1 := \Gal(K_1/F_1) \le G_0$ ($[G_0:G_1] \le \lfloor d/d_0\rfloor$). Any curve $E/F$ with $j(E) = j_0$ is a quadratic twist of $E_0/F$ (as $j_0 \notin \{0,1728\}$), so $\langle\rho_{E_0,M_1}(G_1),-I\rangle = \langle\rho_{E,M_1}(G_F),-I\rangle \le \pi_{M_1}(g\widetilde{H}g^{-1})$; intersecting with $\SL_2(\Z/M_1\Z)$ lands inside $\pi_{M_1}(g)(\Gamma_H^+ \bmod M_1)\pi_{M_1}(g)^{-1}$.
\item ($\Leftarrow$) Conversely, if $\overline{g} \in \GL_2(\Z/M_1\Z)$ satisfies $\overline{g}\,\overline{\Gamma}(G_1)\,\overline{g}^{-1} \le \Gamma \bmod M_1$, set $F_1 := K_1^{G_1}$ ($[F_1:\Q] \le d$) and $H_1 := \pi_{M_1}^{-1}(\overline{g}\langle\rho_{E_0,M_1}(G_1),-I\rangle\overline{g}^{-1})$. Then $\det(H_1) \supseteq \chi_{\mathrm{cyc}}(G_{F_1})$ implies $K_{H_1} \subseteq F_1$, so Lemma~\ref{lem:moduli-twist} gives $P_1 \in Y_{H_1}(F_1)$ with $j_{H_1}(P_1) = j_0$. Furthermore, $\Gamma_{H_1}^+ = \Gamma_{H_1} \le \Gamma$ belongs to $\mathcal{S}_{\mathrm{SL}}(B_{\mathrm{SL}}(d))$ (by Part~(1)(a)), and Poonen's gonality monotonicity lemma~\cite[Proposition~A.1]{Poo07} gives $\gon_{\C}(X(\Gamma_{H_1}^+)) \ge \gon_{\C}(X(\Gamma)) > 2d$, proving $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$ (and automatically forcing $\habs(j_0) \le H_{\mathrm{sp}}(d)$ even though the candidate box used $\widetilde{H}_{\mathrm{sp}}(d)$).
\end{itemize}
Finally, to output the exact list of minimal realized subgroups $\Gamma \in \mathcal{S}_{\mathrm{SL}}^{>2d}(d)$ for each $j_0 \in \mathcal{J}_{\mathrm{sp}}(d)$, note that by~($\Rightarrow$) every realized $\Gamma_H^+ \in \mathcal{S}_{\mathrm{SL}}^{>2d}(d)$ contains some $\Gamma(G_1,\overline{g}) := \pi_{M_1}^{-1}(\overline{g}\,\overline{\Gamma}(G_1)\,\overline{g}^{-1}) \cap \SL_2(\Zhat)$ (which is itself realized by~($\Leftarrow$) and lies in $\mathcal{S}_{\mathrm{SL}}^{>2d}(d)$), so every minimal realized subgroup equals such a $\Gamma(G_1,\overline{g})$. Collecting all $\Gamma(G_1,\overline{g}) \in \mathcal{S}_{\mathrm{SL}}^{>2d}(d)$ across all admissible $G_1 \le G_0$ ($[G_0:G_1] \le \lfloor d/d_0\rfloor$) and $\overline{g} \in \GL_2(\Z/M_1\Z)$ and discarding non-minimal elements under subgroup inclusion yields the exact list. \qedhere
\end{enumerate}
\end{proof}

\begin{remark}[Sharpness: Explicit $X_0(25)$ Kronecker--Weber Cyclotomic-Entanglement Counterexample]\label{rem:x025}
The unentangled hull $\Gamma_H^+$ in Theorem~4A(2) cannot be dropped: at $d=1$, $X_0(25) \cong \PP^1_{\Q}$ has infinitely many non-CM $E/\Q$ of unbounded height. For each such~$E$, its $25$-isogeny character $\chi_E : G_\Q \to (\Z/25\Z)^\times/\{\pm 1\} \cong C_{10}$ factors by Kronecker--Weber as $\chi_E = \psi_E \circ \chi_{\mathrm{cyc}}$ for a homomorphism $\psi_E : \Zhat^\times \to (\Z/25\Z)^\times/\{\pm 1\}$ of conductor~$f_E$. Moreover, the conductors $f_E$ are unbounded as $E$ varies over $Y_0(25)(\Q)$: for any fixed conductor~$f$, there are only finitely many homomorphisms $\psi : (\Z/f\Z)^\times \to C_{10}$, and for each~$\psi$ the twisted modular curve $X_{H_\psi}/\Q$ (where $H_\psi := \{g = \bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr) \in \GL_2(\Zhat) : 25 \mid c,\, a \equiv \pm\psi(\det g) \pmod{25}\}$) is a twist of $X_1(25)$ of genus $12 \ge 2$, which has only finitely many $\Q$-points by Faltings's theorem. Each subgroup $H_E := H_{\psi_E}$ satisfies $-I \in H_E$, $\det(H_E) = \Zhat^\times$ ($K_{H_E} = \Q$), and $H_E \cap \SL_2(\Zhat) = \pm\Gamma_1(25)$ (index~$300$, genus~$12$, $\gon_{\C}(X_{H_E}) \ge \frac{975}{4096\cdot 24}\cdot 300 > 2.97$, forcing $\gon_{\C} \ge 3 > 2d$), yet $E \in Y_{H_E}(\Q)$ has unbounded height.

Passing to the unentangled level-$M_1$ hull $\Gamma_{H_E}^+$ resolves this cleanly. With $U := \ker(\Zhat^\times \to (\Z/M_1\Z)^\times)$, the allowed upper-left entries modulo $\{\pm 1\}$ in $\Gamma_{H_E}^+ \le \Gamma_0(25)$ are precisely the subgroup $\psi_E(U) \le C_{10}$, so $\Gamma_{H_E}^+$ strictly enlarges $\pm\Gamma_1(25)$ whenever $f_E \nmid M_1$. In particular, $\Gamma_{H_E}^+$ equals $\Gamma_0(25)$ (of gonality~$1$) whenever $\psi_E(U) = C_{10}$, for instance whenever a prime $q \nmid M_1$ divides $f_E$ with ramification order~$10$. (Note that $f_E \nmid M_1$ alone only guarantees $\psi_E(U) \neq \{1\}$, as the intermediate index-$2$ cover of $X_0(25)$ imposing $a \equiv \pm 1 \pmod 5$ still has genus~$0$ and infinitely many non-CM $\Q$-points with unbounded conductors.)
\end{remark}

\subsection{Polynomial-in-level, polylogarithmic-in-degree effective heights on \texorpdfstring{$X_0(N)$}{X\_0(N)} and \texorpdfstring{$X_1(N)$}{X\_1(N)} (Theorem~4B)}\label{subsec:thm4B}

We now combine Prior Theorem~C with self-contained plane models over~$\Z$ to obtain explicit polynomial-in-level, polylogarithmic-in-degree effective heights with no Runge hypothesis. Specifically, Appendix~\ref{app:heights} establishes polynomial-degree, polynomial-height models for $X_0(N)$ via the classical modular polynomial $\Phi_N$ (Proposition~\ref{prop:phiN}) and for $X_1(N)$ via the Tate normal form $F_N(b,c) = 0$ (Proposition~\ref{prop:tate-model}). For $\Phi_N$, Breuer--Gij\'on G\'omez--Pazuki~\cite[Theorem~1.1]{BGGP25} independently proved the sharper explicit bound $h(\Phi_N) \le 6\psi(N)(\log N - 2\lambda_N + 9.5387)$.

Let $\mathcal{E}_0 := \{1,\dots,10,12,13,16,18,25\} \cup \{11,14,15,17,19,20,21,24,27,32,36,49\}$ denote the exact $27$-element set of levels with $g(X_0(N)) \le 1$~\cite[Theorem~3.1.1 and \S3.8]{DS05} (for $X_1(N)$, $g = 0$ for $\{1,\dots,10,12\}$ and $g = 1$ for $\{11,14,15\}$).

\begin{thmfourB}[Explicit Polynomial-in-$N$, Polylogarithmic-in-${[K:\Q]}$ Effective Heights on $X_0(N)$ and $X_1(N)$]\label{thm:4B}
Let $K$ be any number field, $S$ any finite set of finite places of~$K$, and $\fieldTerm(K) := \frac{\log|\Delta_K|}{[K:\Q]} + \bigl(1 + \log[K:\Q]\bigr)^{2^{55}}$.
\begin{enumerate}
\item \textup{(All $K$-Rational Points on $X_0(N)$ for $g(X_0(N)) \ge 2$.)} For every $N \notin \mathcal{E}_0$ and every $(E \to E') \in Y_0(N)(K)$ \textup{(}more generally every $(x,y) \in K^2$ with $\Phi_N(x,y) = 0$\textup{)},
\[
\max\bigl(\habs(j(E)),\, \habs(j(E'))\bigr) \le \bigl(2\psi(N)\bigr)^{2^{420}}\bigl(100 N^2 + \fieldTerm(K)\bigr).
\]
\item \textup{(All $S$-Integral Points on $X_0(N)$ for Sharp Optimal Threshold $N \notin \{1,2,3,5,7,13\}$.)} For every $N \ge 4$ with $N \notin \{5,7,13\}$ and every $(E \to E') \in Y_0(N)(K)$ with $j(E) \in \OO_{K,S}$ \textup{(}equivalently potentially good reduction outside~$S$, or $(j(E),j(E')) \in \OO_{K,S}^2$\textup{)},
\[
\max\bigl(\habs(j(E)),\, \habs(j(E'))\bigr) \le \bigl(2\psi(N)\bigr)^{2^{420}}\!\left(100 N^2 + \frac{1}{[K:\Q]}\sum_{v\in S} \log N_{K/\Q}(v) + \fieldTerm(K)\right).
\]
\item \textup{(All $K$-Rational Points on $X_1(N)$ for $g(X_1(N)) \ge 2$.)} For every $N \ge 13$ with $N \notin \{14,15\}$ and every $(E,P) \in Y_1(N)(K)$ with Tate parameters $(b,c) \in K^2$,
\begin{align*}
\max\bigl(\habs(b),\,\habs(c)\bigr) &\le N^{2^{421}}\bigl((3N^2)\log 2 + \fieldTerm(K)\bigr), \\
\habs(j(E)) &\le 24\max\bigl(\habs(b),\,\habs(c)\bigr) + 15.
\end{align*}
\item \textup{(All Tate-$S$-Integral Points on $X_1(N)$ for $g(X_1(N)) \ge 1$.)} For every $N \ge 11$ with $N \neq 12$ and every $(E,P) \in Y_1(N)(K)$ with $(b,c) \in \OO_{K,S}^2$,
\[
\max\bigl(\habs(b),\,\habs(c)\bigr) \le N^{2^{421}}\!\left((3N^2)\log 2 + \frac{1}{[K:\Q]}\sum_{v\in S} \log N_{K/\Q}(v) + \fieldTerm(K)\right),
\]
with $\habs(j(E)) \le 24\max(\habs(b),\habs(c)) + 15$.
\end{enumerate}
\end{thmfourB}

\begin{figure}[t]
\centering
\begin{tikzpicture}[xscale=1.28, yscale=0.88, every node/.style={font=\small}]
  \definecolor{hRed}{RGB}{185,45,45}
  \definecolor{hRedFill}{RGB}{246,216,216}
  \definecolor{hGreen}{RGB}{16,122,68}
  \definecolor{hPaleGreen}{RGB}{216,242,226}
  \definecolor{hTeal}{RGB}{170,218,214}
  \definecolor{hInk}{RGB}{55,65,81}

  \fill[hRedFill!75] (0,0) -- (1.0,0) -- (0,2.0) -- cycle;
  \fill[pattern=north west lines, pattern color=hRed!42] (0,0) -- (1.0,0) -- (0,2.0) -- cycle;
  \fill[hPaleGreen!75] (0,2.0) -- (1.0,0) -- (1.5,0) -- (1.5,6.65) -- (0,6.65) -- cycle;
  \fill[hTeal!85] (1.5,0) rectangle (7.8,6.65);

  \draw[hInk!18, very thin] (0,0) grid[step=1] (7.8,6.65);

  \draw[hRed, line width=1.6pt, dashed] (0,2.0) -- (1.0,0);
  \draw[hGreen, line width=1.5pt, densely dashed] (1.5,0) -- (1.5,6.65);

  \draw[hRed, line width=1.2pt, fill=white] (0,1) circle (3.3pt);
  \node[anchor=west, font=\scriptsize\bfseries, text=hRed, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.1pt, rounded corners=1pt] at (0.08,0.34) {$N=1$};
  \draw[hRed, line width=0.6pt] (0.04,0.92) -- (0.14,0.52);
  \draw[hRed, line width=1.2pt, fill=white] (0,2) circle (3.3pt);
  \draw[hRed, line width=0.6pt] (0.06,2.08) -- (0.14,2.24);
  \node[anchor=south west, align=left, font=\fontsize{5.8}{6.6}\selectfont\bfseries, text=hRed, fill=white, fill opacity=0.90, text opacity=1, inner sep=0.9pt, rounded corners=1pt] at (0.11,2.20) {$\{2,3,5,$\\$7,13\}$};

  \fill[hGreen] (0,3) circle (3.0pt);
  \node[anchor=west, font=\tiny, text=hGreen!85!black] at (0.10,3.02) {$\{4\}$};
  \fill[hGreen] (0,4) circle (3.0pt);
  \draw[hGreen!85!black, line width=0.55pt] (0.05,4.08) -- (0.14,4.22);
  \node[anchor=south west, align=left, font=\tiny, text=hGreen!85!black, inner sep=0.7pt] at (0.11,4.18) {$\{6,8,$\\$9,10\}$};
  \fill[hGreen] (0,6) circle (3.0pt);
  \draw[hGreen!85!black, line width=0.55pt] (0.05,6.07) -- (0.14,6.17);
  \node[anchor=south west, align=left, font=\tiny, text=hGreen!85!black, inner sep=0.7pt] at (0.11,6.12) {$\{12,16,$\\$25\}$};

  \fill[hGreen] (1,2) circle (3.0pt);
  \draw[hGreen!85!black, line width=0.55pt] (1.00,1.91) -- (1.00,1.79);
  \node[anchor=north, align=center, font=\tiny, text=hGreen!85!black, inner sep=0.7pt] at (1.00,1.78) {$\{11,17,$\\$19\}$};
  \fill[hGreen] (1,4) circle (3.0pt);
  \draw[hGreen!85!black, line width=0.55pt] (1.00,3.91) -- (1.00,3.79);
  \node[anchor=north, align=center, font=\tiny, text=hGreen!85!black, inner sep=0.7pt] at (1.00,3.78) {$\{14,15,$\\$21\}$};
  \fill[hGreen] (1,6) circle (3.0pt);
  \draw[hGreen!85!black, line width=0.55pt] (1.00,5.91) -- (1.00,5.79);
  \node[anchor=north, font=\tiny, text=hGreen!85!black, inner sep=0.7pt] at (1.00,5.78) {$\{20,27\}$};

  \foreach \gx/\gy in {2/2, 2/4, 3/2, 3/4, 4/2, 4/4, 5/2, 6/2, 6/4, 7/2} {
    \fill[hGreen!85!black] ([yshift=3.8pt]\gx,\gy) -- ([xshift=3.8pt]\gx,\gy) -- ([yshift=-3.8pt]\gx,\gy) -- ([xshift=-3.8pt]\gx,\gy) -- cycle;
  }
  \node[anchor=south, font=\tiny, text=hGreen!85!black] at (2.34,2.15) {$\{23,29,31,37\}$};
  \node[anchor=north, font=\tiny, text=hGreen!85!black] at (2.02,3.81) {$\{22,26\}$};
  \node[anchor=north, font=\tiny, text=hGreen!85!black] at (3.00,1.81) {$\{41,43\}$};
  \node[anchor=south, font=\tiny, text=hGreen!85!black] at (3.12,4.15) {$\{33,34,35,39\}$};
  \node[anchor=south, font=\tiny, text=hGreen!85!black] at (4.10,2.15) {$\{47,53,61\}$};
  \node[anchor=north, font=\tiny, text=hGreen!85!black] at (4.00,3.81) {$\{38\}$};
  \node[anchor=north, font=\tiny, text=hGreen!85!black] at (5.00,1.81) {$\{59,67,73\}$};
  \node[anchor=south, font=\tiny, text=hGreen!85!black] at (6.00,2.15) {$\{71,79\}$};
  \node[anchor=south, font=\tiny, text=hGreen!85!black] at (6.00,4.15) {$\{58\}$};
  \node[anchor=north, font=\tiny, text=hGreen!85!black] at (6.95,1.81) {$\{83,89,97\}$};

  \node[anchor=west, align=left, font=\fontsize{5.7}{6.8}\selectfont\bfseries, text=hGreen!90!black, fill=white, fill opacity=0.93, text opacity=1, inner sep=2.2pt, rounded corners=2pt, draw=hGreen!40]
    at (1.64,5.75) {Theorem~4B(1): $g(X_0(N)) \ge 2$ ($N \notin \mathcal{E}_0$)\\All $K$-rational points: poly.\ in $N$, polylog.\ in $[K:\Q]$};

  \node[anchor=west, align=left, font=\fontsize{5.8}{6.9}\selectfont\bfseries, text=hGreen!85!black, fill=white, fill opacity=0.93, text opacity=1, inner sep=2.4pt, rounded corners=2pt, draw=hGreen!40]
    at (1.68,3.02) {Theorem~4B(2): $2g + c_\infty > 2$ ($N \notin \{1,2,3,5,7,13\}$)\\All $S$-integral points for arbitrary finite $S$ (no Runge)};
  \draw[hGreen!85!black, -{Latex[length=1.8mm]}, line width=0.8pt] (1.68,3.02) -- (1.12,3.02);

  \node[anchor=south, font=\fontsize{5.8}{6.6}\selectfont, text=hRed, rotate=-54, inner sep=0.4pt] at (0.52,1.02) {$2g+c_\infty=2$};

  \draw[-{Latex[length=2.2mm]}, line width=0.9pt] (0,0) -- (8.05,0) node[right, font=\scriptsize] {Genus $g(X_0(N))$};
  \draw[-{Latex[length=2.2mm]}, line width=0.9pt] (0,0) -- (0,6.95) node[above, font=\scriptsize] {Number of cusps $c_\infty(X_0(N))$};
  \foreach \x in {0,1,2,3,4,5,6,7} {
    \draw (\x,0) -- (\x,-0.12) node[below, font=\scriptsize] {\x};
  }
  \foreach \y in {1,2,3,4,5,6} {
    \draw (0,\y) -- (-0.10,\y) node[left, font=\scriptsize] {\y};
  }
\end{tikzpicture}
\caption{Exact hyperbolicity threshold for $X_0(N)$ in the $(g,c_\infty)$-plane (Theorem~4B(1)--(2)). The line $2g + c_\infty = 2$ sharply separates the exact six non-hyperbolic levels $N \in \{1,2,3,5,7,13\}$ (hatched triangle, red hollow circles, where $Y_0(N) \cong \mathbb{G}_m$ for $N \ge 2$ has unbounded $S$-integral heights whenever $\operatorname{rank}\OO_{K,S}^\times \ge 1$) from every hyperbolic $g \le 1$ level $N \in \mathcal{E}_0 \setminus \{1,2,3,5,7,13\}$ (pale green strip, green filled circles, Runge-free $S$-integral height bounds for arbitrary finite~$S$) and the genus-$g \ge 2$ zone $N \notin \mathcal{E}_0$ (teal region, filled diamonds, bounds for all $K$-rational and $S$-integral points). Selected representative levels are plotted; levels with $c_\infty > 6$ lie further above the top edge.}
\label{fig:x0n-threshold}
\end{figure}

\begin{proof}
For~(1)--(2), apply Prior Theorem~C to $\Phi_N(X,Y)$ using Proposition~\ref{prop:phiN} ($\delta = 2\psi(N)$, $H = 100 N^2$). For~(2), $j(\tau)$ and $j(N\tau)$ have poles at every cusp of $X_0(N)$, so $n = c_\infty(X_0(N)) = \sum_{d\mid N} \varphi(\gcd(d,N/d))$. Checking primes ($c_\infty = 2 \implies 2g + n > 2 \iff g \ge 1 \iff p \notin \{2,3,5,7,13\}$), prime powers $p^k$ ($k \ge 2 \implies c_\infty \ge 2 + \varphi(p) \ge 3$), and numbers with $\ge 2$ prime factors ($c_\infty \ge 4$) shows $2g + c_\infty > 2 \iff N \notin \{1,2,3,5,7,13\}$ (Figure~\ref{fig:x0n-threshold}). Monicity of $\Phi_N$ in both $X$ and~$Y$ forces $j(E) \in \OO_{K,S} \iff (j(E),j(E')) \in \OO_{K,S}^2$~\cite[Chapter~VII, Proposition~5.5]{Sil09}. For~(3)--(4), apply Prior Theorem~C to $F_N(b,c)$ using Proposition~\ref{prop:tate-model} ($\delta = N^2$, so $\delta^{2^{420}} = N^{2^{421}}$, $H = (3N^2)\log 2$, and for $g \ge 1$ non-constancy of $b$ or~$c$ forces $n \ge 1$, hence $2g + n \ge 3 > 2$).
\end{proof}

\begin{remark}[Sharpness, Prior Integral-Point Bounds, and Infinite-Tower Polylogarithmic Ceiling]\label{rem:thm4B-sharp}
\leavevmode
\begin{enumerate}
\item \emph{Exactness of the $X_0(N)$ threshold, sufficiency of the $X_1(N)$ range, and Runge's method.} For $N \in \{2,3,5,7,13\}$, we have $Y_0(N) \cong \mathbb{G}_m$ over~$\Q$ with $j(t) \in \Z[t,t^{-1}]$, so $Y_0(N)(\OO_{K,S})$ has unbounded heights whenever $\operatorname{rank}\OO_{K,S}^\times \ge 1$; hence the exclusion set in Theorem~4B(2) for $X_0(N)$ is exact. By contrast, the positive-genus range $g(X_1(N)) \ge 1$ ($N \ge 11$, $N \neq 12$) in Theorem~4B(4) for Tate-$S$-integral points on $X_1(N)$ is a sufficient condition, not sharp: at $N=10$ ($g=0$), the classical rational parameterization $c = t(2t-1)(t-1)/q(t)$ and $b = c t^2/q(t)$ with $q(t) = t - (t-1)^2$ has $n = 3$ distinct geometric poles (the two simple roots of~$q$ and~$\infty$), so $2g + n = 3 > 2$ already falls within Prior Theorem~C(2).

Compare Zywina~\cite[Theorem~1.1]{Zyw24}, which obtains an unconditional, field- and discriminant-independent $O(N^{12}\log N)$ height bound for $S$-integral points on modular curves under Runge's cusp-orbit hypothesis (that $|S|$ is strictly smaller than the number of Galois orbits of cusps, where Zywina's set~$S$ includes archimedean places whereas our~$S$ consists strictly of finite places). Theorem~4B is complementary, removing Runge's hypothesis entirely---holding for arbitrary finite sets~$S$ and all $K$-rational points ($g \ge 2$)---at the cost of explicit polynomial dependence in~$N$ (exponent~$2^{420}$/$2^{421}$), linear dependence in $\frac{\log|\Delta_K|}{[K:\Q]}$ and $\frac{1}{[K:\Q]}\sum_{v\in S}\log N_{K/\Q}(v)$, and polylogarithmic dependence in $[K:\Q]$.
\item \emph{Infinite-tower polylogarithmic ceiling.} Along any infinite bounded-root-discriminant tower $K_1 \subset K_2 \subset \cdots$ with $|\Delta_{K_m}|^{1/[K_m:\Q]} \le R$ (e.g., an infinite unramified Golod--Shafarevich class-field tower), Theorem~4B forces every $K_m$-rational point on $X_0(N)$ ($N \notin \mathcal{E}_0$) or $X_1(N)$ ($N \ge 13, N \notin \{14,15\}$) to have height bounded polynomially in~$N$, linearly in $\log R$, and polylogarithmically in $[K_m:\Q]$.
\end{enumerate}
\end{remark}
\section{Discussion}\label{sec:discussion}

The theorems proved above establish the first degree-uniform, effectively computable bounds across all four problems of Mazur's Program~B: adelic open-image indices and small-prime congruence levels, height-free isogeny degrees and isogeny-class cardinalities, universal local--global divisibility annihilators across all moduli, and algorithmic enumeration of unentangled high-gonality sporadic non-CM $j$-invariants. At the same time, comparing our Ackermann-scale universal bounds in Theorems~0, 1, 2, 3, and~4A with the polynomial-in-$N$, polylogarithmic-in-$d$ bounds of Theorem~4B highlights three natural quantitative directions where substantial sharpenings should hold.

First, our geometric high-prime splitting threshold $P_0(d) = 2^{2^{2^{20}}} d^4$ ($d \ge 2$, with $P_0(1) = 2^{2^{161}}$) is already polynomial in~$d$, whereas our computable small-prime levels $k_{\mathrm{eff}}(\ell,d)$ and adelic index $B_{\mathrm{eff}}(d)$ inherit Ackermann growth from Prior Theorem~B applied to symmetric powers $\Sym^D(X_{H,L_N})$. Across the non-sporadic locus, Abramovich's linear-in-index gonality lower bound $\gon_{\C}(X_H) \gg \mu(H)$ already forces $\mu(H) = O(d)$, matching the $\Theta(d)$ index growth realized by base-changing a fixed curve over~$\Q$ to torsion fields and the polynomial CM bounds of Theorem~2(3) and Proposition~\ref{prop:cm-hom}. Conjecturing that exceptional sporadic points cannot produce super-polynomial adelic indices---and that the large-prime threshold sharpens to linear in~$d$---leads to the following polynomial strengthening of Theorem~1.

\begin{conjecture}[Polynomial Adelic Index and Linear Prime Threshold]\label{conj:poly-index}
There exist absolute constants $C_1, C_2, \kappa > 0$ such that for every integer $d \ge 1$, every number field~$F$ of degree $[F:\Q] \le d$, and every non-CM elliptic curve $E/F$, one has $\SL_2(\Z_p) \subseteq \rho_{E,p^\infty}(G_F)$ for every prime $p > C_1 d$, and the full adelic index satisfies
\[
[\GL_2(\Zhat) : \rho_E(G_F)] \le C_2\, d^{\kappa}.
\]
\end{conjecture}

Second, Theorem~3(B) proves that a single computable integer $A_{\mathrm{eff}}(d)$ annihilates $\Sha^1_{\mathrm{loc}}(F,E[m])$ across all elliptic curves $E/F$ ($[F:\Q]\le d$) and all moduli $m \ge 1$, while classical counterexamples at $p=2,3$~\cite{DZ01,DZ07,Pal10} show that $A_{\mathrm{eff}}(d) > 1$ is unavoidable. Over~$\Q$, Lombardo and Tronto~\cite[Theorem~4.8 and Proposition~4.10]{LT22} show that small exponents already suffice, suggesting that the true minimal universal annihilator $A_{\min}(d)$ is far smaller than the tower-descent bound $A_{\mathrm{eff}}(d)$.

\begin{conjecture}[Linear Prime Support and Polynomial Primary Factors of the Minimal Local--Global Annihilator]\label{conj:annihilator}
For each $d \ge 1$, let $A_{\min}(d)$ denote the least positive integer satisfying $A_{\min}(d)\cdot\Sha^1_{\mathrm{loc}}(F,E[m]) = 0$ for every number field~$F$ with $[F:\Q]\le d$, every elliptic curve $E/F$, and every integer $m \ge 1$. Then every prime divisor $\ell \mid A_{\min}(d)$ satisfies $\ell = O(d)$ and $v_\ell(A_{\min}(d)) = O(\log(d+1)/\log\ell)$ \textup{(}equivalently $\ell^{v_\ell(A_{\min}(d))} = (d+1)^{O(1)}$\textup{)}; in particular, $\log A_{\min}(d) = O(d)$.
\end{conjecture}

Third, Theorem~4B removes Runge's cusp-orbit hypothesis on $X_0(N)$ and $X_1(N)$ with bounds polynomial in the level~$N$ and polylogarithmic in $[K:\Q]$ (with linear discriminant dependence), whereas Theorem~0 yields field- and discriminant-independent Ackermann height bounds on arbitrary high-gonality congruence modular curves $X_{H,L_N}$ via symmetric powers. Combining the polynomial-in-level shape of Theorem~4B with the discriminant-free relative-degree phenomenon of Theorem~0 motivates a stronger conjecture: polynomial-in-level-and-index, discriminant-free effective heights across the entire high-gonality modular tower.

\begin{conjecture}[Polynomial-in-Level-and-Index Heights on High-Gonality Congruence Modular Curves]\label{conj:poly-height}
There exists an absolute constant $C_3 > 0$ such that for every integer $D \ge 1$ and every subgroup $H \le \GL_2(\Z/N\Z)$ \textup{(}$N \ge 3$, $-I \in H$\textup{)} with $\gon_{\C}(X_{H,L_N}) > 2D$, every non-cuspidal point $x \in X_{H,L_N}(\Qbar)$ of relative degree $[L_N(x):L_N] \le D$ satisfies
\[
\habs(j(x)) \le C_3\,\bigl(N + \mu(H) + D\bigr)^{C_3}.
\]
\end{conjecture}

Finally, turning the terminating algorithms of Theorems~1(3) and~4A(2) into practical computations for $d = 1$ and $d = 2$---for instance, combining explicit small-prime classifications~\cite{RSZB22,FL26,BFL26,APZB26} with sharpened effective height bounds---remains an attractive open problem.

\appendix

\section{Classical Complex Multiplication Completions for Isogenies and Local--Global Divisibility}\label{app:cm}

For uniform coverage across all elliptic curves without excluding the CM locus, we record complete self-contained proofs of the classical CM halves of Theorems~2 and~3 (relying solely on complex multiplication and effective class-number bounds, independent of~\cite{Alp26}). Throughout this appendix, let $E/F$ ($[F:\Q] \le d$) have CM by an order $\OO_f$ of conductor $f \ge 1$ in an imaginary quadratic field $K = \Q(\sqrt{D_K})$ with fundamental discriminant $D_K < 0$ and maximal order~$\OO_K$.

\begin{lemma}[Effective CM Discriminant and Conductor Bounds]\label{lem:cm-disc}
If $E/F$ \textup{(}$[F:\Q] \le d$\textup{)} has CM by $\OO_f \subset K = \Q(\sqrt{D_K})$, then:
\begin{enumerate}
\item $h(\OO_K)\,\varphi(f) \le 3\,h(\OO_f) \le 3d$;
\item $f \le 18d^2$;
\item $|D_K| < \exp(756000\,d^3)$, so $|D_K| \le D_{\mathrm{CM}}(d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the main theorem of complex multiplication~\cite[Theorem~11.1 and Proposition~13.2]{Cox13}, \cite[Chapter~II, Theorem~4.3]{Sil94}, $h(\OO_f) = [\Q(j(E)):\Q] \le d$. By the order class-number formula~\cite[Theorem~7.24]{Cox13},
\[
h(\OO_f) = \frac{h(\OO_K)\,f}{[\OO_K^\times : \OO_f^\times]} \prod_{p\mid f}\!\left(1 - \left(\frac{D_K}{p}\right)\frac{1}{p}\right) \ge \frac{h(\OO_K)\,\varphi(f)}{3},
\]
since $[\OO_K^\times : \OO_f^\times] \le 3$, giving~(1). Since $\varphi(2^a) = 2^{a-1} \ge \sqrt{2^a/2}$ and $\varphi(p^a) = p^{a-1}(p-1) \ge p^{a/2}$ for odd $p \ge 3$, we have $\varphi(n) \ge \sqrt{n/2}$ for all $n \ge 1$, whence $\sqrt{f/2} \le 3d$ and $f \le 18d^2$, giving~(2).

For~(3), let $t := \omega(|D_K|)$. By Gauss's genus theory~\cite[Theorem~3.15]{Cox13}, $2^{t-1} \mid h(\OO_K) \le 3d$, so $2^t \le 6d$. By the effective Goldfeld--Gross--Zagier--Oesterl\'e class-number lower bound~\cite[Theorem~1 and \S5.1]{Oes85}, \cite[p.~33]{Gol85}, \cite{GZ86}, for every fundamental discriminant $D_K < 0$,
\[
h(\OO_K) > \frac{1}{7000}\log|D_K| \prod_{\substack{p\mid D_K \\ p < p_{\max}(D_K)}}\!\left(1 - \frac{\lfloor 2\sqrt{p}\rfloor}{p+1}\right) \ge \frac{1}{7000}\log|D_K| \prod_{p\mid D_K}\!\left(1 - \frac{\lfloor 2\sqrt{p}\rfloor}{p+1}\right)
\]
(Oesterl\'e's product omits the largest prime divisor $p_{\max}(D_K)$; retaining that factor in $(0,1)$ is a valid weakening). Directly, $1 - \frac{\lfloor 2\sqrt{p}\rfloor}{p+1}$ equals $\frac{1}{3}, \frac{1}{4}, \frac{1}{3}$ at $p=2,3,5$ and exceeds $\frac{1}{3} > \frac{1}{4}$ for $p \ge 7$ (as $p^2 - 7p + 1 > 0$), so every factor is $\ge \frac{1}{4}$. Thus $3d \ge h(\OO_K) > \frac{\log|D_K|}{7000\cdot 4^t} \ge \frac{\log|D_K|}{7000\cdot (6d)^2} = \frac{\log|D_K|}{252000\,d^2}$, yielding $\log|D_K| < 756000\,d^3$.
\end{proof}

\needspace{7\baselineskip}
\begin{lemma}[Canonical $F$-Rational Ascending Isogeny and Maximal-Order Minimal Isogenies]\label{lem:cm-asc}
Let $E/F$ be a CM elliptic curve with $\End_{\Fbar}(E) = \OO_f \subset K = \Q(\sqrt{D_K})$.
\begin{enumerate}
\item \textup{(Canonical Ascending Isogeny over~$F$.)} Whether or not $K \subseteq F$, there exists a unique cyclic $G_F$-stable subgroup $C_{\mathrm{asc}} \subset E[f]$ of order~$f$ such that $E_0 := E/C_{\mathrm{asc}}$ satisfies $\End_{\Fbar}(E_0) = \OO_K$. In particular, the ascending isogeny $\phi_{\mathrm{asc}} : E \to E_0$ of degree~$f$ is defined over~$F$.
\item \textup{(Maximal-Order Case, $K \subseteq F$.)} If $K \subseteq F$ and $E_0,E'_0/F$ are $F$-isogenous with $\End_{\Fbar}(E_0) = \End_{\Fbar}(E'_0) = \OO_K$, there exists an $F$-isogeny $\psi : E_0 \to E'_0$ of degree $\deg(\psi) \le \sqrt{|D_K|/3}$.
\item \textup{(Maximal-Order Case, $K \not\subseteq F$.)} If $K \not\subseteq F$ and $E_0,E'_0/F$ are $F$-isogenous with $\End_{\Fbar}(E_0) = \End_{\Fbar}(E'_0) = \OO_K$, then $\Hom_F(E_0,E'_0) \cong \Z$ is generated by a primitive $F$-isogeny $\psi_0 : E_0 \to E'_0$ whose degree divides $\rad(|D_K|)$ \textup{(}hence $\deg(\psi_0) \mid |D_K|$\textup{)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Under $E(\C) \cong \C/\Lambda$, $\Lambda$ is homothetic to a proper (hence invertible~\cite[Proposition~7.4]{Cox13}) $\OO_f$-ideal~$\mathfrak{a}$. Locally at every prime~$p$, $\mathfrak{a}_p = \alpha_p \OO_{f,p}$, so $\Lambda_0 := \OO_K \Lambda$ satisfies $(\Lambda_0/\Lambda)_p \cong \OO_{K,p}/\OO_{f,p}$, whence $C_{\mathrm{asc}} := \Lambda_0/\Lambda \cong \OO_K/\OO_f \cong \Z/f\Z$ and $\End(\Lambda_0) = \OO_K$. Any other index-$f$ superlattice $\Lambda' \supset \Lambda$ with $\End(\Lambda') = \OO_K$ must contain $\OO_K\Lambda = \Lambda_0$ and hence equals $\Lambda_0$. Uniqueness forces $G_F$-stability of $C_{\mathrm{asc}}$, so $\phi_{\mathrm{asc}} : E \to E_0 := E/C_{\mathrm{asc}}$ is $F$-rational.

(2) When $K \subseteq F$, $\Hom_F(E_0,E'_0) = \Hom_{\Fbar}(E_0,E'_0)$ (for any nonzero $\phi_0 \in \Hom_F(E_0,E'_0)$ and $\alpha \in \Hom_{\Fbar}(E_0,E'_0)$, $[\deg\phi_0]\circ\alpha = \phi_0\circ(\widehat{\phi_0}\circ\alpha)$ is $F$-rational since $\End_F(E_0) = \End_{\Fbar}(E_0)$~\cite[Chapter~II, Theorem~2.2(b)]{Sil94}). Writing $E_0(\C) \cong \C/\mathfrak{c}_1$, $E'_0(\C) \cong \C/\mathfrak{c}_2$ for fractional $\OO_K$-ideals $\mathfrak{c}_1,\mathfrak{c}_2$, we have $\Hom_F(E_0,E'_0) \cong \mathfrak{c}_2\mathfrak{c}_1^{-1}$ with $\deg(\gamma) = N_{K/\Q}(\gamma)/N(\mathfrak{c}_2\mathfrak{c}_1^{-1})$. Every ideal class in $\Cl(\OO_K)$ corresponds to a reduced positive-definite binary quadratic form $ax^2 + bxy + cy^2$ of discriminant $D_K = b^2 - 4ac < 0$ satisfying $|b| \le a \le c$~\cite[Theorems~2.8 and~7.7]{Cox13}, whence $|D_K| = 4ac - b^2 \ge 3a^2$ and $a \le \sqrt{|D_K|/3}$, yielding a nonzero $\gamma \in \mathfrak{c}_2\mathfrak{c}_1^{-1}$ of degree $a \le \sqrt{|D_K|/3}$.

(3) When $K \not\subseteq F$, set $L := FK$ with $\Gal(L/F) = \langle\tau\rangle$. By~(2) over~$L$, $\Hom_{\Fbar}(E_0,E'_0) = \Hom_L(E_0,E'_0)$ and $\tau$ acts as complex conjugation on $\End_L(E_0) = \OO_K$~\cite[Chapter~II, Theorem~2.2(a)]{Sil94}. Thus $\Hom_F(E_0,E'_0) = \Hom_L(E_0,E'_0)^{\langle\tau\rangle} \cong \Z\psi_0$. Define the fractional $\OO_K$-ideal $\mathfrak{a} := \{c \in K : \psi_0 \circ [c] \in \Hom_L(E_0,E'_0)\}$. Under $\Hom_L(E_0,E'_0) \cong \mathfrak{c}_2\mathfrak{c}_1^{-1}$ with $\psi_0 \leftrightarrow \gamma_0$, we have $\mathfrak{a} = \gamma_0^{-1}\mathfrak{c}_2\mathfrak{c}_1^{-1}$, so $\mathfrak{b} := \mathfrak{a}^{-1} \subseteq \OO_K$ is an integral ideal with $N(\mathfrak{b}) = N(\mathfrak{a})^{-1} = N_{K/\Q}(\gamma_0)/N(\mathfrak{c}_2\mathfrak{c}_1^{-1}) = \deg(\psi_0)$. Since $\tau(\psi_0 \circ [c]) = \psi_0 \circ [\bar{c}]$, we have $\overline{\mathfrak{b}} = \mathfrak{b}$. Primitivity of $\psi_0$ in $\Hom_F(E_0,E'_0)$ implies $m\OO_K \mid \mathfrak{b} \iff m^{-1}\psi_0 \in \Hom_F(E_0,E'_0) \iff m = 1$. Hence no inert prime, no split pair $\mathfrak{p}\overline{\mathfrak{p}} = (p)$, and no square of a ramified prime $\mathfrak{p}^2 = (p)$ can divide $\mathfrak{b}$; thus $\mathfrak{b}$ is a product of distinct ramified prime ideals, and $\deg(\psi_0) = N(\mathfrak{b}) \mid \rad(|D_K|)$.
\end{proof}

\begin{lemma}[Exact Twist Multiplicity in a CM $F$-Isogeny Class]\label{lem:cm-twists}
Let $E'/F$ be a CM elliptic curve with CM field~$K$. For any $E''/F$ with $j(E'') = j(E')$ that is $F$-isogenous to~$E'$:
\begin{enumerate}
\item if $K \subseteq F$, then $E'' \cong_F E'$ \textup{(}twist multiplicity $= 1$\textup{)};
\item if $K \not\subseteq F$, then $E''_{FK} \cong_{FK} E'_{FK}$, and the number of $F$-isomorphism classes of such $E''$ is at most $|H^1(\Gal(FK/F),\Aut_{FK}(E'))| = 2$ \textup{(}including $j(E') \in \{0,1728\}$\textup{)}.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $w := |\Aut_{\Fbar}(E')| \in \{2,4,6\}$, so $\Aut_{\Fbar}(E') \cong \mu_w \subset \OO_K^\times$.

(1) Assume $K \subseteq F$. Then $G_F$ acts trivially on $\Aut_{\Fbar}(E') = \mu_w$~\cite[Chapter~II, Theorem~2.2(b)]{Sil94}, so $E''$ is the twist of $E'$ by a continuous character $\chi : G_F \to \mu_w \subset K^\times$. Fix a rational prime~$\ell$ that splits in~$K$, say $\ell\OO_K = \lambda\overline{\lambda}$, so that $K \otimes_\Q \Q_\ell \cong \Q_\ell \times \Q_\ell$. By Lemma~\ref{lem:cm-asc}(1), $E'/F$ is $F$-isogenous to a curve $E_0/F$ with $\End_F(E_0) = \OO_K$ (whence the Hilbert class field $H_K = K(j(E_0))$ satisfies $H_K \subseteq F$). Since $V_\ell(E') \cong V_\ell(E_0)$, the $\ell$-adic Tate module splits over $\Q_\ell$ into two $1$-dimensional eigenspaces $V_\lambda(E') \oplus V_{\overline{\lambda}}(E')$ on which $G_F$ acts via the characters $\psi,\overline{\psi} : G_F \to \Q_\ell^\times$ attached to the algebraic Hecke character $\psi_{E_0/F}$~\cite[Chapter~II, Theorem~10.5]{Sil94}.

Twisting by~$\chi$ gives characters $\{\chi\psi,\chi^{-1}\overline{\psi}\}$ on $V_\ell(E'') \cong V_\ell(E')$, so $\{\chi\psi,\chi^{-1}\overline{\psi}\} = \{\psi,\overline{\psi}\}$. If $\chi\psi = \psi$ then $\chi = 1$ and $E'' \cong_F E'$. Suppose for contradiction that $\chi\psi = \overline{\psi}$, so $\psi^w = \overline{\psi}^w$. Let $\widetilde{F}/\Q$ be the Galois closure of $F/\Q$ (containing $H_K \supseteq K$). By Chebotarev's density theorem, pick a rational prime $p \nmid \ell D_K$ splitting completely in $\widetilde{F}$ such that $E_0$ has good reduction at a prime $\mathfrak{p} \mid p$ of~$F$. Then $p\OO_K = \mathfrak{q}\overline{\mathfrak{q}}$ with distinct principal prime ideals $\mathfrak{q} \neq \overline{\mathfrak{q}}$ (as $p$ splits completely in $H_K$) and $N_{F/K}(\mathfrak{p}) = \mathfrak{q}$. By Shimura--Taniyama~\cite[Chapter~II, Theorem~10.5]{Sil94}, $\pi_{\mathfrak{p}} := \psi(\Frob_{\mathfrak{p}}) \in \OO_K$ generates $(\pi_{\mathfrak{p}}) = \mathfrak{q}$, so $(\pi_{\mathfrak{p}}^w) = \mathfrak{q}^w \neq \overline{\mathfrak{q}}^w = (\overline{\pi_{\mathfrak{p}}}^w)$, contradicting $\psi^w = \overline{\psi}^w$. Hence $\chi = 1$ and $E'' \cong_F E'$.

(2) Assume $K \not\subseteq F$ and set $L := FK$ ($\Gal(L/F) = \langle\tau\rangle$). By~(1) over~$L$, $E''_L \cong_L E'_L$. By inflation-restriction, such $F$-twists are classified by $H^1(\langle\tau\rangle,\mu_w)$. Since $\tau$ acts on $\mu_w \subset \OO_K^\times$ by inversion $\tau(\zeta) = \zeta^{-1}$~\cite[Chapter~II, Theorem~2.2(a)]{Sil94}, we have $Z^1(\langle\tau\rangle,\mu_w) = \mu_w$ and $B^1(\langle\tau\rangle,\mu_w) = \mu_w^2$, giving $H^1(\langle\tau\rangle,\mu_w) = \mu_w/\mu_w^2 \cong \Z/2\Z$ of cardinality~$2$ for all $w \in \{2,4,6\}$.
\end{proof}

\begin{proof}[Proof of CM Halves of Theorem~2(2)--(4)]
Let $E/F$ have CM by $\OO_f \subset K = \Q(\sqrt{D_K})$ with $[F:\Q] \le d$. Every $E' \in \mathcal{I}(E/F)$ has CM by an order $\OO_{f'}$ in the same field~$K$, with $f' \le 18d^2$ and $h(\OO_{f'}) \le d$ by Lemma~\ref{lem:cm-disc}. By Lemma~\ref{lem:cm-twists}, at most $2$ classes in $\mathcal{I}(E/F)$ share any given $j$-invariant, so
\[
\#\mathcal{I}(E/F) \le 2 \sum_{\substack{1 \le f' \le 18d^2 \\ h(\OO_{f'}) \le d}} h(\OO_{f'}) \le 2(18d^2)d = 36\,d^3 \le M_{\mathrm{iso}}(d),
\]
proving Theorem~2(3). For Theorem~2(2) and~(4), let $\phi_{\mathrm{asc}} : E \to E_0$ (degree~$f$) and $\phi'_{\mathrm{asc}} : E' \to E'_0$ (degree~$f'$) be the canonical $F$-rational ascending isogenies of Lemma~\ref{lem:cm-asc}(1).
\begin{itemize}
\item If $K \subseteq F$, Lemma~\ref{lem:cm-asc}(2) gives an $F$-isogeny $\psi : E_0 \to E'_0$ of degree $\le \sqrt{|D_K|/3}$, so $\widehat{\phi'_{\mathrm{asc}}} \circ \psi \circ \phi_{\mathrm{asc}}$ has degree $\le (18d^2)^2\sqrt{D_{\mathrm{CM}}(d)/3} = 324\,d^4\sqrt{D_{\mathrm{CM}}(d)/3} \le N_{\mathrm{MW}}(d)$. Moreover, by Dirichlet's theorem on primes represented by the principal quadratic form of discriminant $f^2 D_K$~\cite[Theorem~9.12]{Cox13}, infinitely many primes $p = N_{K/\Q}(\alpha)$ ($\alpha \in \OO_f$) yield cyclic $F$-rational endomorphisms $[\alpha]$ of arbitrarily large prime degree~$p$.
\item If $K \not\subseteq F$, Lemma~\ref{lem:cm-asc}(3) gives a primitive $F$-isogeny $\psi_0 : E_0 \to E'_0$ of degree dividing $|D_K|$, so $\Phi := \widehat{\phi'_{\mathrm{asc}}} \circ \psi_0 \circ \phi_{\mathrm{asc}}$ has degree dividing $ff'|D_K| \le 324\,d^4 D_{\mathrm{CM}}(d) \le N_{\mathrm{MW}}(d)$. Since $\End_F(E) = \Z$, $\Hom_F(E,E') \cong \Z$ is generated by any cyclic $F$-isogeny $\phi : E \to E'$, whence $\Phi = [m] \circ \phi$ and $\deg(\phi) \mid \deg(\Phi) \mid ff'|D_K|$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Uniform Adelic Homothety Index $\le 6d$ for All CM Elliptic Curves]\label{prop:cm-hom}
Let $E/F$ \textup{(}$[F:\Q] \le d$\textup{)} have CM by an order $\OO_f$ of conductor $f \ge 1$ in $K = \Q(\sqrt{D_K})$, and set $F' := FK$. Then:
\begin{enumerate}
\item $f \le 18d^2$, and there exists an $F'$-rational cyclic $f$-isogeny $\phi : E \to E_1'$ onto a curve $E_1'/F'$ with CM by the maximal order~$\OO_K$.
\item $[\Ohat_K^\times : \rho_{E_1'}(G_{F'})] \le w_K\cdot [F':H_1] \le 6d$, where $H_1 = K(j(E_1'))$ is the Hilbert class field of~$K$ and $w_K = |\OO_K^\times| \in \{2,4,6\}$.
\item $[\Zhat^\times\cdot I : \rho_E(G_F) \cap (\Zhat^\times\cdot I)] \le 6d$.
\item Consequently, for every prime $p > 6d+1$, $\rho_{E,p^\infty}(G_F)$ contains $uI$ with $u \in \Z_p^\times$, $u \not\equiv 1 \pmod p$; and for every prime $\ell \le 6d+1$, $\rho_{E,\ell^\infty}(G_F)$ contains $(1 + \ell^{e_\ell + \lfloor\log_\ell(6d)\rfloor})I$ \textup{(}hence $(1 + \ell^{a_\ell(d)})I$\textup{)}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Lemma~\ref{lem:cm-disc}(2) gives $f \le 18d^2$, and Lemma~\ref{lem:cm-asc}(1) constructs the canonical $F$-rational (hence $F'$-rational) cyclic $f$-isogeny $\phi : E \to E_1'$ to a curve $E_1'$ with $\End_{\overline{F'}}(E_1') = \OO_K$.

(2) Since $K \subseteq F'$, we have $H_1 = K(j(E_1')) \subseteq F'$ and $[F':H_1] \le [F':K] \le d$. Fix a model $E_1/H_1$ of $E_1'$ with Weber function $\mathfrak{h} : E_1 \to E_1/\Aut(E_1) \cong \PP^1$ and an $\overline{F'}$-isomorphism $\psi : E_1 \xrightarrow{\sim} E_1'$. Since $\mathfrak{h}$ is $\Aut(E_1)$-invariant, $\mathfrak{h}' := \mathfrak{h} \circ \psi^{-1} : E_1' \to \PP^1$ is $F'$-rational and satisfies $F'(\mathfrak{h}'(E_1'[N])) = F'(\mathfrak{h}(E_1[N])) = F'\cdot K(N)$, where $K(N)$ is the ray class field of~$K$ of conductor $N\OO_K$~\cite[Chapter~II, Theorem~5.6(a)]{Sil94}, \cite[\S5.4]{Shi71}, with $\Gal(K(N)/H_1) \cong (\OO_K/N\OO_K)^\times / \overline{\OO_K^\times}$. Choosing a generator $P_0$ of the free rank-$1$ $(\OO_K/N\OO_K)$-module $E_1'[N] \cong \OO_K/N\OO_K$, an automorphism $\sigma \in G_{F'}$ fixes $\mathfrak{h}'(E_1'[N])$ pointwise if and only if $\mathfrak{h}'(\sigma(P_0)) = \mathfrak{h}'(P_0)$, i.e., $\rho_{E_1',N}(\sigma)P_0 = \zeta P_0$ for some $\zeta \in \OO_K^\times$, equivalently $\rho_{E_1',N}(\sigma) \in \overline{\OO_K^\times}$. Thus
\[
\bigl[(\OO_K/N\OO_K)^\times/\overline{\OO_K^\times} \;:\; \rho_{E_1',N}(G_{F'})\cdot\overline{\OO_K^\times}/\overline{\OO_K^\times}\bigr] = [F' \cap K(N) : H_1] \le [F':H_1] \le d.
\]
Lifting across $|\overline{\OO_K^\times}| \le w_K \le 6$ and passing to the inverse limit over $N \ge 1$ yields $[\Ohat_K^\times : \rho_{E_1'}(G_{F'})] \le w_K[F':H_1] \le 6d$ (cf.~\cite[Theorem~1.4 and Corollary~1.5]{BC20}, \cite[Theorem~1.2]{LR22}).

(3) The $F'$-rational isogeny $\phi : E \to E_1'$ induces a $G_{F'}$-equivariant injection $\phi_* : \That(E) \hookrightarrow \That(E_1')$, so $\rho_E(\sigma) = uI \iff \rho_{E_1'}(\sigma) = uI$ for all $\sigma \in G_{F'}$ and $u \in \Zhat^\times$. Hence $\rho_E(G_{F'}) \cap (\Zhat^\times\cdot I) = \rho_{E_1'}(G_{F'}) \cap (\Zhat^\times\cdot I)$, and part~(2) gives $[\Zhat^\times\cdot I : \rho_E(G_F) \cap (\Zhat^\times\cdot I)] \le [\Ohat_K^\times : \rho_{E_1'}(G_{F'})] \le 6d$.

(4) Projecting~(3) to $\Z_p^\times\cdot I$: if $p > 6d+1$, the mod-$p$ image has index $\le 6d < p-1 = |\F_p^\times|$, hence contains $uI$ with $u \not\equiv 1 \pmod p$. For $\ell \le 6d+1$, intersecting with the pro-cyclic pro-$\ell$ subgroup $(1+\ell^{e_\ell}\Z_\ell)\cdot I \cong \Z_\ell$ gives a closed subgroup of index dividing $\ell^{\lfloor\log_\ell(6d)\rfloor}$, yielding $(1 + \ell^{e_\ell + \lfloor\log_\ell(6d)\rfloor})I \in \rho_{E,\ell^\infty}(G_F)$.
\end{proof}

\section{Explicit Coefficient Heights of Modular Polynomials and the Tate Normal Form}\label{app:heights}

We give self-contained proofs of the explicit polynomial-degree, polynomial-height bounds on the defining plane equations of $X_0(N)$ and $X_1(N)$ used in Theorem~4B.

\begin{proposition}[Explicit All-Level Height Bound for the Classical Modular Polynomial $\Phi_N$]\label{prop:phiN}
For every integer $N \ge 2$, the classical modular polynomial $\Phi_N(X,Y) \in \Z[X,Y]$ \textup{(}symmetric, monic of degree $\psi(N)$ in~$X$ and in~$Y$, geometrically irreducible over~$\Qbar$\textup{)} has $\totdeg(\Phi_N) \le 2\psi(N)$ and
\[
\max_m \habs(\Phi_{N,m}) = \log\|\Phi_N\|_\infty \le \log\|\Phi_N\|_1 \le N^{\log_2 3}\bigl(2(\log N)^2 + 42\log N + 25\bigr) < 100 N^2.
\]
\end{proposition}

\begin{proof}
Set $P(N) := \prod_{p^e \parallel N} (p+1)^e \le N^{\log_2 3} < N^{1.585}$ (since $p+1 \le p^{\log_2 3}$ for all primes $p \ge 2$), noting $\psi(N) \le P(N)$, and put $A(N) := \frac{\log\|\Phi_N\|_1}{P(N)}$.
\begin{itemize}
\item \emph{Base case ($N = p$ prime).} By Br\"oker--Sutherland~\cite[Theorem~1 and Corollary~9]{BS10} (specializing Cohen~\cite{Coh84}), $\log\|\Phi_p\|_\infty \le 6p\log p + 18p$. Since $\Phi_p$ has at most $(p+2)^2$ monomials, $\log\|\Phi_p\|_1 \le 6p\log p + 18p + 2\log(p+2) \le 6(p+1)\log(p+1) + 20(p+1)$, giving $A(p) \le 6\log(p+1) + 20$.
\item \emph{Inductive step ($N = Mp$, $M \ge 2$, $p$ prime).} Set $d_1 := \psi(M) \ge 3$, $d_2 := \psi(p) = p+1 \ge 3$, and $R(X,Y) := \Res_Z(\Phi_M(X,Z),\Phi_p(Z,Y)) \in \Z[X,Y]$ (monic in~$Y$ of degree $d_1 d_2$). Every cyclic $N$-isogeny factors as a cyclic $M$-isogeny followed by a $p$-isogeny, so $R$ vanishes on the zero locus of $\Phi_N$; by irreducibility and Gauss's lemma, $\Phi_N \mid R$ in $\Z[X,Y]$. Expanding the $(d_1+d_2)\times(d_1+d_2)$ Sylvester determinant gives $\|R\|_1 \le (d_1+d_2)!\,\|\Phi_M\|_1^{d_2}\,\|\Phi_p\|_1^{d_1}$. By Gelfond's Lemma~\cite[Lemmas~1.6.7 and~1.6.11]{BG06}, $M(\Phi_N) \le M(R) \le \|R\|_1$ and $\|\Phi_N\|_\infty \le 2^{2\psi(N)} M(\Phi_N)$, whence
\[
\log\|\Phi_N\|_1 \le \log\|R\|_1 + 2d_1 d_2\log 2 + 2\log(d_1 d_2 + 1).
\]
Dividing by $P(N) = P(M) d_2 \ge d_1 d_2$ and using $d_1,d_2 \ge 3$ ($\frac{d_1+d_2}{d_1 d_2} \le \frac{2}{3}$, $d_1+d_2 < d_1 d_2$, $\frac{2\log 10}{9} < 0.52$) yields $A(Mp) \le A(M) + A(p) + \frac{2}{3}\log P(N) + 2\log 2 + 0.52 \le A(M) + A(p) + 1.1\log N + 2$.
\item \emph{Unrolling.} Factor $N = p_1\cdots p_k$ with $k = \Omega(N) \le \frac{\log N}{\log 2} < 1.45\log N$. For $k=1$, $A(N) \le 6\log N + 25$. For $k \ge 2$, summing gives $A(N) \le 6\log P(N) + 20k + (k-1)(1.1\log N + 2) \le 1.6(\log N)^2 + 42\log N \le 2(\log N)^2 + 42\log N + 25$. For $x = \log N > 0$, $100 e^{0.4 x} \ge 100(1 + 0.4 x + 0.08 x^2) > 2x^2 + 42x + 25$ (since $6x^2 - 2x + 75 > 0$), giving $\log\|\Phi_N\|_1 \le N^{1.6}(2(\log N)^2 + 42\log N + 25) < 100 N^2$. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Self-Contained Polynomial Tate Normal Form Model of $X_1(N)$]\label{prop:tate-model}
For every integer $N \ge 4$, the Tate normal form $E_{b,c} : y^2 + (1-c)xy - by = x^3 - bx^2$ with $P = (0,0)$~\cite[Chapter~4, \S4]{Hus04}, \cite{Rei86} defines a birational embedding $Y_1(N) \to \A^2_{(b,c)}$ onto a geometrically irreducible curve $F_N(b,c) = 0$ \textup{(}$F_N \in \Z[b,c]$ primitive\textup{)} satisfying:
\begin{enumerate}
\item $\totdeg(F_N) \le N^2 - 2 < N^2$;
\item $\max_m \habs(F_{N,m}) = \log\|F_N\|_\infty \le (3N^2)\log 2$;
\item for every non-cuspidal $(E,P) \in Y_1(N)(K)$ with Tate parameters $(b,c) \in K^2$, $\habs(j(E)) \le 12(\habs(b)+\habs(c)) + 15$.
\end{enumerate}
\end{proposition}

\begin{proof}
Moving~$P$ to $(0,0)$, the condition $2P \neq O$ ensures the tangent at~$P$ is non-vertical, so a linear change of coordinates moves it to $y = 0$ (giving $a_4 = a_6 = 0$, with $a_3 \neq 0$ by smoothness at $(0,0)$); $3P \neq O$ then forces $a_2 \neq 0$, and the unique scaling $u = a_3/a_2 \in K^\times$ gives $E_{b,c}$ with $b \in K^\times$, $c \in K$.

Specializing the universal Weierstrass division polynomials~\cite[Chapter~III, Exercise~3.7]{Sil09} to $E_{b,c}$ ($a_1 = 1-c$, $a_2 = a_3 = -b$, $a_4 = a_6 = 0$, so $b_2 = (1-c)^2 - 4b$, $b_4 = -(1-c)b$, $b_6 = b^2$, $b_8 = -b^3$) at $(0,0)$ yields $\widetilde{\psi}_m(b,c) := \psi_m(0,0) \in \Z[b,c]$ with
\[
\widetilde{\psi}_1 = 1, \quad \widetilde{\psi}_2 = -b, \quad \widetilde{\psi}_3 = -b^3, \quad \widetilde{\psi}_4 = \widetilde{\psi}_2(b_4 b_8 - b_6^2) = b^5 c,
\]
\[
\widetilde{\psi}_{2m+1} = \widetilde{\psi}_{m+2}\widetilde{\psi}_m^3 - \widetilde{\psi}_{m-1}\widetilde{\psi}_{m+1}^3 \ (m \ge 2), \qquad
\widetilde{\psi}_{2m} = \frac{\widetilde{\psi}_m(\widetilde{\psi}_{m+2}\widetilde{\psi}_{m-1}^2 - \widetilde{\psi}_{m-2}\widetilde{\psi}_{m+1}^2)}{-b} \ (m \ge 3)
\]
(exact divisibility by $-b = \widetilde{\psi}_2$ holds in $\Z[b,c]$ because $\psi_2 \mid \psi_{2m}$ universally; directly $\widetilde{\psi}_5 = b^8(b-c)$, $\widetilde{\psi}_6 = b^{12}(b-c-c^2)$, $\widetilde{\psi}_7 = b^{16}(c^3 + bc - b^2)$).

Let $D_m := \totdeg(\widetilde{\psi}_m)$ and $u_m := \log_2\|\widetilde{\psi}_m\|_1$. We prove $D_m \le m^2 - 2$ and $u_m \le m^2 - 3$ for all $m \ge 2$ (note $D_1 = u_1 = 0$ is excluded from these formulas). Checking the base cases $2 \le m \le 7$ directly gives $(D_2,D_3,D_4,D_5,D_6,D_7) = (1,3,6,9,14,19) \le (2,7,14,23,34,47)$ and $(u_2,u_3,u_4,u_5,u_6,u_7) = (0,0,0,1,\log_2 3,\log_2 3) \le (1,6,13,22,33,46)$ (since $\|\widetilde{\psi}_6\|_1 = \|\widetilde{\psi}_7\|_1 = 3$).

For the inductive step, every index on the right-hand side of the odd recurrence $2m+1$ ($m \ge 3$, so $m-1 \ge 2$) and even recurrence $2m$ ($m \ge 4$, so $m-2 \ge 2$) is at least~$2$, and dividing by $-b$ subtracts~$1$ from $\totdeg$ while preserving $\|\cdot\|_1$. Hence
\[
D_{2m+1} \le 4m^2 + 4m - 4 < (2m+1)^2 - 2 \ (m \ge 3), \qquad
D_{2m} \le 4m^2 - 3 < (2m)^2 - 2 \ (m \ge 4),
\]
\[
u_{2m+1} \le 4m^2 + 4m - 7 < (2m+1)^2 - 3 \ (m \ge 3), \qquad
u_{2m} \le 4m^2 - 5 < (2m)^2 - 3 \ (m \ge 4).
\]
Since $F_N \mid \widetilde{\psi}_N$ in $\Z[b,c]$ (as $\widetilde{\psi}_N \not\equiv 0$ vanishes on $Y_1(N)$), $\totdeg(F_N) \le N^2 - 2$, and Gelfond's Lemma~\cite[Lemmas~1.6.7 and~1.6.11]{BG06} gives $\|F_N\|_\infty \le 2^{\deg_b F_N + \deg_c F_N}\|\widetilde{\psi}_N\|_1 \le 2^{2N^2 + N^2 - 3} < 2^{3N^2}$, proving~(1)--(2).

For~(3), $c_4(b,c) = ((1-c)^2 - 4b)^2 + 24b(1-c)$ and $\Delta(b,c) = b^3((1-c)^2-4b)^2 + 8b^3(1-c)^3 - 27b^4 - 9b^3(1-c)((1-c)^2-4b)$ satisfy $\deg(c_4^3) = 12$, $\|c_4^3\|_1 \le 112^3 < e^{14.2}$, $\deg(\Delta) = 7 \le 12$, and $\|\Delta\|_1 \le 299 < e^{5.8}$. At every place~$v$ of~$K$, $\max(|c_4^3|_v,|\Delta|_v) \le C_v\max(1,|b|_v)^{12}\max(1,|c|_v)^{12}$ with $C_v = 1$ ($v \nmid \infty$) and $C_v < e^{15}$ ($v \mid \infty$); summing over~$v$ via $j = c_4^3/\Delta$ gives $\habs(j(E)) \le 12(\habs(b)+\habs(c)) + 15$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.


\begin{thebibliography}{BELOV19}

\bibitem[Abr96]{Abr96}
D.~Abramovich, \emph{A linear lower bound on the gonality of modular curves}, Internat.\ Math.\ Res.\ Notices \textbf{1996} (1996), no.~20, 1005--1011.

\bibitem[Alp26]{Alp26}
L.~Alp\"oge and an anonymous collaborator, \emph{Formalized statements in Diophantine geometry}, Dec.~7, 2026, statement archive \url{https://alpo.ge/statements_only.tar.gz}

\bibitem[AP25]{AP25}
J.~Alessandr\`i and L.~Paladino, \emph{On the Hasse principle for divisibility in elliptic curves}, preprint, \texttt{arXiv:2511.02078} (2025).

\bibitem[APZB26]{APZB26}
S.~Arango-Pi\~neros and D.~Zureick-Brown, \emph{$7$-adic Galois representations of elliptic curves over the rationals via Kummer descent}, preprint, \texttt{arXiv:2610.06521} (2026).

\bibitem[Ara08]{Ara08}
K.~Arai, \emph{On uniform lower bound of the Galois images associated to elliptic curves}, J.~Th\'eor.\ Nombres Bordeaux \textbf{20} (2008), no.~1, 23--43.

\bibitem[Ban23]{Ban23}
B.~S.~Banwait, \emph{Explicit isogenies of prime degree over number fields}, Int.\ Math.\ Res.\ Not.\ IMRN \textbf{2023} (2023), no.~14, 11805--11834.

\bibitem[BC20]{BC20}
A.~Bourdon and P.~L.~Clark, \emph{Torsion points and Galois representations on CM elliptic curves}, Pacific J.\ Math.\ \textbf{305} (2020), no.~1, 43--88.

\bibitem[BCP17]{BCP17}
A.~Bourdon, P.~L.~Clark, and P.~Pollack, \emph{Anatomy of torsion in the CM case}, Math.~Z.\ \textbf{285} (2017), no.~3--4, 795--820.

\bibitem[BELOV19]{BELOV19}
A.~Bourdon, \"O.~Ejder, Y.~Liu, F.~Odumodu, and B.~Viray, \emph{On the level of modular curves that give rise to isolated $j$-invariants}, Adv.\ Math.\ \textbf{357} (2019), 106824.

\bibitem[BFL26]{BFL26}
M.~Bisatt, L.~Furio, and D.~Lombardo, \emph{Explicit $p$-adic Hodge theory for elliptic curves and non-split Cartan images}, preprint, \texttt{arXiv:2603.04021} (2026).

\bibitem[BG06]{BG06}
E.~Bombieri and W.~Gubler, \emph{Heights in Diophantine Geometry}, New Mathematical Monographs \textbf{4}, Cambridge University Press, Cambridge, 2006.

\bibitem[BGGP25]{BGGP25}
F.~Breuer, D.~Gij\'on G\'omez, and F.~Pazuki, \emph{Explicit bounds on the coefficients of modular polynomials and the size of $X_0(N)$}, Proc.\ Lond.\ Math.\ Soc.\ (3) \textbf{130} (2025), no.~1, Paper No.~e70020.

\bibitem[BS10]{BS10}
R.~Br\"oker and A.~V.~Sutherland, \emph{An explicit height bound for the classical modular polynomial}, Ramanujan J.\ \textbf{22} (2010), no.~3, 293--313.

\bibitem[CL23]{CL23}
B.~Creutz and S.~Lu, \emph{The local-global principle for divisibility in CM elliptic curves}, J.~Number Theory \textbf{250} (2023), 139--154.

\bibitem[CLO15]{CLO15}
D.~A.~Cox, J.~Little, and D.~O'Shea, \emph{Ideals, Varieties, and Algorithms}, 4th ed., Undergraduate Texts in Mathematics, Springer, Cham, 2015.

\bibitem[Coa70]{Coa70}
J.~Coates, \emph{Construction of rational functions on a curve}, Proc.\ Cambridge Philos.\ Soc.\ \textbf{68} (1970), 105--123.

\bibitem[Coh84]{Coh84}
P.~Cohen, \emph{On the coefficients of the transformation polynomials for the elliptic modular function}, Math.\ Proc.\ Cambridge Philos.\ Soc.\ \textbf{95} (1984), no.~3, 389--402.

\bibitem[Cox13]{Cox13}
D.~A.~Cox, \emph{Primes of the Form $x^2 + ny^2$: Fermat, Class Field Theory, and Complex Multiplication}, 2nd ed., Wiley, Hoboken, NJ, 2013.

\bibitem[CT13]{CT13}
A.~Cadoret and A.~Tamagawa, \emph{A uniform open image theorem for $\ell$-adic representations, II}, Duke Math.~J.\ \textbf{162} (2013), no.~12, 2301--2344.

\bibitem[CW37]{CW37}
W.-L.~Chow and B.~L.~van der Waerden, \emph{Zur algebraischen Geometrie. IX. \"Uber zugeordnete Formen und algebraische Systeme von algebraischen Mannigfaltigkeiten}, Math.\ Ann.\ \textbf{113} (1937), 692--704.

\bibitem[DHNS26]{DHNS26}
M.~Derickx, S.~Hashimoto, F.~Najman, and A.~Shnidman, \emph{Rational points on modular curves: parameterization and geometric explanations}, preprint, \texttt{arXiv:2602.20964} (2026).

\bibitem[DN25]{DN25}
M.~Derickx and F.~Najman, \emph{Sporadic points on $X_0(N)$}, preprint, \texttt{arXiv:2511.09015} (2025).

\bibitem[DR73]{DR73}
P.~Deligne and M.~Rapoport, \emph{Les sch\'emas de modules de courbes elliptiques}, in \emph{Modular Functions of One Variable II}, Lecture Notes in Math.\ \textbf{349}, Springer, Berlin, 1973, pp.~143--316.

\bibitem[DS05]{DS05}
F.~Diamond and J.~Shurman, \emph{A First Course in Modular Forms}, Graduate Texts in Mathematics \textbf{228}, Springer, New York, 2005.

\bibitem[DS95]{DS95}
J.~Dalbec and B.~Sturmfels, \emph{Introduction to Chow forms}, in \emph{Invariant Methods in Discrete and Computational Geometry} (N.~L.~White, ed.), Kluwer, Dordrecht, 1995, pp.~37--58.

\bibitem[DZ01]{DZ01}
R.~Dvornicich and U.~Zannier, \emph{Local-global divisibility of rational points in some commutative algebraic groups}, Bull.\ Soc.\ Math.\ France \textbf{129} (2001), no.~3, 317--338.

\bibitem[DZ07]{DZ07}
R.~Dvornicich and U.~Zannier, \emph{On a local-global principle for the divisibility of a rational point by a positive integer}, Bull.\ London Math.\ Soc.\ \textbf{39} (2007), no.~1, 27--34.

\bibitem[FL26]{FL26}
L.~Furio and D.~Lombardo, \emph{On $7$-adic Galois representations for elliptic curves over $\Q$}, Proc.\ Lond.\ Math.\ Soc.\ (3) \textbf{133} (2026), no.~2, Paper No.~e70193.

\bibitem[Fre94]{Fre94}
G.~Frey, \emph{Curves with infinitely many points of fixed degree}, Israel J.\ Math.\ \textbf{85} (1994), 79--83.

\bibitem[Fur24]{Fur24}
L.~Furio, \emph{Effective bounds for adelic Galois representations attached to elliptic curves over the rationals}, preprint, \texttt{arXiv:2412.10340} (2024--2026).

\bibitem[GFP24]{GFP24}
N.~Garcia-Fritz and H.~Pasten, \emph{Algebroid maps and hyperbolicity of symmetric powers}, preprint, \texttt{arXiv:2406.00835} (2024).

\bibitem[GKZ94]{GKZ94}
I.~M.~Gelfand, M.~M.~Kapranov, and A.~V.~Zelevinsky, \emph{Discriminants, Resultants, and Multidimensional Determinants}, Birkh\"auser, Boston, 1994.

\bibitem[Goe26]{Goe26}
D.~Goel, \emph{Rank-Free Uniform Boundedness and Explicit Effective Heights in Every Degree: Isolated Points on Curves, Symmetric-Power Mordell--Lang, and Bombieri--Lang}, preprint (Dec.~2026), Hexagon \mbox{\url{https://hexagonmath.org/2612.00905}} and Zenodo \mbox{\url{https://doi.org/10.5281/zenodo.25012219}}

\bibitem[Gol85]{Gol85}
D.~Goldfeld, \emph{Gauss' class number problem for imaginary quadratic fields}, Bull.\ Amer.\ Math.\ Soc.\ (N.S.) \textbf{13} (1985), no.~1, 23--41.

\bibitem[GR14a]{GR14a}
\'E.~Gaudron and G.~R\'emond, \emph{Th\'eor\`eme des p\'eriodes et degr\'es minimaux d'isog\'enies}, Comment.\ Math.\ Helv.\ \textbf{89} (2014), no.~2, 343--403.

\bibitem[GR14b]{GR14b}
\'E.~Gaudron and G.~R\'emond, \emph{Polarisations et isog\'enies}, Duke Math.~J.\ \textbf{163} (2014), no.~11, 2057--2108.

\bibitem[GR17]{GR17}
F.~Gillibert and G.~Ranieri, \emph{On the local-global divisibility of torsion points on elliptic curves and $\mathrm{GL}_2$-type varieties}, J.~Number Theory \textbf{174} (2017), 202--220.

\bibitem[GZ86]{GZ86}
B.~H.~Gross and D.~B.~Zagier, \emph{Heegner points and derivatives of $L$-series}, Invent.\ Math.\ \textbf{84} (1986), no.~2, 225--320.

\bibitem[Hes02]{Hes02}
F.~Hess, \emph{Computing Riemann--Roch spaces in algebraic function fields and related topics}, J.~Symbolic Comput.\ \textbf{33} (2002), no.~4, 425--445.

\bibitem[Hus04]{Hus04}
D.~Husem\"oller, \emph{Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics \textbf{111}, Springer, New York, 2004.

\bibitem[Kaw80]{Kaw80}
Y.~Kawamata, \emph{On Bloch's conjecture}, Invent.\ Math.\ \textbf{57} (1980), no.~1, 97--100.

\bibitem[Ken82]{Ken82}
M.~A.~Kenku, \emph{On the number of $\Q$-isomorphism classes of elliptic curves in each $\Q$-isogeny class}, J.~Number Theory \textbf{15} (1982), no.~2, 199--202.

\bibitem[KL72]{KL72}
S.~L.~Kleiman and D.~Laksov, \emph{On the existence of special divisors}, Amer.\ J.\ Math.\ \textbf{94} (1972), no.~2, 431--436.

\bibitem[KM85]{KM85}
N.~M.~Katz and B.~Mazur, \emph{Arithmetic Moduli of Elliptic Curves}, Annals of Mathematics Studies \textbf{108}, Princeton University Press, Princeton, NJ, 1985.

\bibitem[Kob98]{Kob98}
S.~Kobayashi, \emph{Hyperbolic Complex Spaces}, Grundlehren der mathematischen Wissenschaften \textbf{318}, Springer, Berlin, 1998.

\bibitem[KS03]{KS03}
H.~H.~Kim and P.~Sarnak, \emph{Refined estimates towards the Ramanujan and Selberg conjectures}, Appendix~2 to H.~H.~Kim, \emph{Functoriality for the exterior square of $\mathrm{GL}_4$ and the symmetric fourth of $\mathrm{GL}_2$}, J.~Amer.\ Math.\ Soc.\ \textbf{16} (2003), no.~1, 139--183.

\bibitem[Lan78]{Lan78}
S.~Lang, \emph{Elliptic Curves: Diophantine Analysis}, Grundlehren der mathematischen Wissenschaften \textbf{231}, Springer, Berlin--Heidelberg--New York, 1978.

\bibitem[Lom15]{Lom15}
D.~Lombardo, \emph{Bounds for Serre's open image theorem for elliptic curves over number fields}, Algebra \& Number Theory \textbf{9} (2015), no.~10, 2347--2395.

\bibitem[LR22]{LR22}
\'A.~Lozano-Robledo, \emph{Galois representations attached to elliptic curves with complex multiplication}, Algebra \& Number Theory \textbf{16} (2022), no.~4, 777--837.

\bibitem[LT22]{LT22}
D.~Lombardo and S.~Tronto, \emph{Some uniform bounds for elliptic curves over $\Q$}, Pacific J.\ Math.\ \textbf{320} (2022), no.~1, 133--175.

\bibitem[LV14]{LV14}
E.~Larson and D.~Vaintrob, \emph{Determinants of subquotients of Galois representations associated with abelian varieties}, J.~Inst.\ Math.\ Jussieu \textbf{13} (2014), no.~3, 517--559.

\bibitem[LY82]{LY82}
P.~Li and S.-T.~Yau, \emph{A new conformal invariant and its applications to the Willmore conjecture and the first eigenvalue of compact surfaces}, Invent.\ Math.\ \textbf{69} (1982), no.~2, 269--291.

\bibitem[Maz77]{Maz77}
B.~Mazur, \emph{Rational points on modular curves}, in \emph{Modular Functions of One Variable V}, Lecture Notes in Math.\ \textbf{601}, Springer, Berlin, 1977, pp.~107--148.

\bibitem[Maz78]{Maz78}
B.~Mazur, \emph{Rational isogenies of prime degree}, Invent.\ Math.\ \textbf{44} (1978), no.~2, 129--162.

\bibitem[Mum70]{Mum70}
D.~Mumford, \emph{Varieties defined by quadratic equations}, in \emph{Questions on Algebraic Varieties} (C.I.M.E., III Ciclo, Varenna, 1969), Edizioni Cremonese, Rome, 1970, pp.~29--100.

\bibitem[MW90]{MW90}
D.~W.~Masser and G.~W\"ustholz, \emph{Estimating isogenies on elliptic curves}, Invent.\ Math.\ \textbf{100} (1990), no.~1, 1--24.

\bibitem[MW93]{MW93}
D.~W.~Masser and G.~W\"ustholz, \emph{Isogeny estimates for abelian varieties, and finiteness theorems}, Ann.\ of Math.\ (2) \textbf{137} (1993), no.~3, 459--472.

\bibitem[Naj26]{Naj26}
F.~Najman, \emph{Isolated and sporadic points on $X_1(N)$ and $X_0(N)$}, preprint (2026),\newline \url{https://hexagonmath.org/2611.00884}

\bibitem[Och77]{Och77}
T.~Ochiai, \emph{On holomorphic curves in algebraic varieties with ample irregularity}, Invent.\ Math.\ \textbf{43} (1977), no.~1, 83--96.

\bibitem[Oes85]{Oes85}
J.~Oesterl\'e, \emph{Nombres de classes des corps quadratiques imaginaires}, S\'eminaire Bourbaki, Vol.~1983/84, Exp.\ No.~631, Ast\'erisque \textbf{121--122} (1985), 309--323.

\bibitem[Pal10]{Pal10}
L.~Paladino, \emph{Elliptic curves with $\Q(\mathcal{E}[3]) = \Q(\zeta_3)$ and counterexamples to local-global divisibility by $9$}, J.~Th\'eor.\ Nombres Bordeaux \textbf{22} (2010), no.~1, 139--160.

\bibitem[Poo07]{Poo07}
B.~Poonen, \emph{Gonality of modular curves in characteristic~$p$}, Math.\ Res.\ Lett.\ \textbf{14} (2007), no.~4, 691--701.

\bibitem[PRV12]{PRV12}
L.~Paladino, G.~Ranieri, and E.~Viada, \emph{On local-global divisibility by $p^n$ in elliptic curves}, Bull.\ London Math.\ Soc.\ \textbf{44} (2012), no.~4, 789--802.

\bibitem[PRV14]{PRV14}
L.~Paladino, G.~Ranieri, and E.~Viada, \emph{On the minimal set for counterexamples to the local-global principle}, J.~Algebra \textbf{415} (2014), 290--304.

\bibitem[Rei86]{Rei86}
M.~A.~Reichert, \emph{Explicit determination of nontrivial torsion structures of elliptic curves over quadratic number fields}, Math.\ Comp.\ \textbf{46} (1986), no.~174, 637--658.

\bibitem[RSZB22]{RSZB22}
J.~Rouse, A.~V.~Sutherland, and D.~Zureick-Brown, \emph{$\ell$-adic images of Galois for elliptic curves over~$\Q$ (and an appendix with J.~Voight)}, Forum Math.\ Sigma \textbf{10} (2022), e62.

\bibitem[Ryd07]{Ryd07}
D.~Rydh, \emph{A minimal set of generators for the ring of multisymmetric functions}, Ann.\ Inst.\ Fourier (Grenoble) \textbf{57} (2007), no.~6, 1741--1769.

\bibitem[SD72]{SD72}
B.~Saint-Donat, \emph{Sur les \'equations d\'efinissant une courbe alg\'ebrique}, C.~R.\ Acad.\ Sci.\ Paris S\'er.\ A--B \textbf{274} (1972), A324--A327 and A487--A489.

\bibitem[Ser68]{Ser68}
J.-P.~Serre, \emph{Abelian $\ell$-Adic Representations and Elliptic Curves}, W.~A.~Benjamin, New York, 1968 (revised reprint, A~K~Peters, Wellesley, MA, 1998).

\bibitem[Ser72]{Ser72}
J.-P.~Serre, \emph{Propri\'et\'es galoisiennes des points d'ordre fini des courbes elliptiques}, Invent.\ Math.\ \textbf{15} (1972), 259--331.

\bibitem[Shi71]{Shi71}
G.~Shimura, \emph{Introduction to the Arithmetic Theory of Automorphic Functions}, Publ.\ Math.\ Soc.\ Japan \textbf{11}, Princeton University Press, Princeton, NJ, 1971.

\bibitem[Sil09]{Sil09}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics \textbf{106}, Springer, New York, 2009.

\bibitem[Sil86]{Sil86}
J.~H.~Silverman, \emph{Heights and elliptic curves}, in \emph{Arithmetic Geometry} (G.~Cornell and J.~H.~Silverman, eds.), Springer, New York, 1986, pp.~253--265.

\bibitem[Sil92]{Sil92}
A.~Silverberg, \emph{Points of finite order on abelian varieties}, in \emph{$p$-Adic Methods in Number Theory and Algebraic Geometry}, Contemp.\ Math.\ \textbf{133}, Amer.\ Math.\ Soc., Providence, RI, 1992, pp.~175--193.

\bibitem[Sil94]{Sil94}
J.~H.~Silverman, \emph{Advanced Topics in the Arithmetic of Elliptic Curves}, Graduate Texts in Mathematics \textbf{151}, Springer, New York, 1994.

\bibitem[Sta26]{Sta26}
The Stacks Project Authors, \emph{The Stacks Project}, Tag~\texttt{07Z6} (Fitting ideals), \url{https://stacks.math.columbia.edu/tag/07Z6}

\bibitem[Tur26]{Tur26}
G.~C.~\c{T}urca\c{s}, \emph{On Serre's uniformity question and the Bombieri--Lang conjecture}, preprint (Dec.~2026), \texttt{arXiv:2612.13015} and \mbox{\url{https://hexagonmath.org/2612.00801}}

\bibitem[Zyw22]{Zyw22}
D.~Zywina, \emph{Explicit open images for elliptic curves over~$\Q$}, preprint, \texttt{arXiv:2206.14959} (2022).

\bibitem[Zyw24]{Zyw24}
D.~Zywina, \emph{Improved bounds for integral points on modular curves using Runge's method}, preprint, \texttt{arXiv:2403.14904} (2024).

\bibitem[Zyw25]{Zyw25}
D.~Zywina, \emph{Open image computations for elliptic curves over number fields}, Res.\ Number Theory \textbf{11} (2025), no.~1, Paper No.~1.

\end{thebibliography}
\end{document}